\documentclass[11pt,a4paper]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage{fancyhdr,titlesec}
\usepackage[bookmarksnumbered=true,linktoc=all]{hyperref}
\usepackage{bookmark,needspace}
\usepackage{array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\definecolor{accent}{HTML}{155967}
\definecolor{ink}{HTML}{182D38}
\definecolor{grayline}{HTML}{AABCC0}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Definable Choice on the Reals in Two Hierarchies},
  pdfsubject={Descriptive set theory and forcing},pdfauthor={Serafim Batzoglou},
  pdfkeywords={projective sets, ranks, separation, reduction, uniformization}}
\setlist{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection.}}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 1pt}{4pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grayline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{statement}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\GCH}{\mathsf{GCH}}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathbb B}
\newcommand{\bd}{\mathcal B}
\newcommand{\SI}[1]{\Sigma^1_{#1}}
\newcommand{\PI}[1]{\Pi^1_{#1}}
\newcommand{\DI}[1]{\Delta^1_{#1}}
\newcommand{\bSI}[1]{\boldsymbol{\Sigma}^1_{#1}}
\newcommand{\bPI}[1]{\boldsymbol{\Pi}^1_{#1}}
\newcommand{\bDI}[1]{\boldsymbol{\Delta}^1_{#1}}
\newcommand{\ps}{\mathsf{PS}}
\newcommand{\p}{\mathsf P}
\newcommand{\s}{\mathsf S}
\newcommand{\nn}{\mathsf N}
\newcommand{\lft}[1]{\langle #1\rangle}
\renewcommand{\vv}[1]{\lVert #1\rVert}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\forces}{\Vdash}
\newcommand{\addr}{\mathcal L}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\Sep}{Sep}
\DeclareMathOperator{\Red}{Red}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\Poss}{Poss}
\DeclareMathOperator{\Fn}{Fn}
\newcommand{\headerline}[1]{\par\Needspace{3.8\baselineskip}\addvspace{7pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\BB}{\mathbb B}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb D}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\pr}{\mathsf P}
\newcommand{\sr}{\mathsf S}
\newcommand{\nr}{\mathsf N}
\newcommand{\cd}{\mathsf{Code}}
\newcommand{\blank}{\ast}
\newcommand{\aux}{\mathcal A}
\newcommand{\pts}{\mathcal X}
\newcommand{\grd}{\mathcal B}
\newcommand{\lo}{\operatorname{left}}
\newcommand{\pos}{\operatorname{Poss}}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\pair}[1]{\langle #1\rangle}
\DeclareMathOperator{\cf}{cf}
\newcommand{\MW}{\mathrm{MW}}
\theoremstyle{statement}\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\parthead}[2]{\clearpage\pdfbookmark[1]{#2}{part#1}\noindent{\color{accent}\scshape Part #1}\enspace{\large\color{ink}\bfseries #2}\par\smallskip{\color{grayline}\hrule}\smallskip}
\title{Definable Choice on the Reals in Two Hierarchies}
\author{Serafim Batzoglou}
\date{}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\rightmargin}{1.5em}}\item\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\small\color{accent}\textsc{Set theory}\hfill Paper III\quad 27 December 2026}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{.75pt}}\par
\vspace{9pt}
{\centering\fontsize{20.6}{24.5}\selectfont\bfseries\color{ink}
Definable Choice on the Reals\\[2pt]in Two Hierarchies\par}
\vspace{7pt}
{\centering\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\vspace{3pt}
{\centering\small Proof and manuscript developed with \textbf{OpenAI Codex}\par}
\vspace{5pt}
\begin{abstract}
Given a relation $R(x,y)$ on the reals, the axiom of choice supplies a function selecting one solution $y$ for each $x$ that admits one. A class has the \emph{uniformization} property if every relation in it admits such a function whose graph is in the same class.

The projective hierarchy groups definitions by their alternating blocks of quantifiers over reals. We classify uniformization throughout this hierarchy together with two questions about binary labels. Without increasing the complexity of the definition, can we extend a partial labeling to every input? Can we break ties when both labels are allowed? For any two of the three questions, two models can agree on the answers in every class and disagree on the third at every level above the second.

Over G\"odel's constructible universe, every admissible uniformization pattern can occur at every possible size of the continuum. Quantifying over \emph{sets} of reals gives a second hierarchy. We can fix the projective pattern and prescribe the answers in this second hierarchy independently at each level. Two models with the same $\aleph_3$ reals and the same sets of at most $\aleph_2$ reals can give opposite answers at every second-order level.
\end{abstract}
\section{What does it cost to choose?}\label{intro}

Given a tree $T$, choose an infinite path through it if there is one. The nodes are finite sequences of natural numbers, closed under taking initial segments. Checking a proposed path $y$ is easy. For each integer $n$ check that its prefix $y{\res}n$ belongs to $T$.

There is even a canonical choice. At each fork take the least integer that permits an infinite continuation. Every prefix still belongs to $T$, so this gives a path. But to \emph{recognize} the chosen path we must rule out every path in $T$ that turns left at some fork. We began by quantifying over integers. Now we seem to need a quantifier over entire infinite sequences. Can a different choice avoid this cost?

The difficulty already arises at the first fork. Given two trees, choose one with an infinite path if either has one. Giving priority to the first means choosing the second when it has a path \emph{and the first has none}. Can both ``choose the first'' and ``choose the second'' be expressed by the existence of a real witness passing an arithmetic test? No such rule works for all pairs of trees (Section~\ref{logic}).

\headerline{Choosing a solution and its witness}
Both trees and paths have real codes. More generally, suppose that $y$ solves the problem at $x$ if there is a witness $z$,
\[
                     R(x,y)\quad\longleftrightarrow\quad \exists z\,B(x,y,z).
\]
If $y$ and $z$ are reals, interleave their binary digits $y(0),z(0),y(1),z(1),\ldots$ and choose just one real. If we can do this with a graph $F(x,y,z)$ in the class of $B$, then $\exists z\,F(x,y,z)$ selects $y$ at exactly the cost of the extra quantifier in $R$.

What if $z$ is a \emph{set} of reals? There are too many such sets to code them all by reals. The argument fails. We shall see that the implication itself can fail, even with every real held fixed.
\clearpage
\subsection{Three questions about a definition}

Take $\R=2^\omega$, the space of infinite binary sequences. An arithmetic test can read individual digits and quantify over integers. Put $n$ alternating blocks of real quantifiers in front of such a test. This gives the two classes at level $n$ of the \emph{projective hierarchy},
\[
 \SI n \quad\text{if the first block is existential},\qquad
 \PI n \quad\text{if it is universal}.
\]
We call $n$ the \emph{degree} and $\Sigma$ or $\Pi$ the \emph{side}. Complementation exchanges the sides. The path existence test is $\SI1$. Requiring that no path turn left gives a $\PI1$ definition of the leftmost path.

For a class $\Gamma$, ask the following questions. In each, the data and the answer must belong to $\Gamma$. In the first two, $A_i$ describes the inputs for label $i=0,1$ and the answer consists of disjoint sets $B_i$ giving the actual labels.
\begin{enumerate}
\item \textbf{Separation.} Can we complete a partial labeling? Given disjoint $A_0,A_1$, find $B_i\supseteq A_i$ with $B_0\cup B_1=\R$.
\item \textbf{Reduction.} Can we settle ties? Given possibly overlapping $A_0,A_1$, find $B_i\subseteq A_i$ with $B_0\cup B_1=A_0\cup A_1$.
\item \textbf{Uniformization.} Can we choose a real? Given $R(x,y)$, find a graph contained in $R$ with exactly one output at each $x$ for which a solution exists.
\end{enumerate}
Restricting the outputs to two constant sequences shows that uniformization implies reduction. Reversing this argument one digit at a time is dangerous. If every sequence except the all-zero sequence is allowed, we can always choose another zero and still have an allowed completion. At the limit we have chosen the one forbidden answer.

A \emph{lightface} definition uses no real parameter. At a \emph{fixed oracle} $a$, problem and answer may both use $a$ alone. The \emph{retained} property asks for success at each $a$ separately. In the unrestricted \emph{boldface} convention the answer may use new real parameters. Integer constants are always allowed.

Write $+$ for $\Sigma$ and $-$ for $\Pi$. Let $S_n,R_n,U_n$ be the sets of signs where the three properties hold, in order. Suppress braces on singletons. We call the sequence of triples the \emph{spectrum}. We work in $\ZFC$. A prescription over G\"odel's constructible universe $L$ is any such sequence in $L$. Forcing enlarges this universe. The prescribed answers must hold even for the new reals.

\begin{mainthm}[Joint projective classification]\label{joint}
For lightface, fixed-oracle or retained answers the exact conditions on a prescription are
\begin{enumerate}
\item $(S_1,R_1,U_1)=(+,-,-)$ and $(S_2,R_2,U_2)=(-,+,+)$.
\item Each coordinate has at most one sign.
\item $U_n\subseteq R_n$. If $s\in R_n$ then $S_n=\{-s\}$.
\item For $T=R$ and $T=U$ separately, $-\in T_n$ implies $+\in T_{n+1}$.
\end{enumerate}
For unrestricted boldface answers omit only the size bound on $S_n$ in \textup{(ii)}.

These restrictions are necessary in every universe. For each permitted prescription one set forcing in $L$ of density at most $\aleph_1$ realizes it at all levels, preserving cardinals, cofinalities and the generalized continuum hypothesis \textup{($\GCH$)}. At levels without two-sided separation all four conventions agree in this realization. Every prescribed failure has a lightface instance resisting even boldface answers.
\end{mainthm}

The implication for $U$ in (iv) is exactly the interleaving argument on page~1, with $B$ in $\PI n$. The corresponding implication for $R$, due to Hoffelner~\cite{Red}, is subtler. Projecting two disjoint sets can make them overlap.
\clearpage
\subsection{How far apart are binary and real choice?}

Hold separation fixed on the existential side at odd levels and on the universal side at even levels. Give reduction the opposite signs. At levels three and four we can have both corresponding uniformizations, just the second, or neither. We cannot keep the first and lose the second. We can make this decision independently on \emph{every} pair $(3,4),(5,6),\ldots$ in a prescription. Conversely, remove all higher uniformizations. We now have the same three options for reduction on each pair, still without changing separation.

\headerline{The nine cases of Theorem~\ref{joint}}
Read from level three. Whenever reduction holds on the universal side, read two levels together, as in rows 1--3. Otherwise read one. A dot means neither side and $\pm$ means both. The last column links to the corresponding construction.

\begin{center}
\small
\begin{tabular}{@{}rcccll@{}}
\toprule
 & $S$ & $R$ & $U$ & Construction & Section\\
\midrule
1 & $+,-$ & $-,+$ & $-,+$ & rank and select & \ref{search}\\
2 & $+,-$ & $-,+$ & $\cdot,+$ & delay the upper choice & \ref{paircases}\\
3 & $+,-$ & $-,+$ & $\cdot,\cdot$ & copy competing solutions & \ref{paircases}\\
\midrule
4 & $-$ & $+$ & $+$ & select an existential witness & \ref{single}\\
5 & $-$ & $+$ & $\cdot$ & record only binary decisions & \ref{binary}\\
6 & $+$ & $\cdot$ & $\cdot$ & certify disjointness & \ref{register}\\
7 & $-$ & $\cdot$ & $\cdot$ & partition covers & \ref{covers}\\
8 & $\cdot$ & $\cdot$ & $\cdot$ & defeat both separations & \ref{failures}\\
9 & $\pm$ & $\cdot$ & $\cdot$ & separate with fresh parameters & \ref{double}\\
\bottomrule
\end{tabular}
\end{center}

For instance, repeat row 2 forever. The classes $\PI3,\SI4,\PI5,\SI6,\ldots$ all settle binary ties. Only the even entries in this list choose reals. Replacing any number of these rows by row 3 removes just the corresponding even choices.

Only row 9 requires freedom to introduce a new parameter. With the real parameter fixed there are only countably many proposed definitions of a separator. A single real can record an objection to each defective proposal. Section~\ref{logic} turns that observation into a diagonal argument.

\headerline{Choosing by rank}
Give each allowed label a rank, choosing the lower rank and awarding ties to $0$. A class is \emph{normed} if each of its sets admits ordinal ranks with the following property. For each member $w$, the set of members ranked at most as high as $w$ is definable on both sides, uniformly in $w$ (Section~\ref{logic}). Such ranks suffice for reduction. With real labels a minimum rank still exists, but how many solutions can tie for it?

Write $R_x=\{y:R(x,y)\}$ for the \emph{section} at $x$. A refinement keeps some of the solutions. In the next theorem one fixed relation always has a solution, yet no projective rule can give even a nonempty countable shortlist at every input. We require only a membership test for the shortlist.

\begin{mainthm}[Ranks without countable refinements]\label{norms}
In a cardinal- and cofinality-preserving $\GCH$ extension of $L$ the normed classes are exactly $\PI{2k+1},\SI{2k+2}$ for $k\ge0$, with original real parameters retained. One fixed lightface $\PI2$ relation $R$ has every section nonempty. For every real $a$ there are $\aleph_1$ many $x$ such that
\begin{equation}\label{dich}
 |C'\cap R_x|\in\{0,\aleph_1\}
      \qquad\text{for every set $C'$ projective in $(a,x)$.}
\end{equation}
Thus no projective refinement, even with a real parameter, has all sections nonempty and countable.
\end{mainthm}

Once $a$ is fixed the same inputs defeat \emph{all} finite levels at once. Even the set of minimizers of any rank on $R_x$ with comparison projective in $(a,x)$ must be uncountable. In particular there can be no projective well-order of the reals in this model.
\clearpage
\subsection{Changing the continuum and changing the witnesses}

Now prescribe uniformization alone. Use the letters $\p,\s,\nn$ for $\Pi$ alone, $\Sigma$ alone and neither. Call a word $U$ on the positive integers \emph{admissible} if it begins with $\ps$ and every $\p$ is immediately followed by $\s$.

\begin{mainthm}[Size of the continuum]\label{continuum}
For every admissible $U\in L$ and every cardinal $\lambda$ of $L$ of uncountable cofinality, one cardinal- and cofinality-preserving set forcing over $L$ realizes $U$ as the projective uniformization spectrum and gives
\[
               2^{\aleph_0}=\lambda,\qquad
               2^\tau=(\lambda^\tau)^L\quad(\tau\ge\aleph_1).
\]
Admissibility and uncountable cofinality are necessary. The statement includes singular $\lambda$.
\end{mainthm}

For example $(\ps)^\omega$ gives the uniformization pattern of projective determinacy even at continuum $\aleph_{\omega_1}$. The word $\ps\,\s\,(\ps)^\omega$ gives universal uniformization at every even level from four on. These answer both parts of Hoffelner's Question~4~\cite{H}. Theorem~\ref{joint} realizes the full triple with $\GCH$.

\headerline{Keeping all the reals fixed}
Projective formulas then have exactly the same witnesses. Quantifiers over \emph{sets} of reals can acquire new witnesses. To state the result precisely, let $H(\theta)$ consist of the sets whose transitive closures have size less than $\theta$.
Put $\HC=H(\omega_1)$, the hereditarily countable sets. For the second hierarchy use a first-order matrix over $(\HC,\in)$ with predicates for the quantified classes, preceded by $j\ge1$ alternating blocks over \emph{all} subsets of $\HC$. Write $\Sigma^2_j$ or $\Pi^2_j$ according to the first block. Inputs, outputs and permitted parameters are still reals. There is no free class parameter. Each hereditarily countable object has a real code for a countable pointed well-founded extensional relation. Validity and equality of decoded objects are first order over $\HC$. Thus one can equivalently quantify over sets of codes closed under changes of code.

\begin{mainthm}[Independent spectra]\label{main}
For each admissible $U\in L$ there is a cardinal- and cofinality-preserving set extension $W_U$ of $L$ with projective answer $U$ and
\[
    2^{\aleph_0}=2^{\aleph_1}=2^{\aleph_2}=\aleph_3,
       \qquad H(\omega_3)\models\sigma_3
\]
for the parameter-free $\Pi_2$ sentence of \cite[Theorem A]{Coding}.
For \emph{every} sequence $v\in\{\p,\s,\nn\}^{\{1,2,\ldots\}}$ in $W_U$, there is a set forcing in $W_U$ whose every generic extension realizes exactly $v$ for second-order uniformization. It preserves all cardinals and cofinalities, adds no ordinal sequences of length $<\omega_3$ and satisfies
\[
         (H(\omega_3),\in)^{W_U[G]}=(H(\omega_3),\in)^{W_U}.
\]
In particular it retains $U$ and the very same sentence. Uniformization cannot hold on both sides of a level.
\end{mainthm}

The sentence gives a definable enumeration of the subsets of $\omega_2$ with their correct stationarity verdicts (Section~\ref{keyspec}). In both theorems of this subsection positive graphs retain the original real parameter. Each failure has a parameter-free two-output example resisting even boldface graphs. Thus here reduction matches uniformization.

\headerline{Two models with the same reals}
Take the constant sequences $\p^\omega$ and $\s^\omega$ in Theorem~\ref{main}. In one extension uniformization holds for every universal class of the second hierarchy and for no existential class. In the other extension the answers are reversed. Yet the models have the same reals, so a projective formula with real parameters defines exactly the same set in both. They even agree on every set of at most $\aleph_2$ reals, since all such sets belong to $H(\omega_3)$. What can change is which sets of $\aleph_3$ reals exist. A quantifier over sets of reals can therefore have a different range in the two models.

We construct $W_U$ \emph{before} choosing $v$. The sequence $v$ may itself be new over $L$. Different sequences call for separate extensions. Taking $v$ beginning $\p,\nn$ refutes the successor rule for both uniformization and reduction in the second hierarchy.

\clearpage
\subsection{A separate question under the continuum hypothesis}

Write $\MW(\kappa)$ when the same cardinal $\kappa$ is measurable and Woodin. Our last theorem concerns a different preparation.

\begin{mainthm}[Measurable Woodin]\label{mw}
From $\MW(\kappa)$ one can force $\CH$ and $\Pi^2_j$ uniformization simultaneously for all finite $j\ge2$, preserving $\MW(\kappa)$ and adding no countable sequences of ordinals.

If $\CH$ and $\Pi^2_1$ uniformization also hold initially, one can obtain all levels $j\ge1$. Thus over $\ZFC+\CH+\MW(\kappa)$ the assertion for all levels is equiconsistent with $\Pi^2_1$ uniformization alone. A sufficient starting hypothesis for all levels is $\CH$, a measurable Woodin and $\omega_1$-open-projective determinacy.
\end{mainthm}

We obtain lightface graphs and can retain any finite list of real parameters. Preliminary collapses may change cardinals below $\kappa$. The main iteration over the prepared ground preserves all cardinals and cofinalities. The reduction to level one leaves open whether a measurable Woodin by itself gives the full consistency bound.

\subsection{Earlier work and a guide to the proofs}

Kond\^o's theorem starts the classical alternation. Under projective determinacy the scale theorems propagate it~\cite[Chapters 4 and 6]{Mosch}. Forcing separates the roles of ranks, binary decisions and graphs. Kanovei and Lyubetsky~\cite{KL} obtain failure of both separations at a prescribed higher degree. Hoffelner separates reduction from uniformization at degree three~\cite{Third}, even in the presence of $\SI n$ uniformization for all $n\ge4$~\cite{Upper}. In~\cite[Theorems A and B]{H} he obtains global higher $\Sigma$ separation and, separately, $\Pi$ uniformization at a prescribed level. He asks in particular whether even $\PI3$ and $\PI5$ uniformization can coexist over $L$. Theorem~\ref{joint} gives the full classification. Section~\ref{fourSec} gives the combination asked for in \cite[Question~5]{H}. For Question~6 both separations are possible at every higher level with new real parameters and at no level with a fixed oracle.

Hoffelner~\cite[Theorems 1.1--1.2 and Corollary 1.3]{Hoff} changes the constant $\s$ to the constant $\p$ in the second hierarchy with the same reals and $\HC$ under $\CH$. Theorem~\ref{main} allows arbitrary changes over one ground with a prescribed projective answer. Theorem~\ref{mw} addresses his Question~1.4. The first consistency question has exactly the strength of a measurable Woodin. For the second the remaining issue is level one.

\headerline{The recurring difficulty}
A new witness can invalidate an earlier answer. Two sets once disjoint can meet. A relation with no allowed output at a given input can acquire one. A proposed choice function may use a parameter that first appears near the end of the construction. The proofs ask which witnesses \emph{can still appear} under the extensions we permit. This idea owes much to Hoffelner's certificates and registers~\cite[\S\S6--9]{H}. We combine independent extensions over their common part. The possibility of a witness in one extension can then prevent a conflicting decision in another.

\headerline{Reading paths}
For the contrast between ranks and choice, read Sections~\ref{ranks} and~\ref{sections} together. For the second hierarchy one can start directly with the comparison theorem in Section~\ref{compsec}, taking the properties of the common ground as given. The last construction, under $\CH$, starts afresh.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Sections & Question & Page\\
\midrule
\ref{logic}--\ref{fourSec} & Which implications hold, and how can the three questions differ? & \pageref{logic}\\
\ref{forcing}--\ref{states} & How can we record a choice so that it persists? & \pageref{forcing}\\
\ref{single}--\ref{sections} & How do the nine cases fit into a single construction? & \pageref{single}\\
\ref{scaleup}--\ref{sentence} & Which continua admit a given uniformization pattern? & \pageref{scaleup}\\
\ref{compsec}--\ref{soassembly} & What can change while $H(\omega_3)$ stays fixed? & \pageref{compsec}\\
\ref{ladderpart}--\ref{first} & What survives in the presence of a measurable Woodin cardinal? & \pageref{ladderpart}\\
\ref{verification} & Which parts of the argument have been checked in Lean? & \pageref{verification}\\
\bottomrule
\end{tabular*}
\end{center}

\parthead{I}{The rules of choice}
\section{Pointclass arguments and the diagonal}\label{logic}

For a class $\Gamma$ on finite powers of $\R$ (a \emph{pointclass}) let $\check\Gamma$ be the dual class of complements and put $\Delta_\Gamma=\Gamma\cap\check\Gamma$. Use recursive tuple codes. Write $\SI n(a)$ and $\PI n(a)$ at a fixed oracle $a$, and $\bSI n$ and $\bPI n$ when arbitrary real parameters are allowed. A recursive oracle gives the lightface classes. Several parameters can be joined to one.

Write $\Sep,\Red,\Unif$ for the properties of Section~\ref{intro}. A separator can equivalently be given by one \emph{ambiguous} set $H\in\Delta_\Gamma$ containing $A_0$ and missing $A_1$. Its complement gives the other label.

\begin{lemma}[Two tags and a diagonal]\label{tags}
Uniformization implies reduction. Reduction implies dual separation and rules out separation on its own side. Lightface reduction gives a lightface disjoint pair resisting even boldface separation on its side and a lightface pair resisting boldface reduction on the other side.
\end{lemma}
\begin{proof}
Use two distinct recursive outputs $c_i$, allowing $c_i$ at $x$ just when $x\in A_i$. The two sections of a uniformizer reduce the pair. Reducing complements of disjoint sets gives a partition, whose second half separates the first set from the second. Conversely a separator of the complements reduces a cover after swapping labels. Thus dual separation is exactly reduction restricted to \emph{covers}.

Take a lightface $\Gamma$ predicate $V(p,x)$ universal by real sections for the boldface side. Use
\begin{equation}\label{diag}
       B_i(x)=V(x_i,x),\qquad x=\lft{x_0,x_1}.
\end{equation}
No reduction of this pair can have a boldface ambiguous separator $H$ of its halves. Indeed choose $x_0,x_1$ coding $H^c,H$, respectively. At their join exactly one side holds and must survive reduction. If $x\in H$ it is the second, and otherwise the first, a contradiction in both cases. A lightface reduction therefore supplies the resistant pair. Its complements resist dual reduction. Conversely if boldface separation holds here, \eqref{diag} itself resists boldface reduction.
\end{proof}

A graph or reduction on the packed inputs $(a,x)$ specializes to one formula or pair of formulas working at every $a$. For dual separation obtained from reduction use the packed complements, even when only some sections are covers. We do not assume this uniformity for general separators. The negative reduction examples also give negative graph examples by the same tags.

If $\Unif(\PI n)$ holds, uniformize the matrix of $\exists z\,B(x,y,z)$ by choosing $(y,z)$, then project the graph to $(x,y)$. This gives $\Unif(\SI{n+1})$, equally with parameters. Effective coanalytic uniformization (Novikov--Kondô--Addison, \cite[4E.4]{Mosch}) gives the first two positive signs $\Pi,\Sigma$. Lemma~\ref{tags} now gives all other signs at these degrees.
\headerline{Why two trees suffice}
Every lightface $\SI1$ predicate of $x$ says that a tree $T_x$ on finite sequences of integers has an infinite path, with membership in the tree recursive in $x$. Indeed, in the arithmetic matrix of an existential presentation, put witnesses for existential number quantifiers into functions of the preceding universal numbers. Join these functions to the real witness. At length $k$ reject a prefix if one of the first $k$ resulting tests has failed within $k$ steps using only available digits. A branch passes every test, and true witnesses give a branch. Apply this construction to both members of the resistant $\SI1$ pair just obtained. Pulling back a proposed existential tie breaker on tree codes would reduce that pair, even if the rule used an extra real parameter. A path selector of the same complexity would also suffice, by joining the two trees under a new root and reading the first digit of its selected path by existential projection.

\subsection{A diagonal with a table of witnesses}

\begin{proposition}\label{list}
Fix $n\ge1$. Suppose for each presentation $p$ of a disjoint boldface $\Sigma^1_n$ pair $A_0^p,A_1^p$ two members of a list $V_k(p,\cdot)$ cover $\R$, the $i$th chosen member missing $A_{1-i}^p$. The list is countable and uniformly $\bSI n$ in $k,p,x$ with a fixed real allowed. Then $\Sep(\bPI n)$ fails. If the list predicate is lightface, the counterexample is lightface.
\end{proposition}

\begin{proof}
Use the standard universal pair with $p$ coding indices and a real. Write
\[
        \exists w\,W_i(p,k,w)
        \quad\longleftrightarrow\quad
        V_k(p,\cdot)\cap A_{1-i}^p\ne\varnothing .
\]
A witness packs a point of intersection and both leading existential witnesses, so $W_i$ is $\Pi^1_{n-1}$ in the allowed parameters, arithmetic for $n=1$. For uniform arithmetic matrices one can put a satisfaction table for a finite formula and all its number assignments in the innermost real block. Require correctness and acceptance for an existential block, or acceptance conditional on correctness for a universal block. Existence and uniqueness of the table follow by finite recursion. This avoids a uniform arithmetic truth predicate.

Let the input $x$ code $p$ and two sequences of reals $z_{i,k}$ by recursive interleaving. Define
\begin{equation}\label{challenges}
 x\in Q_i\quad\Longleftrightarrow\quad
 A_0^p\cap A_1^p=\varnothing\quad\land\quad
 \forall k\,\bigl[\neg V_k(p,x)\lor W_i(p,k,z_{i,k})\bigr].
\end{equation}
Invalid codes enter neither set. The first test is $\Pi^1_n$, and the second has the same bound because the table is read from $x$. On a disjoint pair let $k_i$ be the indices in the hypothesis. No $W_i(p,k_i,w)$ holds. Since the two sets cover $x$, at least one challenge fails. Thus $Q_0,Q_1$ are disjoint.

Suppose $C$ separates them ambiguously. Choose $p$ for $(C,C^c)$, including the parameters of both definitions. For each nonempty intersection in the display preceding \eqref{challenges} put one witness in its cell. Fill the remaining cells arbitrarily. Only now form $x$. If $x\in C$, every listed set containing $x$ meets $A_0^p$, so $x\in Q_1$. If $x\notin C$, every such set meets $A_1^p$, so $x\in Q_0$. Both contradict the definition of $C$.
\end{proof}

\begin{proof}[Fixed-oracle exclusion in Theorem~\ref{joint}]
Hold $a$ fixed, let $p$ range over integer pairs of indices, and use the list of all $\SI n(a)$ sets. Encode $p$ by an integer prefix with arithmetic range. Both halves of a separator are on the list by hypothesis. The proof of \eqref{challenges} gives disjoint $\PI n(a)$ sets and excludes any $\DI n(a)$ separator. No function choosing separator indices was used.
\end{proof}

If original-parameter $\Sigma$ separation holds for all reals, use all formulas in the real in $p$ as the lightface list in Proposition~\ref{list}. Even a fixed countable supply of additional oracles is covered by coding it in one real. The argument uses the space of inputs twice. An integer cannot carry the witness table, and a single real cannot provide such a table indexed by all possible new real parameters.

\begin{lemma}[A bound on lists of separator codes]\label{directory}
Assume $\Sep(\bPI n)$ and let $V_i(d,x)$, $i<2$, be uniform $\bSI n$ presentations. If $W$ is a $\bSI{n+1}$ set of codes $d$ for which $V_0(d,\cdot),V_1(d,\cdot)$ cover $\R$, some $\bDI n$ set $C$ has no presentation of $(C,C^c)$ in $W$.
\end{lemma}
\begin{proof}
Write $d\in W$ as $\exists t\,P(d,t)$ with $P\in\bPI n$. On inputs $(u,x)$, $u=\lft{d,t}$, the two tests $\neg P(d,t)\lor V_i(d,x)$ cover the space. By separation of their complements obtain a subordinate ambiguous partition $D_0,D_1$. Put $C(x)=D_1(x,x)$. If $d\in W$ presented $(C,C^c)$, take a witnessing $t$. Then $D_1(u,\cdot)=C^c$, impossible at $u$.
\end{proof}

Consequently even a multivalued $\bSI{n+1}$ relation cannot supply correct complementary separator codes for every disjoint $\bSI n$ pair. Its range on disjoint inputs would give such a $W$ (disjointness is $\bPI n$), and for complementary inputs the answer is forced. This is why the last row of our table must take care over which records become visible at the next degree.

\subsection{Ranks and projection}

A $\Gamma$-norm on $A\in\Gamma$ is an ordinal-valued map $\rho$ on $A$ with two definitions of its lower cones. One is in $\Gamma$ and one in $\check\Gamma$. Both must express $v\in A$ and $\rho(v)\le\rho(w)$ uniformly in $(v,w)$ whenever $w\in A$. A class is normed if each of its sets has such a norm. Put $\rho=\infty$ outside $A$, above all its ordinal values. We use the two $\Gamma$ tests
\begin{equation}\label{starred}
      B_\triangleleft(v,w)\ \longleftrightarrow\
      v\in A\ \land\ \rho(v)\mathrel{\triangleleft}\rho(w),
      \qquad \triangleleft\ \in\{\le,<\}.
\end{equation}
For $w\in A$ the reversed strict test negated gives the dual definition. Conversely if $W,\neg F$ are the two lower-cone definitions, $W,F\in\Gamma$, use $A(v)\land F(w,v)$ for strict comparison and $A(v)\land(W(v,w)\lor F(w,v))$ for weak comparison. When $v$ is present, $F(w,v)$ covers precisely an absent or strictly higher $w$.

Apply a single norm to the tagged union in Lemma~\ref{tags}. With $u_i=(x,c_i)$ the tests $B_\le(u_0,u_1)$ and $B_<(u_1,u_0)$ reduce the sets, including at points with only one tag. Norming thus excludes dual norming. For the projection $\exists u\,A(x,u)$ take the minimum rank on each nonempty fiber. Its two tests are
\begin{equation}\label{project}
       \exists u\,\forall v\, B_\triangleleft((x,u),(y,v)).
\end{equation}
For nonempty fibers test against a right minimizer in one direction and use a left minimizer in the other. An empty left fiber always fails, an empty right one permits every left member. For $A$ on the $\Pi$ side these tests are on the next $\Sigma$ side. This is the classical projection of norms~\cite[4B.1--3, 4B.10--12]{Mosch}. In particular the effective coanalytic norm theorem gives the two initial norm signs. No minimizer was selected by a definable graph.

\section{The successor of reduction}\label{successor}

Projecting disjoint reducing halves need not preserve disjointness. We include the argument of Hoffelner~\cite{Red}, with a uniform indexing step for fixed oracles.

\begin{proposition}[Hoffelner's successor implication]\label{redstep}
For $n\ge1$, $\Red(\PI n(a))$ implies $\Red(\SI{n+1}(a))$. The implication holds also lightface and for unrestricted boldface reduction.
\end{proposition}

\begin{proof}
Write the sets to be reduced as projections of $B_0(x,y),B_1(x,z)$ in $\PI n(a)$. Fix a lightface $\PI n$ set $P$ outside even $\bSI n$, by taking the complement on the diagonal of a universal existential predicate with real codes. We need reductions $E_i,F_i$ of $K_i(x,z,t),B_0(x,y)$, uniform in the integer $i$, where
\begin{align*}
 K_0(x,z,t)&=B_1(x,z),\\
 K_{i+1}(x,z,t)&=B_1(x,z)\land
        \bigl[t\in P\lor\forall t'\,\forall y'\, E_i(x,y',z,t')\bigr].
\end{align*}
In the unrestricted case choose successively and join all codes and parameters into one real. To retain $a$, use a universal $\PI n(a)$ predicate $U(j,r,i,x,z,t)$, with formula index $j$. Reduce just once, on all $(j,i,x,y,z,t)$, the pair
\[
               U(j,j,i,x,z,t),\qquad B_0(x,y)
\]
to $E,F$. Let $j_0$ index in $U$ the predicate of $(r,i,x,z,t)$ given by
\[
 B_1(x,z)\land
 \bigl[i=0\lor t\in P\lor
    \forall t'\,\forall y'\, E(r,i\mathbin{\dot-}1,x,y',z,t')\bigr].
\]
Here $\dot-$ is truncated subtraction. Set $j=j_0$ in the single reduction. Its sections are exactly the required sequence, with uniform complexity. No effective choice of successive reduction codes is needed.

Define the reducing sets by
\begin{align*}
 D_0(x)&\ \longleftrightarrow\
     \exists y,t\, [B_0(x,y)\land t\in P\land
                              \forall z\,\exists i\,F_i(x,y,z,t)],\\
 D_1(x)&\ \longleftrightarrow\
     \exists z\,\forall i,y,t\, E_i(x,y,z,t).
\end{align*}
Both are on the next existential side by uniform number quantification and universal real quantification of the matrices. They respect their projections, for the second by $E_0$, and cannot both hold by disjointness at the indicated $i$. If only the second projection holds, its witness $z$ works in every $E_i$ by induction. Otherwise, given $B_0(x,y)$, consider
\[
             G=\{t:\exists z\,\forall i\,\neg F_i(x,y,z,t)\}.
\]
This set is $\bSI n$, allowing $x,y$ as parameters, hence differs from $P$. A point of $P\setminus G$ gives $D_0(x)$. For $t\in G\setminus P$ and its witness $z$, coverage in each reduction forces $E_i(x,y,z,t)$ for all $i$. At $i+1$ this forces the universal clause for $i$, yielding $D_1(x)$. Thus the answers cover the union.
\end{proof}

For clarity, number quantification here costs no extra level. For example $\exists i\,\forall v\,Q(i,v)$ is equivalent to $\forall (v_i)_{i<\omega}\,\exists i\,Q(i,v_i)$. If no $i$ works, choose one counterexample per $i$. Code the sequence by one real and use the dual identity as needed. This completes necessity in Theorem~\ref{joint}.

\subsection{Exclusivity for class quantifiers}
\begin{proposition}[Exclusivity {\cite[Lemma 10.9]{Hoff}}]\label{excl}
In \(\ZFC\) the two boldface uniformization properties cannot hold at the same positive level.
\end{proposition}
\begin{proof}
There is a lightface universal \(\Pi^2_n\) relation \(U(e,x,y)\) whose slices include all \(\boldsymbol\Pi^2_n\) relations. The real \(e\) codes a formula and a real parameter. To evaluate a variable first-order matrix, include in the last class block its satisfaction relation on subformulas and finite assignments, with the given predicates. The recursion clauses are first order. For the existential last block require the clauses and the answer, and for the universal last block use the clauses as antecedent. Existence and uniqueness follow by recursion on the finite syntax in the ambient universe. Invalid codes can have empty slices.

If both properties held, uniformize \(U\) by a \(\boldsymbol\Pi^2_n\) graph \(F\) on paired inputs. Uniformize \(\neg F(e,e,y)\) by a \(\boldsymbol\Sigma^2_n\) graph \(K\). All its sections are nonempty, so \(\neg K(e,y)\) is equivalent to \(\exists z\,(K(e,z)\land z\ne y)\), still \(\boldsymbol\Sigma^2_n\) by coding a real witness in the first block. Hence \(K=U_{e_0}\) for some \(e_0\). Uniformizing a graph leaves it unchanged, so \(F_{e_0}=K\), a contradiction at \(e_0\).
\end{proof}

Lightface uniformization implies the version retaining a parameter by pairing the parameter with the input and then specializing. Thus the three letters exhaust the possibilities. For the particular negative witnesses in Theorem~\ref{main} we give direct arguments with two outputs.

\section{What the classification separates}\label{fourSec}
We give the consequences first. Theorem~\ref{joint} supplies the following four rows by direct substitution. One of them has a more informative realization, proved in Section~\ref{sections}.
\begin{corollary}[Four extensions]\label{four}
Over one constructible ground there are four set forcings preserving cardinals, cofinalities and $\GCH$ with exactly the following spectra above degree two. Each row holds in one extension.
\begin{center}
\upshape
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Model & Separation & Reduction & Uniformization\\
\midrule
A & empty & empty & empty\\
B & alternating & empty & empty\\
C & alternating & alternating & empty\\
D & alternating & alternating & alternating\\
\bottomrule
\end{tabular*}
\end{center}
Empty means neither side at every $n\ge3$. Alternating means $\SI n$ at odd $n$ and $\PI n$ at even $n$ for separation, with the sides reversed for reduction and uniformization. Only the indicated side holds. All four start with this alternation at degrees one and two.
\end{corollary}

Compare consecutive rows. Only separation changes from A to B, only reduction from B to C, and only uniformization from C to D. In each comparison that column changes at \emph{every} degree above two. Thus no two complete spectra determine the third. Proposition~\ref{common} places all four models inside one extension.

\subsection{One formula in two models}

Take C to be the extension of Theorem~\ref{norms}. Norms give the indicated reductions and hence exactly the indicated separations. To see why \emph{both} higher uniformizations fail, pad the single $\PI2$ formula $R$ to either side of any degree at least three. A uniformizing graph, even with a new parameter $a$, would have a singleton section at each of the inputs in \eqref{dich}. The order of the quantifiers matters. Given $x$ first, we could name a solution by a new parameter and keep just that one.

There is no need to know whether $R$ is total in D. Use the same lightface $\PI3$ formula in both models,
\[
               T(x,y)\quad\longleftrightarrow\quad
               R(x,y)\ \lor\ \neg\exists z\,R(x,z).
\]
At an input with no solution it accepts every answer. Thus $T$ is total in both models. In C it agrees with $R$ and has no projective countable refinement with full domain. In D a lightface $\PI3$ graph chooses one answer at every input.

The distinction between choosing one and retaining countably many is substantial. Kanovei and Lyubetsky~\cite{Cross} construct relations with countable sections that admit no uniformization definable from reals and ordinals. Such a relation is its own countable refinement on its domain. Here even the weaker demand fails. In particular, if there were a projective well-order, keeping its least solution at each input would define a projective graph. Likewise the set of minimizers for a projective comparison on $R_x$ is projective in $x$ and the comparison parameter, so \eqref{dich} applies.

\subsection{Independent changes with fixed separation}
If $U_n=R_n$ at every level, Theorem~\ref{joint} reduces to admissibility of the common word and arbitrary separation at its empty places, subject to the parameter convention. The same admissibility criterion therefore suffices for either reduction or uniformization prescribed alone.

\begin{corollary}[Fixed alternating separation]\label{criterion}
Let $O,E$ be the positive odd and even integers. With separation exactly $\Sigma$ on $O$ and $\Pi$ on $E$, the possible sets $P,S$ of $\Pi$ and $\Sigma$ uniformization degrees are characterized by
\begin{equation}\label{criterion-eq}
        1\in P\subseteq O,\qquad 2\in S\subseteq E,\qquad
        \{n+1:n\in P\}\subseteq S .
\end{equation}
Necessity places no matching hypothesis on reduction. Realizations can have matching reduction. For reduction alone the same criterion follows using the successor implication of Proposition~\ref{redstep}.
\end{corollary}

\begin{proof}
Uniformization implies reduction and hence dual separation. Choosing an output together with its witness and projecting gives the successor implication for uniformization (Section~\ref{logic}). These facts and the first two degrees give necessity, with the separate successor implication needed if we start from reduction alone. For sufficiency, after the initial $\ps$, take each pair $n,n+1$ with $n$ odd in turn. Use $\ps$ if $n\in P$, $\nn\s$ if $n\notin P$ and $n+1\in S$, and $\nn\nn$ otherwise. At each $\nn$ prescribe the required separation sign. Apply Theorem~\ref{joint} once.
\end{proof}

In particular take $P=\{1\}\cup A$ for arbitrary $A\subseteq O\setminus\{1\}$ in $L$ and $S=E$. Varying $A$ changes the $\Pi$ reduction and uniformization degrees exactly on the symmetric difference. Only the $\Sigma$ separation construction is needed at the free places in this case. Omitting evens as well requires the other construction.

\headerline{Hoffelner's Question 5}
For \emph{each} prescribed $n\ge3$ use $\ps$ at $n,n+1$ and $\nn$ with $\Sigma$ separation everywhere else above two. Thus $\PI n$ uniformization holds and $\SI m$ separation holds for every $m\ge3$ except $n+1$. At $n$ it follows by duality. At $n+1$ projection gives $\SI{n+1}$ uniformization, so reduction rules out $\SI{n+1}$ separation. This answers~\cite[\S11, Question~5]{H}, which asks for some such $n$. The forcing can depend on $n$.

There is an additional freedom even with \emph{both} separation and reduction fixed as in D. Choose disjoint ground sets $I,J$ of odd degrees at least three. At pairs beginning in $I$ keep both uniformizations of D, in $J$ keep only the even one, and elsewhere above two keep neither. These are precisely the three paired rows. The excluded fourth choice contradicts projection. Infinitely many switches in either direction are possible.

\headerline{A fixed-oracle distinction}
In the last row of the classification table a pair of disjoint sets described from $a$ always has a separator if we allow a further parameter. Fix any real $a$ in the resulting extension. At least one side has a pair described from $a$ with no separator definable on both sides from $a$ alone, by Section~\ref{logic}. Thus the obstruction concerns the parameter of the answer even when we have fixed the entire universe and the complexity of the input. In the other eight rows a negative assertion is witnessed already without an oracle and survives the use of arbitrary real parameters.

\headerline{Spaces}
All spectra transfer to Baire space by coding a sequence by its graph in $\omega^2$ and a binary real by the corresponding sequence. Both ranges and inverses are arithmetic. Relativize quantifiers to the ranges, require embedded outputs for graphs, and recode extra parameters independently. For a total example on Baire space use the coordinatewise parity of the input and require the output binary. Restriction to binary inputs would pull any forbidden refinement back. These arguments preserve the number of real quantifier blocks.

\subsection{A guide to the recurring notation}\label{guide}
To read the proofs, keep two questions separate. What is the complexity of a formula in the final extension? What can we ensure now about its truth in that extension? The first question concerns definitions on reals. The second is a question about forcing, and its answer can use much more information. In particular the searches below need not themselves be projective.

\begin{center}
\small
\begin{tabular}{@{}lp{.73\linewidth}@{}}
\toprule
Notation & Role in the proof\\
\midrule
$X\to Y$ & An enlargement of a partial construction preserving specified decisions.\\
$\B_X$, $\pi_X$ & The Boolean algebra of the order at $X$ and projection back to it.\\
$\bd_m$ & The allowed states and arrows just before handling degree $m$.\\
$S_j(v)$ & A test at a state for a universal formula with arguments $v$. With no argument, $S_j$ denotes the separation spectrum.\\
$M_j$, $D_j$ & Marks at a state and the existential formula intended to read them.\\
$h$, $e$ & Addresses for recording an answer and for passing information to the next degree.\\
\bottomrule
\end{tabular}
\end{center}

In Part III, for example, an address can name a prospective pair $(x,y)$. A mark at that address can record a choice by an existential definition. A protected omission can record one by a universal definition. At an auxiliary address $e(a,t)$ the same omission does something else as well. The formula
\[
                    \exists t\ \neg D_j(e(a,t))
\]
reads the omission as a mark for $a$ one degree higher. This is how the next problem inherits a supply of marks. The choice at the present degree has to leave that supply usable.

In Part V the addresses grow to accommodate witnesses of a different size. The solution is still a real. This difference permits us to organize the work one degree at a time, without the paired stages that occupy much of Part III.

\parthead{II}{Coding choices by reals}
\section{The common forcing and its real codes}\label{forcing}

Our construction repeatedly faces a problem of memory. Once a solution has been chosen, a formula in the final universe must be able to recognize it. We shall record real arguments one at a time. The decisive fact is the converse in Lemma~\ref{template}. Even a real assembled from many records cannot pass the test for a subject that was never recorded.

Work initially in $L$. Statements about generic extensions are understood in the usual forcing sense, equivalently via the forcing relation. Write $\nu=\omega_1$, let $\lambda$ be a cardinal of uncountable cofinality, and put $\Theta=\lambda^+$. Theorem~\ref{joint} uses $\lambda=\nu$. The trees, almost disjoint sets and private columns below always have index bound $\nu$, even when the number of steps is much larger.

A \emph{slot} is one step of an iteration and its \emph{subject} is a real named before that step. We want a fixed definition, with no mention of the iteration, for the set of subjects. We use the independent tree method of Hoffelner~\cite[\S\S2--5]{H}, with a different coding test. We prove its exactness directly. This lets us control what happens when the same finite pattern of conditions is moved to other columns in Section~\ref{stability}.

Use independent normal splitting Suslin trees as in~\cite[Theorem 2.2 and the following normalization]{H}. Index them by $(\gamma,n,b)\in\nu\times\omega\times2$ using the ordinal rank of tuples ordered by maximum and then lexicographically. Nodes on level $\alpha$ have numbers $\omega\alpha+k$ for $k<\omega$. We use the following precise definability fact. Strict comparison of two node codes on an indicated tree is given by a fixed $\Sigma_1$ formula with parameter $\nu$, correct in sufficiently large transitive $H(\theta)$ when $\omega_1^L=\omega_1$. Write $B$ for the finite support product adding branches. It is ccc by finite independence and a $\Delta$-system argument. Where no extra root is present we also write $P^0=B$.

\subsection{Obtaining exactly the tree data used here}
For completeness we give the simultaneous diamond construction behind the tree input. It will also explain why the comparison formula can be used with a diagram of size $\nu$. Only the tree family constructed together with that formula and diagram is used below.

In $L$ use the coherent canonical order, with earlier levels first. At an infinite limit $\delta<\nu$ choose the least pair $(X,C)$, with $X\subseteq\delta$ and $C$ club in $\delta$, such that $X\cap\alpha\ne X_\alpha$ at every infinite limit $\alpha\in C$. Put $X_\delta=X$ or use the empty set if the search fails. This recursion is definable over $L_\nu=H(\nu)^L$ by condensation, since all proper initial runs are hereditarily countable. A least counterexample at $\nu$ to the resulting diamond would belong to a countable elementary submodel of a large $L_\theta=H(\theta)^L$ containing the sequence. Its intersection with $\nu$ is a limit point $\delta$ of the counterexample club, hence belongs to it. Condensation collapses the model to an initial segment, the sequence to its actual restriction, and the pair to its restriction at $\delta$. Every earlier candidate is in this segment and the avoidance test on these data is absolute. Thus $X_\delta$ is precisely the alleged missed restriction, a contradiction.

On each tree start with countably many minimal nodes and split every node into countably many successors by recursive pairing. Use a separate top element for forcing. At a countable limit $\delta$ the default level consists of countably many distinct cofinal paths covering all earlier nodes, numbered as above. Take the least constructible such labeled system for the individual tree. To vary the default, read $X_\delta$ as a finite list of distinct indices below $\delta$ and an antichain of equal-height tuples in those trees restricted below $\delta$. Use tagged ordinal tuple ranks with an arity field. On a club, restriction agrees with truncation by closure under the coding and decoding operations. If the antichain is maximal in this truncated product, require every tuple at the new level to extend an antichain member. Take the least joint labeled system on these trees meeting the requirement. Use defaults elsewhere and on malformed data.

For existence give each path label a starting node, covering all nodes so far. In countably many finite steps activate all labels, extend each to cofinally many heights, separate labels on the same tree by splitting, and visit each tuple of labels with one label on each listed tree. At this visit raise the current nodes to a common height and extend the tuple past an antichain member by maximality. Subsequent steps preserve the visit. Normality is maintained. In any finite product the tuples at equal heights are dense. A maximal antichain among them restricts to a maximal one at club many countable limits, by closing under choices of compatible members. Diamond guesses its code at such a limit with the correct indices. The new level then prevents any further member. Thus the product is ccc.

To compute a comparison take a countable bound above the index and heights. Carry out the recursion below that bound. At a limit the only joint choices involve indices below that limit, and defaults are individual. Consequently increasing the bound cannot change the answer. This is a fixed first-order computation over $L_\nu$. Its positive existential set presentation supplies the constructible hierarchy through $\nu$ and level satisfaction tables. Check the empty level, both inclusions for definable subsets, unions at limits and the satisfaction clauses by bounded quantifiers. Supply finite assignment domains by length with the extension and restriction clauses and finite computations for the syntax. The final first-order test is relativized to the supplied $L_\nu$. Induction on levels and uniqueness of satisfaction force every such hierarchy to be the true one. These witnesses exist in sufficiently large $H(\theta)$, giving precisely the promised comparison at the true $\nu$.

\subsection{The step that records a subject}
Let $(d_\xi)_{\xi<\nu}$ be an almost disjoint family of infinite subsets of $\omega$, specified below. Each slot computes a set $Y\subseteq\nu$ from its subject, its private column and the common branches by fixed Boolean expressions, allowing set joins. A condition at this slot has a finite stem $s\subseteq\omega$ and finite guards $F\subseteq\nu$. All such labels are available. Enlarge both components subject to
\begin{equation}\label{guard}
       (s'\setminus s)\cap d_\xi=\varnothing\qquad(\xi\in F\cap Y).
\end{equation}
Equal stems give centered families. The generic stem union $r$ codes $Y$ by finite intersection with $d_\xi$. To force finiteness add the guard. For $\xi\notin Y$ add arbitrarily late digits in $d_\xi$ avoiding all other old guards. We ensure $Y$ is infinite.

\subsection{Templates and projections}
Use $\Theta$ for the supply of slots. Let $I$ consist of at most \(\lambda\) slots from \(\Theta=\lambda^+\), in a transitive well-founded dependency relation, with real names on the predecessors. Use
\[
 C_I={\rm Fn}_{<\nu}(I\times\nu,2)^L
\]
and \(B\), then write the names using finite support in a well-order extending dependency. At slot \(s\) use column \(s\) and the labels of \eqref{guard}. A concrete comparison requires the stronger prefix to force every nonmembership in \(Y\) needed there. An optional dummy slot writes a fixed subject outside the address ranges. Use all non-dummy slots as initial occurrences.

The concrete triples consist of a countable closed condition, a finite branch condition and a finite map of labels. Density follows by deciding the last label in its prefix and inducting, since finite supports are bounded at limits. A closed part contains the full predecessors of each retained slot. One can also keep arbitrary extra bare columns. We verify completeness of the restrictions and independence over their intersection. The comparison at a retained slot uses its own column, all branches and its predecessors only. By induction the smaller prefix is complete with restriction as projection. A Boolean bit of this part forced by a prefix is already forced by the restriction, since an opposing extension lifts. To lift a strengthening of a restriction replace the retained data, keeping the omitted labels and complementary column assignments. New and changed labels are justified inside the part. Unchanged ones compare reflexively. This proves both the projection assertion and independence of the chosen linear extension. At limits only the label coordinates need a common bound. Over an intersection generic, representatives of two quotient conditions can have their common restrictions strengthened to agree in the filter. Their union is then legal and comparisons are componentwise. This gives the quotient product on the union, also for a large shared root. Renaming transports the whole construction, including the columns.

In \(L\), \(\lambda^\omega=\lambda\). For a successor use GCH at the predecessor and exponentiation. For a limit a countable range is bounded and for infinite \(\rho<\lambda\), \(\rho^\omega\le 2^\rho\le\lambda\). The closed order is countably closed, of size at most \(\lambda\), and \(\nu^+\)-Knaster by the countable-support delta-system lemma under CH, thinning to equal root values. Thus it preserves all cardinals and cofinalities. \(B\) is ccc by finite independence and the finite delta-system lemma and remains ccc after this closed forcing. Otherwise a descending recursion of length $\omega_1$ deciding successive members of an uncountable antichain would already give one in the ground. Each label order is centered on each fixed stem, so the tail including \(B\) is ccc. The whole order has a dense presentation of size at most \(\lambda\) and is \(\nu^+\)-cc.

After the closed forcing the ccc tail's concrete conditions all come from a fixed ground pool of size at most \(\lambda\). An antichain name for a real is encoded by a countable sequence of these data and digits, already in the ground by closure. Hence \emph{every} state forces \(2^\omega\le\lambda\), including singular \(\lambda\). More generally the \(\nu^+\)-cc gives at most \((\lambda^\nu)^\tau\) nice names for subsets of each infinite \(\tau\ge\nu\) on this presentation. In particular at \(\lambda=\omega_3\) we have \(\lambda^{\omega_2}=\lambda\) in \(L\), bounding both higher powers by \(\lambda\). We do not assert \(\lambda^\nu=\lambda\) at cofinality \(\nu\). Once the lower bound $2^\omega\ge\lambda$ is attained, for every infinite ground cardinal \(\tau\ge\nu\) the final value of \(2^\tau\) equals \((\lambda^\tau)^L\). The displayed upper bound simplifies to that value. For the converse all old functions \(\tau\to\lambda\) inject into sequences of \(\tau\) binary reals, and their ground cardinality is preserved. In particular at \({\rm cf}(\lambda)=\nu<\lambda\), König and GCH in \(L\) give \(2^\nu=\lambda^+\) in this construction.

A last dummy adds a real fresh over the preceding order, including over its extension by the new bare column. Decide an unguarded index in the infinite \(Y\), choose a digit of its almost-disjoint set outside the finite stem and all old guarded sets, and decide the old candidate's bit. One can add this digit or forbid it forever by adding the guard. This argument works below any condition. In Section~\ref{scaleup} we arrange \(\lambda\) distinct reals by using \(\lambda\) such steps. This lower bound requires no advance assertion about the number of reals in short templates.

At a union of cofinality \(>\omega\) every concrete condition is bounded, counting its closed coordinates too. Every real agrees \emph{locally} with a bounded name. In the closed extension the deciding ccc antichains have countable union of label supports, bounded at some member. All retained slots there have full memories. The antichains are maximal there by completeness. Freeze the list and bound by a closed strengthening. Its additional countable support is bounded at a possibly larger member. The same list gives a name there on that cone, using the complete projection and the fact that the remaining closed coordinates are independent of that member. Explicitly, after its closed generic the member's concrete comparisons are unchanged by the extra closed factor, since the recursion uses pulled-back names and expressions. Nonmaximality of a fixed list in the smaller tail would be witnessed by a concrete condition and survive to the full closed extension. This proves local boundedness without a global bound on supports of raw names.

\begin{lemma}[Template facts]\label{template}
Closed parts embed completely and their quotients over the intersection form a product in their union. The order preserves cardinals and cofinalities, has density at most $\lambda$, and forces $2^\omega\le\lambda$. For $\lambda=\nu$ it preserves $\GCH$. There is a fixed lightface $\PI2$ test $\Psi$ such that in every such extension, for all reals $w$,
\begin{equation}\label{reader}
        D_3(w)\ \longleftrightarrow\ \exists r\,\Psi(w,r)
               \ \longleftrightarrow\ w\text{ is the subject of a slot}.
\end{equation}
\end{lemma}
The calculations above prove the structural and size assertions. We now give the promised family and prove the last assertion, including for the empty template.

\section{Recognizing the subjects}\label{writer}
The test will ask very small models to read a diagram and fragments of branches. A bound encoded in each row will force the model to stop at a correct initial segment of the diagram. For the converse we shall extract actual branches from the bits of any purported witness.
\subsection{Guards}\label{writer1}

In $L$ enumerate the binary reals as $(e_\xi)_{\xi<\nu}$ in the canonical constructible order. Recursively let $x_\xi$ be the first new real meeting every dense open set with a list of basic cylinders arithmetical in finitely many earlier $x$'s and finitely many $e_i$ for $i\le\xi$. At indices of even finite remainder require also membership in a prescribed basic cylinder, using the remainder to list every cylinder cofinally often. These are the \emph{permanent} indices. There are countably many demands at each stage, so Baire category gives existence. The sets $d_\xi$ of integer codes of prefixes of $x_\xi$ are infinite and pairwise almost disjoint.

Here is the precise property. Work in any outer model with the same \(\omega_1\) and no reals new over \(L\). Let \(M\prec H(\chi)\) be countable, containing the listings and family, and \(\delta=M\cap\nu\). Every finite tuple at distinct indices \(\ge\delta\) meets each dense open subset of the corresponding finite power of Cantor space with a basic-open code in \(M\). More generally it meets such an open set whenever the set is dense relative to a clopen neighborhood of the tuple and the neighborhood has a finite code. Indeed each code in \(M\) is some \(e_i\) with \(i<\delta\). In increasing index order the assertion holds even for dense open lists arithmetical in finitely many such parameters. To see the induction, for each basic last-coordinate cylinder require that the section over the earlier tuple meet that cylinder. This is a dense open demand on the earlier coordinates with an arithmetic list, by projecting basic boxes. Hence the last section is dense open, with list arithmetical from the earlier tuple and the parameters. The recursion meets it. Permute coordinates if necessary, and for the relative assertion add the complement of the neighborhood. Coincident indices are represented by repeating the corresponding variable. This proof uses no preservation of category after adding reals.

\subsection{One finite test}\label{writer2}

Use a fixed ground size-\(\nu\) diagram. In \(L\) take a size-\(\nu\) elementary substructure of a sufficiently large regular \(H(\theta)^L\) containing \(\nu\cup\{\nu\}\), and enumerate it bijectively by \(\nu\) with entry 0 the ordinal \(\nu\). Code its membership as \(R\) on \(\nu\). There is a ground club \(D\subseteq\nu\) of infinite limit ordinals \(\delta\) such that the restriction to the first \(\delta\) entries is elementary in the enumerated structure and its intersection with \(\nu\) is exactly \(\delta\). Take closure points for Skolem choices and for the two directions of the ordinal indexing. Also close under the fixed tuple codes and the node and tree index conventions. At such a \(\delta\), collapse of this restriction carries entry 0 to \(\delta\) and fixes every smaller ordinal as represented by its entry. By elementarity the comparison formula \emph{inside this collapse}, with parameter \(\delta\), gives the true comparisons on the indicated tree and node codes below \(\delta\). This uses elementarity of the diagram in the ground. We need no absoluteness of the tree formula at a false cutoff.

For a slot take its private \(g\subset\nu\) from the countably closed Cohen forcing. Use the fixed ground labeling \(\rho:[\nu]^{\le\omega}\cap L\to\nu\) bijective in \(L\), and put \(H_g=\{\rho(g\cap\alpha):\alpha<\nu\}\). We work initially over an \(\omega_1\)-preserving preparation with no new countable sequences of ordinals over \(L\). Each \(H_g\) is unbounded since \(g\) is unbounded. Distinct columns give countable intersections, since past a first disagreement no two sufficiently long initial subsets can agree, and the earlier subsets form a countable family. Each hit bit at a given ordinal is locally determined by a bounded initial segment of \(g\). For the candidate subset \(u=\rho^{-1}(\gamma)\), decide whether some initial subset equals \(u\) by looking through \(\sup\{\alpha+1:\alpha\in u\}\), also handling the empty subset.

Besides permanent bits, let the payload \(Y=Y(g,B_{\rm gen},w)\) have the following tracks. Address every position by fixed tagged ordinal tuple ranks of \emph{one} arity, padding with zeros before applying the parity injection. For example use the six entries \((0,i,j,0,0,0)\), \((1,\gamma,0,0,0,0)\), \((2,\beta,m,0,0,0)\), \((3,\gamma,n,b,\alpha,k)\) respectively for the four tracks below, and send their ranks \(\xi\) to \(2\cdot\xi+1\), reserving even indices permanently. The ranks and the addresses are below \(\nu\) and are absolute. Unused positions in the payload part have value zero.

\begin{itemize}
\item Code the entire ground diagram \(R\).
\item Code the flag set \(H_g\).
\item For each \(\beta<\nu\) store a real coding a well-order of \(\omega\) of type an infinite countable ordinal strictly above both the first member of \(D\) above \(\beta\) and the first member of \(H_g\) above \(\beta\). Use the larger ordinal plus \(\omega\), and a fixed constructible code for every such type.
\item For each flagged \(\gamma\) and each \(n<\omega\), store the graph of the level numbers of nodes of the generic branch on tree \((\gamma,n,w(n))\). All queries at other tree coordinates are zero. In particular a masked branch is not consulted.
\end{itemize}

A payload bit, after the column is given, is a constant or a Boolean combination of a subject digit and branch tests. For each fixed bit the column data required are bounded below \(\nu\), including the search up to the first hit for the bound tracks. Unboundedness of the column suffices here. The recipe is invariant under slot renaming. These rules have ground infinitary Boolean expressions, using joins over possible initial segments, first hits and the indicated tests. They commute with complete embeddings. With the finite almost-disjoint labels of Section~\ref{forcing}, the generic stem union \(r\) satisfies
\[
                 \xi\in Y\quad\Longleftrightarrow\quad
                      |r\cap d_\xi|<\omega .
\]
For inclusion add the guard, and for nonmembership extend on arbitrarily late members of \(d_\xi\) avoiding the finitely many other guarded sets. The permanent indices guarantee infinitude and the same fresh-real argument as there.

Define \(\Psi(w,r)\) for binary reals by the following universal test. In every countable transitive set model of a fixed recursive sufficiently strong \({\rm ZFC}^{-}\) theory with \(\omega_1=\omega_1^L\) internally, containing \(w,r\), perform the following checks with its first uncountable \(\delta\). To remove any convention about fragments, one can require Collection, Separation, Choice, the existence of the constructible hierarchy through \(\delta\), the canonical ordered listing of constructible binary reals there in type \(\delta\) exhausting the reals of \(L_\delta\), the guard recursion above through all indices \(<\delta\) with constructible outputs in \(L_\delta\), and existence of the indicated set recursions and collapses for well-founded set relations. These are fixed first-order requirements or recursive schemes true in sufficiently large regular \(H(\theta)\) of the intended universes. In such a transitive model the constructible listing is correct through its indicated length by the coherent end-extension convention. Induction yields the same guard reals because density of an arithmetically presented open list and meeting it are arithmetic tests, and any constructibly earlier candidate is present.

Read \(Y\) by the displayed finite-intersection test, using the model's guard reals. Require the diagram to be well-founded and extensional and its transitive collapse to take entry 0 to \(\delta\). Require the flags to be unbounded in \(\delta\). For every flag and digit require the node track on the indicated side to give one numbered node at each level below \(\delta\), with the actual coded comparison tuples required to belong to the collapse and with strict comparisons between levels affirmed by the fixed formula relativized to it with parameter \(\delta\). Use the tracks by their specified addresses. The bound rows need not be tested in the consequent. This is a finite lightface \(\Pi^1_2\) condition. Failure is witnessed by a real coding a countable extensional model with satisfaction table, identified numerals and input reals, and the failure of the first-order checks. Well-foundedness is coanalytic and the other conditions are arithmetic in the code. No diagram, club or generic is named in the formula.

For an actual stem union the model gets the true bits at all addresses in range. For each \(\beta<\delta\) its entire bound row is available by the ordinal calculations below its first uncountable. It is a true well-order, hence internally well-ordered and isomorphic there to an ordinal below \(\delta\). Thus both next points are below \(\delta\), so \(\delta\in D\) and the flags below \(\delta\) are unbounded. The diagram and branch checks follow by the ground collapse calculation. The diagram is genuinely well-founded and the internal collapse is its true collapse. This proves emission.

Conversely, in any \(\omega_1^L\)-preserving universe where \(\Psi(w,r)\) holds, the same checks succeed at the \emph{true} \(\nu\) in a sufficiently large \(H(\theta)\). Otherwise collapse a countable elementary submodel containing the parameters to contradict the test. At the true cutoff an arbitrary diagram passing the check need not be the ground diagram. The comparisons it affirms lift by \(\Sigma_1\) upward absoluteness from its transitive collapse to the sufficiently large \(H(\theta)\), and by the tree input are correct there. In particular there are unboundedly many blocks with branches on the indicated sides. More precisely, the raw flag and node tracks computed from \(r\) provide those branches. At the true cutoff these tracks are absolute between our models having that same \(\nu\) and \(r\). This last fact is essential when omitting a particular branch.

\subsection{No false occurrences}\label{writer3}

Take the orders of Section~\ref{forcing} with countably closed private columns, this choice of $Y$, and optionally a common Knaster factor $Q$ at the root of the ccc tail. Assume \(Q\times B\) is ccc after the closed factor and its product with a deleted branch reinstated is ccc, as follows from Knaster and finite independence in our application. Factor out $C_I$ first and keep its entire generic fixed. In its extension, choose for each slot countable maximal antichains in the \emph{ccc} prefix deciding its subject digits, using concrete branch and finite-label data. For detection, start with countable antichains for \emph{both} an arbitrary proposed \(w\) and an arbitrary witness \(r\). Add every label position in those antichains, and for every included position add every position from its subject antichains. Iterate this operation through \(\omega\). The resulting \(J\) is countable, with the induced order a countable ordinal. Keep the whole branch forcing. There is no requirement that the union of original memories be small.

In that same closed extension, recursively build the restricted iteration using exactly the selected antichains as names. The following check is useful because subiterations of arbitrary iterands need not be complete. At a retained slot its antichains use earlier retained positions only. The earlier embedding is complete and agrees on these concrete conditions, so they are maximal in the smaller prefix and give the identical subject. The column is fixed, and the expressions therefore yield the identical label order. Add that factor to both sides. At an omitted slot extend only the large order. More explicitly, for all slots choose the indicated antichains, and take transitive closure of their supports as new memories by recursion along the order. Inductively each name belongs to its new memory by the maximality argument. The restriction-and-replacement proof of Section~\ref{forcing} with these memories applies simultaneously to all closed subsets, including at limits of countable cofinality. This verifies the completeness used in the induction. Thus the detection pair is in the selected extension, and all selected targets have their actual values. Shoenfield absoluteness~\cite[8F.9--10]{Mosch} transfers $\Psi(w,r)$ for this particular pair. Thus in seeking a false occurrence it suffices to exclude one in the selected extension.

Suppose a condition in this small tail forces \(\Psi(w,r)\) and \(w\) different from every subject. Only countably many branch coordinates appear explicitly in the condition and these antichains. Avoid their blocks and all pairwise intersections of the countably many areas. By the preceding true-cutoff conclusion a refinement chooses a flag \(\gamma\) outside this countable exception. At most one writer uses its area. If one does, choose a differing digit, and otherwise any digit. Decide the queried side. Let \(T\) be that individual tree.

The refinement itself might now mention \(T\). This does not prevent deleting it. Here is a precise cone argument. Use a refinement forcing these facts by the forcing theorem. In particular the flag is an arithmetic finite-intersection test on \(r\) and may require more than finitely many digit decisions. We may retain the entire refinement, including its \(T\)-coordinate, in a \emph{product} with \(T\). In the alternative iteration replace only the missing branch's signal bits by zero, use exactly the listed positive joins of earlier concrete conditions for all names, and omit \(T\) from the branch product. This is a genuine smaller order since no listed condition mentions \(T\). Put \(T\) back as an independent product factor.

Below the refinement the two full cones coincide. At each step the earlier prefix of the refinement already forces avoidance at the current slot, by projection from the original order. In the common earlier cone the subject bits computed as joins agree. More explicitly, for any stronger condition there, comparison with \emph{any} listed concrete entry is the same by induction, including an entry outside the cone. The tests concern only the stronger prefixes and old guards. Thus the local Boolean joins agree. The writer masks the omitted coordinate on this cone, so the payload bits agree and comparison with any concrete label is identical. This proves the induction, starting with the ordinary product and taking finite supports at limits. It also identifies the two real names there. No assumption that the refinement's own support missed the selected coordinate has been made.

The smaller order leaves \(T\) ccc. The product of the root and remaining branches with \(T\) is ccc, and the subsequent finite-label iteration has a Knaster presentation over the root and remaining branches by the finite delta-system and identical-stem argument. A splitting Suslin tree remaining ccc cannot have a cofinal branch. But \(w,r\) are in this smaller extension, and in the product cone the particular flag and the node track from \(r\) give just such a branch. The true-cutoff track, levels and actual tree order are the same in the smaller extension. This contradiction proves exactness for all reals, including names acquired at the last union.

This proves Lemma~\ref{template}. In transferring the test to a smaller iteration we used absoluteness of the $\PI2$ matrix for a specified pair. There was no need to reflect an arbitrary existential quantification of that matrix.

\section{Which decisions persist}\label{states}
Consider $\exists y\,A_2(x,y)$ with $A_2$ a $\PI2$ test. A particular witness is safe by Shoenfield absoluteness. To certify a negative answer we must know which later extensions could supply a witness. Once this has been settled, the negative answer can itself be used under an existential quantifier at degree four.

Call the starting degree of a block in the table on page~3 a \emph{boundary}. At each boundary we specify which enlargements are permitted. The records constrain those enlargements. They add no forcing factors.

\subsection{Possibility and products}

Let $\B_X$ be the regular open algebra of a template $X$. An arrow $X\to Y$ includes a closed part with its original names and may have additional requirements. We use Boolean values in the ground. A structural requirement holds with value one. An action below a given positive condition need only succeed on a positive strengthening, while its arrow must be legal everywhere. A name is \emph{old} over $X$ on the join of its equalities to names from $X$, and fresh on the complement. We write $Z^X$ for the set of reals of the template extension. An old set is carried as that set, without reinterpreting its definition on further reals.

Write $\pi_X q$ for the least element of $\B_X$ above $q\in\B_Y$. Projections preserve joins, compose and commute with restriction by an element of $\B_X$. For a specified class $\mathcal C$ of arrows put
\begin{equation}\label{poss}
   \Poss_{\mathcal C,X}(T)=
     \bigvee_{X\to Y\text{ in }\mathcal C}\ \bigvee_{\dot u}
                  \pi_X\vv{T(Y,\dot u)}_Y .
\end{equation}
The inner join allows any requested witnesses. Below a condition meeting this value one may take a whole arrow and a witness on an endpoint refinement. Restriction to a region of equality commutes with the calculation. Thus such tests give extensional names by weighting real names with their test values. Use mixing for partial functions and ordinal values. We take slots from $\Theta$ and at most $\lambda$ per diagram. Concrete presentations, bit names on these, weighted sets and graphs, and histories of size at most $\lambda$ and rank below $\Theta$ are sets. All definitions commute with transporting these data by slot renaming. In particular a copy can be made disjoint outside a specified source, fixing all its names.

An independent diagram is indexed by a well-founded meet semilattice of size at most $\lambda$, with arrows along comparabilities and literal template intersections at meets. Its union is a template, since all predecessors of a slot lie in any member containing it. %
\begin{lemma}[Intersection]\label{meet}
In any completion containing this union as a closed part, conditions on two members are compatible exactly when their meet projections overlap. A real common to both comes locally from the meet, as does a common set of reals.
\end{lemma}
\begin{proof} Indeed on a rectangle forcing equality of two names, opposite possible decisions on one side contradict a decision of the corresponding bit on the other. The same holds for common sets of reals, first applying the real assertion to each element and then the rectangle argument to membership of each meet real. \end{proof}
Equip states with a choice function $\chi_X$ on nonempty sets of reals. Retain old choices along arrows. They agree in a diagram by the meet assertion and can be extended arbitrarily on other sets. No such choice is read by a projective formula.

\begin{lemma}[Independent copies]\label{copies}
Suppose any independent family of at most $\lambda$ extensions over $X$ admits a completion containing its template union as a closed part. For an event of value $b$ on one extension take $\lambda$ independent copies of that extension over $X$. In the completion the join of the copy values in every tail of the copies is $\pi_X b$. A real witness fresh over $X$ on $b$ has distinct values in distinct successful copies.
\end{lemma}
\begin{proof}
Work first in the literal union. A concrete condition below the projection touches only countably many copies off $X$. Take the entire union of those parts with $X$. Its projection to $X$ permits the event in an untouched copy of arbitrarily large index, so the two conditions combine. This gives the lower bound, and the upper bound is immediate. Completeness transfers the equality, even to conditions using later slots. Distinctness follows by intersection. The same proof permits $\le\lambda$ pointed extensions and their copies simultaneously, giving the join of the projections at each requested test.
\end{proof}

\subsection{Passing from one degree to the next}

At each degree use disjoint recursive tuple addresses $h_n(u,v)$ and $e_n(d,t)$ with arithmetic ranges and inverses, and a dummy outside both. A special address below is a disjoint recursive subrange of $h_n$ unless otherwise stated. Write $\addr_n$ for the allowed subjects at a degree, including the entire $e_n$ range. On the bottom range ignore the dummy, even though its real passes the test for a subject. At later stages a single missing auxiliary address will be the label of an occurrence. Set
\begin{equation}\label{next}
           D_{n+1}(d)\ \longleftrightarrow\ \exists t\,\neg D_n(e_n(d,t)).
\end{equation}
Each $D_n$ is lightface $\SI n$. Use universal $\PI j$ presentations $A_j(v)$ with assignment and code packed into $v$ and $\neg A_j(v)\leftrightarrow\exists z\,A_{j-1}(p_j(v,z))$ for $j>2$. These may be constructed recursively starting with a universal $\PI2$ formula. We use the specified presentation throughout, without identifying equivalent formulas at intermediate stages.

For a binary universal presentation we write $A_j(u,y)$ with $u$ coding the formula, parameter and input. Choose the universal system recursively so that its complement is $\exists z\,A_{j-1}((c,\lft{x,y}),z)$ for $u=(c,x)$, using arithmetic recoding of the free variables. The base at two uses the satisfaction-table convention of Section~\ref{logic}. Every finite formula has the requisite slice by induction. A point means a real. Below we use $S_j(v)$ with an argument for a certificate, distinct from the separation spectrum $S_j$.
We write $E(B)$ for existence of a witness carrying the preceding certificate for the matrix of an existential presentation $B$. In one-place constructions we may use different disjoint recursive subranges of the selector range, reserving the entire auxiliary range. An unused dummy is outside every range. The recursion \eqref{next} follows~\cite[\S5]{H}.

\subsection{The induction at a boundary}\label{boundary}

Boundaries $m$ are the beginnings of the blocks of the parsing in Section~\ref{intro}. Write $\bd_m$ for the states and arrows available there. A state carries the entire earlier structure, and an arrow is an arrow at every earlier boundary after forgetting the subsequent data. We give the requirements explicitly.

\begin{enumerate}
\item Arrows include identities and compose. The data are invariant under renaming. A current occurrence has a label and a subject in $\addr_m$. The predicate $M_m(w)$ says that some occurrence has subject $w$. Labels are slots at the bottom and points thereafter. Old labels keep their status and subject, so a new occurrence has a fresh label. A \emph{neutral} arrow adds no current occurrence. There are neutral arrows giving a fresh point, and for any old subject one can add a single occurrence on any specified Boolean region of the source, adding none elsewhere.
\item Every nonempty independent diagram of states with arrows at this boundary has a \emph{plain completion}, with arrows from the members, containing their literal template union as a closed part and having precisely the union of current occurrences. Extra slots can be needed for earlier degrees. For an increasing chain of cofinality $>\omega$ one can take the literal template union with the inherited records and any coherent extension of the choices.
\item For $2\le j<m$ we have Boolean tests $S_j$ for the universal instances $A_j$, called certificates. Positive tests persist under arrows. The bottom test is truth of the $\Pi^1_2$ matrix. For $j\ge3$ write
\[
       E_j(u,y)=\exists z\,S_{j-1}((c,\pair{x,y}),z),
                       \qquad u=(c,x),
\]
with the normal-form substitution understood also for ordinary formulas. $S_j$ excludes $E_j$. Densely on failure of $S_j$ a neutral arrow gives a particular witness to $E_j$. More precisely, under each positive condition in that failure region one can find an arrow and an endpoint condition projecting below the original one and forcing the particular witness. Earlier requests to mark permitted addresses and to defeat proposed reductions can likewise be performed neutrally, with success persistent under all arrows. Permissions in these requests are frozen on old data.
\end{enumerate}

At a transition from $m$ to $m'$ we require a little more of (ii). Start with \emph{any specified} plain $\bd_m$ completion of the projections of the family at $m'$. The new completion must extend that very state by a $\bd_m$ arrow. For the empty family start from any state with no current occurrences and produce one with no occurrences at $m'$. The empty-family clause need not preserve the absence of lower marks.

\begin{lemma}[Reflection]\label{reflect}
Each earlier certificate has its entire Boolean value preserved by an arrow at a boundary where (i)--(iii) hold.
\end{lemma}
\begin{proof}
The base follows from Shoenfield absoluteness. Otherwise if a condition at the endpoint made a former failure positive, use (iii) below its source projection to obtain a counterexample on another arrow. Make the two extensions independent over the source and complete. The conditions can be realized together by Lemma~\ref{meet}. The positive test and the actual lower witness persist, contrary to exclusion.
\end{proof}

At $\bd_3$ take the templates just proved with $\chi$ and the closed inclusions respecting it. Use nondummy slots as occurrences. For a conditional request add a slot with the named target on the region and dummy elsewhere. A dummy alone gives freshness. Literal unions with coherent choices work for all diagrams. This proves (i)--(iii) by Lemma~\ref{template}.

\headerline{Size and scheduling}
All searches below are set searches in the current ground. Take slots in $\Theta=\lambda^+$ and use at most $\lambda$ at a time. A pool of concrete conditions is given before the legality tests by the possible supports and entries. Subsets of products of this pool with digit positions and values suffice for names for points. Use sets of weighted point names for sets of points and their weighted graphs for partial functions, choices and dates below $\Theta$. Ground well-orders give witnesses to all recursions. The order on slot indices is never an argument of a test. Unions, disjoint copies and renamings of at most $\lambda$ presentations fit these bounds.

At each state take a surjection name $e$ from $\lambda$ onto its reals and list its concrete dense set in length $\lambda$, allowing repetitions. For an enumeration without repetitions work on the active domain
\[
 I_e=\{\xi<\lambda:\forall\eta<\xi\ e(\eta)\ne e(\xi)\}.
\]
An assignment at index $\xi$ is made only on its active Boolean region. This convention is essential for small states at a large continuum. In a construction of length $\lambda$, schedule all finite tuples of earlier stage indices and list indices, together with any natural-number codes and a repetition index $<\lambda$, at distinct later stages. Well-order these requests in type $\lambda$ and give each an unused stage beyond its finitely many bounds and the repetition index. This works for singular $\lambda$ too. At the final union a condition can be refined to a bounded concrete condition, and a point can locally be identified with a bounded name. One can decide its index by a further strengthening and again take a bounded condition. This is why the scheduling uses \emph{conditions} together with indices. We have no list of all raw names of length $\lambda$ in the ground.

\parthead{III}{The nine classical cases}
The first three rows of the table give reduction on exactly the same sides. They differ in how long one waits to choose a real. In row 1 we must protect a solution as soon as its rank is available. In row 2 an extra existential quantifier lets us wait for another real. In row 3 we can arrange for a putative choice to be repeated in independent extensions. We begin with the simpler single step in row 4.

Sections~\ref{single}--\ref{search} work for all the sizes $\lambda$ of Section~\ref{forcing}. For Theorem~\ref{joint} throughout this part take $\lambda=\nu=\omega_1$ and $\Theta=\omega_2$.

\section{One degree at a time}\label{single}

For Theorem~\ref{continuum}, $\nn$ requires just the two negative reduction tests. For the joint theorem use the $\s$ case here and the refined negative constructions below. We treat $\s$ and $\nn$ together until the last diagonal argument. An omission of $e_m(d,t)$ becomes a mark of $d$ at $m+1$. The difficulty is to allow arbitrary future marks there without losing earlier decisions.

\subsection{Closure under possible witnesses}

For $\s$ require that
\[
    f_X(u)=\pair{y,z}\quad\longleftrightarrow\quad
                     M_m(h_m(u,\pair{y,z}))
\]
define a partial function, and that each value have the certificate $S_{m-1}$ for the matrix witnessing $\neg A_m(u,y)$. Denote this latter test by $C(u,\pair{y,z})$. Call such states admissible. For $\nn$ every state is admissible. In the following discussion consider the auxiliary addresses $e_m(d,t)$, and for $\nn$ also the two test ranges $c_m(i,x)$. Prescribe a set $F$ of unmarked addresses among these by a name at $X$. Its auxiliary members must have $d\in\addr_{m+1}$.

For a $\Sigma^1_m$ instance $R=\exists z\,Q(z)$ in normal form let $T(X,F,R)$ be the possibility of a particular $S_{m-1}(Q(z))$ witness using \emph{all} $\bd_m$ arrows to admissible endpoints omitting $F$ everywhere. No closure of the endpoint is required. A negative answer persists if we take such an extension and enlarge the unmarked set under protection, by composition. A positive answer yields a lower witness on a refinement. Once obtained, the witness persists on every lower arrow.

Call an admissible state closed for $F$ if exactly $F$ is missing on the indicated ranges and, for $\s$, for every $u$ in the state,
\begin{equation}\label{sigma}
  \operatorname{Poss}_{X,F}(\exists v\, C(u,v))
                   \quad\Longrightarrow\quad u\in\dom f_X.
\end{equation}
The possibility uses exactly the same extensions as $T$. Consequently \emph{undefinedness} on an old input is preserved in every admissible extension respecting $F$. An assignment would have supplied the missing evidence. Defined values are preserved by functionality.

\begin{lemma}[Closure under possible witnesses]\label{closure}
Every admissible state avoiding the prescribed $F$ has a $\bd_m$ extension closed for exactly $F$.
\end{lemma}
\begin{proof}
Construct an admissible chain of length $\lambda$ omitting $F$. At limits take plain lower completions, literally at the last union. No new current marks occur at these completions except those from the chain. Two conflicting assignments would occur together at a stage, and the certificates of all assignments persist.

Schedule every indicated address and add its mark on the region where it is still missing outside $F$. For $\s$ also schedule each earlier input $u$ with every earlier dense condition $p$. From the current state ask if some tested extension has evidence $C(u,v)$ on a positive $q\le p$. If so take the whole extension, refining $q$ to obtain a particular $v$. Add $h_m(u,v)$ exactly on the part of $q$ where $u$ is still unassigned. There is now an assignment throughout $q$, and the new state is admissible everywhere.

At the last union every address occurred earlier locally. Suppose \eqref{sigma} fails on a condition. Localize $u$ to an earlier list entry, then refine to a bounded concrete $p$ witnessing failure. A successful search at a visit of this pair would leave an assignment on a positive part of $p$. But the actual rest of the chain followed by the alleged witnessing arrow at the union is itself among the tested extensions at that visit. Thus the search could not have failed either.
\end{proof}

\subsection{Transport to the next boundary}

Take closed states as $\bd_{m+1}$, and take lower arrows preserving their old omissions. Only an auxiliary omission $e_m(d,t)$ is a new kind of occurrence, with this point as label and $d$ as subject. All old labels are settled by mark or omission. For an independent diagram start with the specified plain lower completion. An omission on one member cannot meet a mark on another. The address would be in the meet by Lemma~\ref{meet}, where it had already been settled. A shared input to $f$ also belongs locally to the meet, where both a value and its absence bind both sides by \eqref{sigma}. Hence the completion is admissible and avoids the union of the omissions. Close with precisely this union. This proves the strengthened completion assertion. With an unmarked start use $F=\varnothing$.

On a chain of cofinality $>\omega$ every address in the literal lower union is locally old somewhere. A further witness as in \eqref{sigma} composes back to the earlier state for an old input, so this union is already closed. For a conditional upper mark at $d$ add a neutral fresh $t$ below and close preserving just the old omissions and $e_m(d,t)$ on the requested region. The address is fresh by decoding. For neutral freshness omit the extra reservation. For any earlier neutral task perform it below and close with just the old omissions. The lower success persists throughout closure.

At a closed state put
\[
                 S_m(\neg R)=\neg T(X,F_X,R).
\]
Persistence follows by composition, exclusion by identity. For a failure obtain the indicated lower witness and close the endpoint retaining only the source omissions. This makes a neutral upper arrow and preserves the witness. This proves the certificate requirements. At an $\s$ the marked graph will give the desired choice by \eqref{sigma} as soon as the certificates and $D_m$ have their intended meanings.

\subsection{Two diagonals at a neither degree}

For $\nn$ put $c_i(x)=c_m(i,x)$ and $C_i(x)=D_m(c_i(x))$. We defeat reductions of $(C_0,C_1)$ on the $\Sigma$ side and of their complements on the $\Pi$ side. For each proposed reduction with its two parameter names and each condition $p$ in a closed state $X$ we give a neutral upper arrow with a permanent error on a strengthening. Begin by taking a neutral lower extension $Y$ with fresh $x$. Both addresses are outside $F_X$ and are unmarked. Decide the following two Boolean questions below $p$.

\headerline{Proposed $\Sigma$ halves $R_i$}
Test $T(Y,F_X\cup\{c_{1-i}(x)\},R_i(x))$ for $i=0,1$. If one test is negative, close missing exactly $F_X$ and $c_{1-i}(x)$. Only side $i$ applies but $S_m(\neg R_i(x))$ holds. If both tests are positive, take a witnessing arrow for the first, then choose a witness for the second below the positive projection of the first condition to $Y$. Make the arrows independent over $Y$ and take a plain \emph{lower} completion. The witnesses hold together on a joint condition. The union of marks omits $F_X$. Discard both temporary restrictions and close with just $F_X$. Both proposed halves hold, violating disjointness.

\headerline{Proposed $\Pi$ halves $H_i$}
Test $T(Y,F_X\cup\{c_i(x)\},\neg H_i(x))$. A positive test supplies an actual refutation. Close that endpoint omitting exactly $F_X$ and $c_i(x)$. The complement pair requires side $i$ alone. If both tests are negative, close omitting $F_X$ and both test addresses. By composition both $S_m(H_i(x))$ hold, again violating disjointness.

These are neutral operations since only test omissions were added. Each error uses fixed address decisions, a persistent positive certificate or a specific lower witness. Each therefore persists. In particular the case in which both witnesses are used requires compatibility only before the temporary restrictions are made permanent. This finishes (i)--(iii) for both single steps.

\section{Ranks for a pair of degrees}\label{chooser}

Fix a $\ps$ block at $m$. We write $A=A_m$, $h=h_m$, $e=e_m$, $E=E_m$. A \emph{lower} arrow in the next three sections is a $\bd_m$ arrow. The only fact about refutations used in the comparison argument is that a particular witness to $E$ persists on every lower arrow. At $m=3$ on the reals it uses $\Pi^1_2$ absoluteness. At a boundary following $\nn$ or $\s$ it uses precisely the old omissions retained by lower arrows.

The starting point is the thinning and stable-minimum argument in Hoffelner~\cite[\S9, in particular Lemmas 9.4--9.5]{H}. The new requirement is to \emph{reuse} the completed choice problem as the basis for arbitrary further ones. A completed object can have many independent continuations. Even the product of two of them can have new inputs belonging to neither. We leave such inputs undecided during products and introduce a second ordinal to say when new choices may be made.

\headerline{Why two ordinals occur}
Within a phase we repeatedly narrow the class of possible extensions. The first loss of a possible refutation gives a rank. Passing to a new phase lets us register a choice for an input left undecided in a product. Thus the rank measures the loss of an objection, while a date says when a particular choice was recorded.

\subsection{Two orders of comparison}

A phase is an ordinal $i\le\Theta=\lambda^+$. The last phase will be called the cap. At phase $i$ add to the lower state two names for partial functions
\begin{equation}\label{datetags}
 F(u)=(\beta,y),\qquad G(a)=(\beta,t),\qquad \beta<i.
\end{equation}
These entries, called tags, prohibit the addresses $h(u,y)$ and $e(a,t)$, respectively. At the cap require a uniform ground bound $<\Theta$ on the dates $\beta$ used in the state. Write $X|k$ for erasure of just the tags of this block of dates $\ge k$. No template, choice function or earlier decision is changed.

An $F$ entry is used only for a minimum that a new output could still attain. Stable minima use the choice function and need no tag. We shall arrange to mark every selector except the one protected in one of these two ways. The second function has no rank requirement. The intended rule is
\[
  \neg D_m(e(a,t))\ \longleftrightarrow\ G(a)=(\beta,t)\text{ for some }\beta .
\]
Thus \eqref{next} at $m$ will read the domain of $G$, leaving a way to choose the next records at $m+2$.

At a fixed phase a \emph{vertical} arrow is a lower arrow which leaves both functions unchanged on old inputs, \emph{including where undefined}, and satisfies the further rules below. Write $K_i$ for the final collection of such arrows at phase $i$. A \emph{horizontal} step, to be constructed later, increases the phase after using a $K_i$ arrow. It can assign previously untreated inputs. Erasing the new tags recovers that $K_i$ arrow.

For $k<i$ a face at $k$ of $X$ is a $K_k$ arrow $S\to X|k$. It is clear if no address prohibited in $X$ by a tag of date $\ge k$ belongs to $S$, with Boolean value one in $X$. An address is in $S$ when it is old over its template. A covering of an occurrence by clear faces requires the join of the regions of membership of the specified point in these faces to cover the occurrence. The membership may be local. \emph{Every face used must be globally clear.} At the current phase, once $K_i$ is defined, a $K_i$ face is automatically clear.

States at $i$ must have legal projections at all $k<i$, with no prohibited address marked. For every $F(u)=(\beta,y)$ require
\begin{enumerate}
\item $y$ has the unstable minimum rank attainable at $u$ in $X|\beta$ at the end of phase $\beta$,
\item clear faces at $\beta$ cover $u$ on the region of this entry.
\end{enumerate}
We call these faces evidence. Both tests refer only to previously finished phases. The extra projections required of each vertical arrow at $i$ are membership in $K_k$ at every $k<i$. An arrow can add earlier tags on inputs new over its source. The erasure of tags does not erase marks. In particular the projections of an arrow to earlier phases see exactly the same increase in marks.

\subsection{Thinning within a phase}

At each phase we construct a decreasing sequence of classes $C_{i,\alpha}$, ending at equality with its successor. Order the indices $d=(i,\alpha)$ lexicographically. Use the full lists through their last indices at earlier phases. Given $C_d$ put
\[
 T_d(X,u,y)=\operatorname{Poss}_{C_d}(E(u,y)),\qquad
 r_d(X,u,y)=\min\{a\le d:\neg T_a(X,u,y)\},
\]
leaving the rank undefined when this set is empty. Evaluate earlier tests in their respective projections. In particular an actual lower witness to $E$ excludes every rank by the identity arrows. These are Boolean definitions. For instance the event that the rank is $a$ is the meet of the earlier positive tests and the failure at $a$.

Let $\Lambda_d(X,u)$ be the set of defined ranks through $d$ attained by some $y$ on some $C_d$ extension of $X$. Membership of an index is computed by \eqref{poss} with the rank equality at the endpoint. On the region of nonemptiness take the minimum. It is \emph{unstable} where some output fresh over $X$ can attain it, and \emph{stable} otherwise. In the stable case put
\[
 j_d(X,u)=\chi_X\bigl(\{y\in Z^X:y\text{ can attain the minimum by a }C_d
                      \text{ extension}\}\bigr).
\]
The set is nonempty locally by stability, since a witnessing name can then be identified locally with an old one. We will see that these are exactly the actual minimizing outputs of $X$. Use subscript $i$ for the terminal index of its phase. Say an input is resolved if it has an $F$ entry or a stable choice. The minimum need not exist.

Here are the generating rules for $C_{i,\alpha}$. Impose the state and vertical requirements above in every rule. Within the phase use only the indicated previously computed tests. Take the \emph{least} relation closed under the rules, so membership has a well-founded derivation.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Include identities and close under composition.
\item \emph{Free steps.} Keep the tag graphs literally unchanged. Use a neutral lower arrow or one conditional lower mark of an old subject. Respect the prohibitions. A selector mark at $u$ must avoid every defined $j_{(i,\gamma)}(X,u)$ at the source for $\gamma<\alpha$.
\item \emph{Completion.} For an independent diagram whose comparable arrows have been derived, take any plain lower completion with the union of the tags. Include all legs from the members. For two independent extensions the two arrows from the meet are premises.
\item \emph{Lift.} Given a clear face $S\to D|k$, $k<i$, and a $K_k$ arrow $S\to Q$ independent of $D$ over $S$, take any plain lower completion of the two sides over $S$. Unite the tags below $k$ and retain the tags of $D$ of dates $\ge k$. Include the arrow from $D$ to this state.
\item \emph{Block.} For $i>0$ admit $X\to Y$ if for some $b_0<i$ the following holds. Each old input with $\Lambda_r(X|r,u)\ne\varnothing$ at some phase $b_0\le r<i$ has an $F$ entry in $X$ or a stable choice in an earlier projection of $X$. In addition every mark new over $X$ must have its subject covered by clear faces of $Y$ at phases $k<i$.
\end{enumerate}

In (5) the indices $r$ are phase terminals. The rule will certify a whole run over an already resolved source. Its tail condition is what lets us cut such a run in Lemma~\ref{cutlemma}. A single intermediate thinning need not admit a lift.

For precision, fix an infinite cardinal $\tau$ bounding the set of possible arrows for this block, including underlying states, maps and names in \eqref{datetags}, before evaluating any ranks. No derivation or present rank table enters that set. For a given thinning iterate the positive inference operator from the empty set, taking unions at limits. All premises are sets. Each strict increase adds an arrow, so the least closure is obtained before $\tau^+$. At a limit of thinnings regenerate with \emph{all} previous free restrictions. Monotonicity in the allowed free generators gives descent, including at limits. Equality with the successor occurs before $\tau^+$ since otherwise each successor would lose a different arrow. Thus the lexicographic recursion is a set recursion. At equality $K_i=C_{i,\alpha}=C_{i,\alpha+1}$, and every member has a derivation using the free restriction for $\alpha$ itself. No bound of $\lambda$ on the length of a thinning list is needed.

\subsection{Why the rules can be used}

The checks in the next two lemmas and the guard lemma are by induction on phase in that order. In particular legality of products at this phase uses the conclusions for earlier phases only.

\Needspace{6\baselineskip}
\begin{lemma}[Completions and lifts]\label{geometry}
The stated completions and lifts are always legal under their respective premises. In a lift to $T$ the opposite face $Q\to T|k$ is clear.
\end{lemma}
\begin{proof}
In a completion a common input of two members is in the meet locally by Lemma~\ref{meet}. A tag on it in either member is the transported meet tag by vertical agreement, which includes absence. Thus tags unite functionally, each leg preserves old inputs and no marked subject from another member can be prohibited. A conflict would put the input of the prohibition in the meet. Extra lower slots contribute no current marks. At every $k<i$ the projected union is a completion by the earlier rule, using the same underlying lower completion. The test of each $F$ tag at its defining phase is preserved by the earlier invariance lemma. Its evidence composes into the projected union. Every additional prohibition has input outside the originating member, so cannot spoil this clearance. The union of at most $\lambda$ bounds at the cap is bounded in $\Theta$.

For the lift, inputs common to $D,Q$ belong locally to $S$. Any tag in $Q$ on such an input is already in $D|k$, and thus cannot conflict with a later tag of $D$. Every higher prohibited address of $D$ misses \emph{all} of $Q$, since otherwise it belongs locally to $S$ against clearance. This excludes a conflict with a mark of $Q$ and gives opposite clearance. New lower tags on either side have inputs outside the other. Projections through $k$ are completions, and projections strictly between $k$ and $i$ are lifts by induction. Hence the tests at defining phases persist. Evidence from $D$ is unaffected by added tags on new inputs. For evidence from $Q$ the additional higher prohibitions miss all of $Q$ as just shown. This proves the state requirements, as well as the required earlier arrows, without assuming a current rank comparison.
\end{proof}

\begin{lemma}[Two comparisons]\label{invar}
At $d=(i,\alpha)$ the following assertions hold.
\begin{enumerate}
\item Along a $C_d$ arrow the rank through $d$ of each old pair, including undefinedness, and $\Lambda_d$, stability and choice at old inputs have unchanged Boolean values.
\item Across a clear face $S\to D|k$, $k<i$, the rank of a pair in $S$ at the end of $k$ agrees with its rank through $d$ in $D$, including undefinedness. Wherever $\Lambda_k(S,u)$ is nonempty its minimum, stability and stable choice agree with those through $d$ in $D$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) compare each $T_a$ in its own projection. The given arrow is available there by descent or the earlier projection requirement. A witness farther on composes back. Conversely if an endpoint condition denied possibility above a positive source possibility, take a witnessing arrow below its source projection, make it independent, and complete by (3). The actual $E$ witness persists on the lower arrow, and the joint condition contradicts denial. Thus ranks agree. Now repeat the argument at $d$ with a particular rank in place of $E$, using the just proved rank invariance. This proves equality of the attainable sets. A fresh witness stays fresh over the opposite side by intersection, and one fresh over the endpoint was fresh over the source. This proves equality of the instability events. In the stable case every attaining name locally comes from the source. By rank invariance it is an actual minimizer there. No new minimizing point can be present at the endpoint, so the sets of minimizers agree and $\chi$ gives the same choice.

A stable choice at an earlier index of the same state continues unchanged. Indeed its actual old minimizers retain their earlier ranks. A smaller or fresh competing rank at most that minimum on a later arrow would be witnessed on the earlier projection. This argument also works between two phases of a fixed state.

For (ii), a defined rank transfers by (i) in the projection. An undefined rank at $k$ gives possibility of $E$ at the last thinning there. Lift a witnessing arrow by (4) across $D$, choosing the witness below the projection of any condition under consideration. This gives $E$ on a refinement at every later thinning, also in the intermediate projections, so no new first failure occurs. This proves the rank assertion before comparing minima.

Lift now a minimizing witness in a $K_k$ extension $Q$. Its rank transfers on the opposite clear face by the rank assertion. A better rank in a current extension of $D$ would already occur by projection to $k$ and composition from $S$. A fresh minimizer from $Q$ remains fresh over $D$ by intersection. Conversely a fresh minimizer over $D$ at this rank projects to one fresh over $S$. In the stable case every minimizing point in $D$ is already in $S$ on refinements, by the same projection argument. This gives equality of the sets and hence of the choices.
\end{proof}

There is deliberately no transfer of \emph{emptiness} in (ii). An $F$ entry, however, always has a ranked value and an unstable minimum at the current phase. Apply (i) at its defining date on the evidence face and then (ii) from that face, locally wherever it covers the input.

\begin{lemma}[Guard]\label{rankguard}
On a $K_i$ arrow no new selector mark hits a final stable choice at its endpoint. Consequently goodness, meaning that no mark hits such a choice, is preserved. From a good state any neutral lower arrow and any conditional single lower mark of an old subject avoiding the explicit prohibitions and final stable choices lift freely with unchanged tags.
\end{lemma}
\begin{proof}
Use the successor derivation at the fixed point. Free steps satisfy its last restriction and (i). For composition use (i) from the intermediate state. In a completion a new mark over one member comes from another member and is new there over their meet. Use the premise guard and (i). In a lift a new mark comes from $Q$ over $S$. Use the earlier guard and the opposite clear face. An unranked marked pair there remains unranked. A ranked one gives a nonempty attainable set there, so any relevant stable choice is the same at the endpoint. In a block use a covering face at $k<i$. The mark is new on the projected arrow at $k$ since projection retains lower occurrences. Use the earlier guard there, (i) on the face arrow and (ii) to the endpoint. This exhausts the derivations. Old marks are safe by (i).

For the last assertion apply the free rule successively in all projections. Earlier stable choices agree wherever defined with the final one, by the proof of Lemma~\ref{invar}. The endpoint with unchanged tags is a state by induction on the projections, since at the defining phases tests are invariant and evidence composes without new prohibitions. This proves the free assertion and finishes the phase induction.
\end{proof}

\section{Comparison across independent extensions}\label{cut}

Suppose at phase $i$ an old input $u$ has an unstable minimum and no $F$ entry. There is some extension in which a new $y$ attains this minimum. A tempting procedure is to take that extension and prohibit $h(u,y)$. It may already have been marked. Even if it has not, the prohibition might invalidate the evidence for another choice. We need a witness with control of \emph{all} the earlier faces used to justify the extension.

\begin{lemma}[Cut]\label{cutlemma}
Let $X\to Y$ be a $K_i$ arrow. Below a positive condition $p$ in $Y$ suppose $u$ is from $X$, unassigned there, and $y$ is fresh over $X$ and attains the unstable minimum at $u$. There is a possibly different $K_i$ arrow $X\to W$ with such a witness $y'$ on $q>0$, where $\pi_X(q)\le\pi_X(p)$. It has the following additional features.
\begin{enumerate}
\item For every new mark over $X$ there is a covering of its subject by clear faces at phases $k\le i$. For each new $F$ entry choose covering evidence faces at its defining phase.
\item Every face so used misses the pair $(u,y')$ \emph{throughout} $q$, even on parts of $q$ where the occurrence or the membership it covers is absent.
\end{enumerate}
\end{lemma}

\begin{proof}
Here unassigned means that $F(u)$ is undefined. A face contains a pair if it contains both points, equivalently their coded address, since the pairing and decoding conventions are fixed. We may first refine and decide the rank. The unassigned and unstable assertions concern the source, by Lemma~\ref{invar}(i). Use induction on phase and within a phase on the well-founded derivation of the arrow. At each recursive use keep the bound on the projection of the replacement condition to the source of that use.

\headerline{Identity, free step and composition}
Identity cannot give freshness. At a free step use $X$ itself as an $i$ face since the marked subject is old. For composition through $M$, decide whether $y$ is old over $M$. If so choose such a name locally and apply induction to the first arrow, dropping the second. The rank and freshness assertions for that name hold on the projected condition. If fresh over $M$, apply induction to the second arrow and retain the first. The input remains unassigned in $M$ by vertical agreement. For marks of the first arrow use $M$ as an $i$ face. Its earlier evidence remains clear since the additional tags have inputs outside $M$. All these faces miss the new pair below the replacement condition.

\headerline{Block}
Here no replacement is necessary. Every clear face at $k<i$ misses the pair below $p$. Otherwise identify the pair locally there. By Lemma~\ref{invar}(ii) the rank was already defined on the face. Let $b_0$ be the cutoff of rule (5). At $r=\max(k,b_0)<i$ the projected endpoint has that rank for the pair. Hence the projected source has a nonempty attainable set at $r$, by the projected arrow. The block condition forces an assignment or a stable choice already at the source, contrary to the hypothesis and persistence of earlier stable choices. This excludes the pair on the whole condition, simultaneously for the faces of the marks and the evidence for the tags.

\headerline{Completion}
Decide whether some member of the family contains the pair. If none does, use the members as $i$ faces and their earlier evidence for tags. Both sorts of faces miss the pair, including if the value first appeared in extra completing slots. Otherwise choose such a member $Z$ on a refinement and let $A$ be the meet of $X$ and $Z$. The input belongs locally to $A$ by Lemma~\ref{meet}. Choose its name there. The value is fresh over $A$ and the same minimum and instability hold there by Lemma~\ref{invar}(i) on the two legs. There is no assignment in $A$. Apply induction to the premise $A\to Z$, then independently complete its replacement and $X$ over $A$. The replacement value is still fresh over $X$. The relevant rank and instability transfer from the replacement to the completion by Lemma~\ref{invar}(i). Every new mark and new tag over $X$ comes from the replacement and is new over $A$. Its faces still work, as any extra prohibition from $X$ has input outside the replacement.

\headerline{Lift}
Use $D=X$ and $Q,S,k$ as in rule (4). If the opposite side $Q$ lacks the pair on a refinement, use $Q$ itself and its earlier evidence. Otherwise identify the pair there. The input comes from $S$ and the value is fresh over $S$. The opposite clear face shows that the rank was already defined at $k$ in $Q$. Hence $S$ has a nonempty attainable set at $k$. Comparison from $S$ to $D$ now gives the same unstable minimum, and $S$ had no assignment. Apply the earlier-phase induction to $S\to Q$ and lift its replacement over $D$. Later prohibitions miss the entire replacement side by clearance over $S$. Evidence and mark coverings on it therefore remain clear. The rank transfers on the opposite face and freshness by intersection. Indeed the replacement is another $K_k$ extension of $S$, so the same minimum is attainable there, and Lemma~\ref{invar}(ii) applies with nonempty attainable set.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,ink,every node/.style={font=\small}]
\node (a) at (0,0) {$S$};
\node (x) at (0,1.4) {$D|k$};
\node (z) at (2.6,0) {$Q$};
\node (y) at (2.6,1.4) {$T|k$};
\node (b) at (6,0) {$S$};
\node (w) at (6,1.4) {$D|k$};
\node (r) at (8.6,0) {$Q'$};
\node (v) at (8.6,1.4) {$T'|k$};
\foreach \from/\dest in {a/x,a/z,z/y,x/y,b/w,b/r,r/v,w/v}
 \draw[->] (\from)--(\dest);
\draw[->,accent,thick] (3.2,.7)--node[above]{replace} (5.4,.7);
\node[accent] at (1.3,-.48) {given witness};
\node[accent] at (7.3,-.48) {witness after the cut};
\end{tikzpicture}
\end{center}

\headerline{The projection bound in the last two cases}
Write $A$ also for $S$ in the lift case. After the local choices, project the refined condition to $p_X$ and to the opposite side. Both project further to the same $p_A$. Equalities with names from the meet are decided on the corresponding side projection, since the names compared there both belong to that side. The replacement condition has positive projection below $p_A$ by induction. It is therefore compatible with $p_X$ over the meet. Take a common strengthening in the new completion. Its projection to $X$ is below $p_X$ as required. Any proposed hit on a transported covering face would project to a hit in the replacement. This proves (ii) without restricting a whole product to the possibly nonrectangular region of an occurrence.
\end{proof}

\subsection{A simultaneous assignment}

\begin{lemma}[Simultaneous registration]\label{batch}
Let $B$ be good at phase $i<\Theta$. Designate any set of missing $G$ inputs there as gaps. One can take a $K_i$ extension followed by a registration of tags of date $i$, obtaining a good state at $i+1$, with the following properties.
\begin{enumerate}
\item Every old input with nonempty attainable set is resolved. Every old missing $G$ input outside the designated gaps is assigned, and the gaps remain.
\item $B$ is a clear face at $i$. All marks after the step have clear coverings at phases $\le i$, and all tags have the required evidence where applicable.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the active domain of the enumeration name of Section~\ref{states}, intersecting each request with its active region. At each index on its region of unstable minimum with no $F$ entry, take witnesses from Lemma~\ref{cutlemma} whose projections cover that region. At most $\lambda$ witnesses suffice. For each concrete condition below the region take one with projection below it, first using \eqref{poss} for a fresh minimizer and then cutting that arrow. This covers by density and the projection bound. For each witness take $\lambda$ independent copies over $B$, reserved to that index. For every auxiliary index take a separate neutral fresh-point extension, freely lifted with unchanged tags. There are at most $\lambda$ members in all. Take a plain lower completion with the union tags by rule (3).

By Lemma~\ref{copies} the successful events cover each eligible region in the literal union and hence in the completion. Choose by name the first successful copy in a fixed ground well-order for this input. The separate reservations prevent any copy from serving two inputs.

On each such region set $F(u)=(i,y)$ for the chosen output. Set $G(a)=(i,t)$ for each old missing $a$ outside the prescribed gaps using its reserved fresh point. Before registration these inputs were still unassigned by vertical agreement. Each new prohibition misses $B$ because its output is fresh. Any other copy misses the address by intersection over $B$. In the chosen copy every face in the cut coverings misses the address throughout the witness condition. Off that condition this copy cannot be selected. This proves global clearance of these faces after registration, even when the occurrence covered by a face is only local. A fresh auxiliary copy introduces no marks or tags. The old $B$ faces remain clear, and $B$ itself covers all its marks. Consequently no old or newly introduced mark is prohibited. For each new $F$ entry the rank and instability hold at the projection to $i$ by invariance, and $B$ is its evidence face. This proves legality of the state at $i+1$.

Before registration the state is good by Lemma~\ref{rankguard}. For any marked pair use a covering face after registration. It was clear before as well. If unranked there, the pair remains unranked. Otherwise the minimum exists there, and comparison on that face before and after registration gives the same stability and choice. A stable conflict after registration would therefore have existed before it. For a face at $i$ use within-phase invariance before registration. This proves goodness. Earlier stable choices persist and all other old eligible inputs have received tags, as asserted.
\end{proof}

The comparison here uses the whole address $(u,y)$. Freshness of a value somewhere in a product by itself says nothing about the earlier faces in the very copy that supplied it. This is the reason for cutting the witnessing arrow before taking copies.

\section{Reaching a stable choice}\label{search}

Call a cap state \emph{saturated} if it is good, every input with nonempty $\Lambda_\Theta$ is resolved, and $G$ is defined except for gaps of the form $a=e_{m+1}(d,z)$ with $d\in\addr_{m+2}$. Each such gap is an occurrence with label $a$ and subject $d$ at $m+2$. Use the saturated states and the vertical cap arrows between them as $\bd_{m+2}$. The two kinds of entries have different jobs. The $F$ entries protect selected outputs. The domain of $G$ will be read at $m+1$, so a single gap can write a mark two degrees higher.

\begin{lemma}[Saturation with prescribed sources]\label{saturate}
Suppose at most $\lambda$ saturated states $X$ have $K_\Theta$ arrows to a good cap state $U$. Prescribe a set of allowed gaps among the missing $G$ inputs in $U$, agreeing exactly with the gaps on each source's inputs. There exists a saturated $H$ with exactly these gaps, with $K_\Theta$ arrows from every $X$ and a lower arrow from $U$. All actual pairs of $U$ retain their ranks, including undefinedness. The sources may be absent.
\end{lemma}

The distinction between the arrows in this statement is important. We may fill a gap of $U$ on an input new over every source. A vertical arrow from $U$ would prevent this.

\begin{proof}
Choose $b_0<\Theta$ strictly above the bounds for tags of $U$ and all the sources. We separate four parts of the proof.

\headerline{Where to stop}
For any cap state $V$ and any proper phase $r$ above its tag bound, the identity $V|r\to V|r$ is a clear face of $V$. Hence actual ranks agree there with the cap, and a nonempty attainable set there has the same minimum and stability at the cap. Thus at every such $r\ge b_0$ for a source $X$, an input with a nonempty attainable set is already resolved in $X|r$. Its $F$ tag, if present, has already appeared. Otherwise instability would transfer to the cap, contradicting saturation.

Conversely, a cap possibility of a ranked output is witnessed locally at a proper phase, as late as desired below the cap. Take the witnessing arrow, and go above the dates of its \emph{endpoint}. Its actual pair has the same rank there by the identity comparison. Project the arrow. A bound on the dates of the source alone would not justify this argument. It follows in particular that no actual rank first occurs in the cap list. We use only ends of proper phases for stopping, even though first failures inside their lists are retained in measuring rank.

\headerline{Runs}
Start at $U|b_0$. Use the steps of Lemma~\ref{batch} respecting the prescribed gaps, and allow idle steps with unchanged data. For an idle step the previous state is clear and the same comparisons prove goodness. At limit phases below $\Theta$ take a plain lower completion of the preceding chain and the union of the tags. For any earlier phase $k$ the tail starting at $k$ (at $b_0$ if $k<b_0$) projects to a chain of $K_k$ arrows. Indeed the registrations disappear at the projection to the start of each step. A plain completion of the entire lower chain is also one of this cofinal tail, since current occurrences persist. Thus rule (3) works at every such projection with this same completion.

Here are the history checks at limits. Each starting state at phase $s$ remains a clear face at $s$. A later vertical change of tags is on a new input, and a later registration has fresh output over its start. Both prohibit only addresses outside the earlier state. A mark introduced inside a step has the covering faces of Lemma~\ref{batch}. They remain clear for the same reason, and compose into the projected completion. The evidence for a tag continues likewise, and its rank test transfers on the defining projection. Functionality holds since tags persist and conflicts would already occur together. Prohibitions cannot hit a mark, by the earlier decisions and the absence of extra lower marks in the completion. Comparison of every marked pair on its face, just after registration and at the limit, proves goodness as in Lemma~\ref{batch}. Marks present at the start use $U|b_0$, which is good since any stable choice there persists to $U$. These arguments verify the state conditions also for mixed points appearing at a limit. They do not require that all such points have appeared earlier.

\headerline{Arrows from the sources}
Simultaneously prove by induction on $j>b_0$ that the arrow from $X|j$ to the run at phase $j$ is a block as in (5). For $k\le b_0$ compose the original projected arrow into $U|k$ and the projected run. For $b_0<k<j$ compose the already established block at $k$ with the remaining projected tail. At a successor, vertical changes cannot affect any source input. A new $F$ registration on such an input would require an unassigned unstable minimum at the previous phase. The vertical arrow there, starting with the given one at $b_0$, reflects this to the source projection, which was resolved by the stopping argument. A $G$ registration respects the source by the prescribed gaps. At limits every tag is locally inherited. Thus both functions are frozen on all source inputs. The cutoff is $b_0$ by the same stopping argument. New marks already in $U$ use $U|b_0$ as a clear face. The others have the earlier faces just proved. This proves the block assertion, including at the cap once the dates used are bounded. In particular a composite run need not extend its intermediate states vertically at the cap.

\headerline{Search}
Even after a simultaneous assignment we cannot stop. For example, if an input has no attainable rank at a phase, no selector for it is protected by that fact. Comparison across a clear face preserves undefinedness for each \emph{present pair}. It need not exclude a new output attaining a rank for the first time in a later phase. A single round of simultaneous assignment deals only with the minima currently attainable. Use $\lambda$ rounds. List the points and dense conditions at round boundaries and visit each earlier name $u$ with each earlier condition $p$ as in Section~\ref{states}. At its visit search for \emph{any} continuation by the preceding rules with phase indices bounded below $\Theta$, at whose terminal phase $u$ has nonempty attainable set on a strengthening of $p$. Include the empty continuation, the allowed limit completions and idles. This is a search over set-sized sequences of presentations. If successful take such a run, then perform a batch there. On a positive refinement below $p$ the input is now resolved. This persists by clearance of the starts and by retention of tags. If unsuccessful still perform a batch.

Take the indicated completions at limit rounds. The strictly increasing round endpoints have supremum $\sigma<\Theta$ of cofinality $\cf(\lambda)>\omega$. Each proper phase has cardinality at most $\lambda$, so even the expanded sequence of states and its union have size at most $\lambda$ in slots. At $\sigma$ take the literal lower union, with the inherited tags. Continue unchanged to the cap. For an idle interval one can use the fixed data at limit phases too, since any projection to an earlier phase is the already proved arrow followed by identities. The cap bound holds. The argument for blocks gives all the required source arrows. The clear start $U|b_0$ and the identity comparison give rank agreement with $U$. Every missing auxiliary input not prescribed as a gap was locally present before a later batch, so has been filled.

If an input were unresolved with nonempty cap attainability on a condition, localize it to a bounded round name and then strengthen to a concrete condition $p$ from a bounded round. The visit to this pair could not have succeeded, since the resolution on a refinement would persist. But project a cap witness to a phase above $\sigma$ and its endpoint's dates. The actual suffix of the run to the literal union followed by idles up to this proper phase is one of the searched continuations. It witnesses success on a refinement of $p$, a contradiction.
\end{proof}

\subsection{The new boundary}

For an independent family of saturated states take the specified plain lower completion $U$ and unite the tags. Rule (3) gives all the vertical legs. Goodness follows from Lemma~\ref{rankguard}. Keep exactly the union of the gaps, consistent on each source by intersection and vertical agreement. Lemma~\ref{saturate} gives the required plain completion at $m+2$ extending $U$ below. For an unmarked start use empty tags, no sources and no gaps. For a chain of cofinality $>\omega$ the literal lower union with union tags already suffices. Each input is locally old somewhere, and attainable sets and decisions agree by Lemma~\ref{invar}(i). The choice function may be extended coherently in any way.

From a saturated $X$ take a neutral fresh-point lower arrow with fresh $z$. Lift freely with unchanged tags. To add one upper occurrence of $d$ keep $e_{m+1}(d,z)$ as an extra gap on precisely the desired source region, besides the old gaps of $X$. The address is fresh, so $G$ is still undefined there. Apply Lemma~\ref{saturate} over $X$. With no extra gap this gives neutral freshness. Old gaps and their complements are frozen by vertical agreement. These are (i) and (ii) of Section~\ref{states}.

\subsection{Two certificates and a change of the source of an arrow}

Define
\begin{align*}
 S_m(u,y)&\ \longleftrightarrow\ r_\Theta(X,u,y)\text{ is defined},\\
 S_{m+1}(v)&\ \longleftrightarrow\
   \text{no neutral $\bd_{m+2}$ arrow from $X$ can give a witness to $E_{m+1}(v)$}.
\end{align*}
The last line is Boolean negation of \eqref{poss}. The first persists by rank invariance. For the second suppose an arbitrary upper arrow from $X$, followed by a neutral one, gives a witness at $U$. Apply Lemma~\ref{saturate} over the original $X$ keeping \emph{only} its gaps. All extra gaps of $U$ were on new inputs over $X$. Consequently the exact gap prescription is available even though it may disagree with $U$ on those inputs. The witnessing pair retains its rank and the witness condition stays positive with the same projection to $X$. This gives a neutral counterexample from $X$ itself. Thus $S_{m+1}$ persists even along arrows adding occurrences.

Identity gives exclusion for both tests. A failed second test can be answered by definition. If the first fails, the last thinning at the cap allows an extension with an actual $E_m$ witness on a refinement. Its endpoint is good by the guard. Apply the same saturation over $X$ with just the old gaps. The particular lower witness persists along the lower arrow out of that endpoint.

For a selector address permit every mark except the $F$ value or the stable choice where defined. The two protections cannot compete since an $F$ tag keeps the minimum unstable. For $e(a,t)$ prohibit just the value of $G(a)$ when defined. Permissions on old data are invariant by vertical agreement and Lemma~\ref{invar}(i). Perform any permitted conditional mark by Lemma~\ref{rankguard} followed by saturation over $X$ retaining its gaps. Earlier neutral tasks lift in just this way, since their success persists on the lower arrow from the intermediate endpoint. This proves (iii) and completes the paired transition.

\section{Constructing the rank comparisons}\label{ranks}

For the remainder of this part fix $\lambda=\nu$. We now retain reduction at a pair of degrees without requiring a graph at the first. The construction also gives model C if repeated from three. It retains the ordered tests of the paired construction but dispenses with choosing a minimizer. This makes it possible both to complete a diagram through all finite degrees and to multiply witnesses without a definable preference among them.

At any block beginning $n\ge3$ use two addresses $c_n^{\le}(v,w),c_n^{<}(v,w)$ and the auxiliary range $e_n(a,t)$. For the later application at three reserve in addition $h(x)=h_3(x,\delta_2)$, where $\delta_i$ is the binary real with its single one at $i$. Use disjoint selector slices for the comparisons, for instance with second coordinates $\delta_0,\delta_1$ and first coordinate $\lft{v,w}$. At the second place only $e$ is needed. Our fixed test will be
\begin{equation}\label{R}
                      R(x,y)=\Psi(h(x),y).
\end{equation}
Fix a boundary $\bd_n$. Put $E(v)=E(\neg A_n(v))$. The ordinal assigned to $v$ will be the first position at which $E(v)$ ceases to be possible. To read this rank projectively we protect the two true comparisons from marking. A new protection restricts possible extensions and so may itself create a rank. This is the reason for iterating the restrictions.

\subsection{Positions and admissible arrows}

A phase $i\le\Theta$ state consists of a lower state and a named partial function
\[
                 G(a)=(\beta,t),\qquad \beta<i.
\]
Such an entry prohibits the mark $e_n(a,t)$, which must be absent. At the last phase, called the cap, all dates $\beta$ must be bounded by one ground ordinal below $\Theta$. Write $X|k$ for discarding dates $\ge k$, retaining every lower datum, in particular all marks. There is no requirement yet on the past of a comparison mark.

After obtaining the final arrow classes $K_k$ for $k<i$, require a phase $i$ arrow to be a lower arrow keeping $G$ fixed on \emph{all} old inputs, including undefined values, and projecting to a $K_k$ arrow for every $k<i$. Call these the structural requirements. A \emph{clear face} of $Y$ at $k<i$ is a $K_k$ arrow $S\to Y|k$ such that no address prohibited in $Y$ by a date $\ge k$ belongs to $S$, with value one. The whole address matters. Its first component can be old.

Within phase $i$ form a decreasing sequence of classes $C_{i,\alpha}$. Positions $d=(i,\alpha)$ are ordered lexicographically, retaining the lists through the last positions of all earlier phases. At $d$ take the least relation subject to the structural requirements generated by the following rules.
\begin{enumerate}
\item Include identities and compositions.
\item A free step is a neutral lower arrow or one conditional mark of an old subject, with $G$ unchanged and no new entries. Respect all prohibitions and avoid comparisons protected at any earlier position of this phase on the marking region.
\item For a nonempty independent diagram whose comparable arrows have already been admitted, take any plain lower completion with the union of its maps. Admit the arrows from every member.
\item Admit a structurally eligible arrow $X\to Y$ if a single clear face of $Y$ at some $k<i$ contains the subjects of all new marks. For each mark require membership on the region of its occurrence. The face itself is globally clear.
\end{enumerate}
The last rule allows a change of many dates at once when all the earlier work can be seen on a template unaffected by the new prohibitions.

With the class at $d$ defined, put
\begin{align*}
      T_d(X,v)&=\Poss_{C_{i,\alpha},X}(E(v)),\\
      r_d(X,v)&=\min\{e\le d:\neg T_e(X|\operatorname{phase}(e),v)\}.
\end{align*}
The minimum of the empty set is $\infty$. Read these as Boolean calculations, using the meet of all preceding positive tests and the current negative test for first failure. Identify positions with ordinals of the ordered sum. At $d$ protect $c_n^\triangleleft(v,w)$ exactly when
\begin{equation}\label{protect}
      r_d(X,v)<\infty\quad\text{and}\quad
                    r_d(X,v)\mathrel{\triangleleft}r_d(X,w),
             \qquad \triangleleft\ \in\{\le,<\}.
\end{equation}
An earlier protection in a projection implies protection later on this same state. An existing ordinal value cannot change, and any new right rank is strictly later than an existing left one.

Regenerate the least relation at every position, including limits, as in Section~\ref{chooser}. Only the free restrictions accumulate. Stop at the first equality with the successor and write $K_i,r_i$ for the terminal class and rank. Use the successor derivation of each $K_i$ arrow, which already imposes the terminal protection.

\subsection{The comparison argument}

\begin{lemma}[Lifting through one clear face]\label{lift}
At each phase the completion rule applies to every indicated diagram. If $S\to D|k$ is clear and $S\to Q$ is an independent $K_k$ arrow, any plain lower completion of the two axes carries a state $T$ with $D\to T$ admitted at every position of the phase and $Q\to T|k$ clear.
\end{lemma}
\begin{proof}
Induct on the phase. For the completion rule, agreement on all inputs common to two members follows at their meet, including for an undefined value. A prohibition hit by another member's mark would have a common input, hence the same prohibition there. Plainness introduces no marks. The cap bound follows from regularity of $\Theta$. Projected maps are the same unions of projections, so the earlier completion rules on the specified lower completion give all structural requirements.

For the second assertion unite the maps below $k$, retaining the later entries of $D$. An input from $Q$ also in $D$ is old over $S$. Even when $D$ has a higher entry on it, $Q$ retains the undefined value at $k$. A later prohibited address of $D$ in $Q$ would be in $S$, contrary to clearance. Hence the maps fit and $Q$ is clear in the result. Through phase $k$ use completion. At each higher phase in turn use rule (iv) with the same face $Q$. Every new mark over $D$ comes from $Q$. This proves the required projections and then admission at every current position.
\end{proof}

\begin{lemma}[Rank transfer]\label{transfer}
An arrow admitted at $d$ preserves all $T_e$ through $d$ on old instances and hence their ranks. For a clear face $S\to D|k$, the value $r_k(S,v)$ for $v$ in $S$ agrees with $r_d(D,v)$ at every position of the later phase, including when the value is $\infty$.
\end{lemma}
\begin{proof}
Use the projected arrow and decreasing classes at $e$. Composition pulls possibilities back. For the reverse, attach an independent witnessing arrow over the source below the projection of any alleged contrary condition. Lemma~\ref{lift} gives the completion, where the two conditions are compatible and the lower witness persists. Thus the possibility values agree.

For a clear face, ordinal values transfer by the first assertion and priority of the earliest failure. On a region of value $\infty$ the final $K_k$ possibility holds. Under any condition in $D$ there, take an independent $K_k$ witnessing arrow from $S$ below its projection. Lift across $D$ by Lemma~\ref{lift}. The witness persists on the resulting lower arrow from the witnessing axis. Thus no current position can give failure. The same proof at each intervening phase applies to the truncated $D$, where the face is still clear. Hence no first failure has been skipped.
\end{proof}

\begin{lemma}[Protection]\label{protectlemma}
Along a $K_i$ arrow every new comparison mark is unprotected at its endpoint. If no existing comparison mark is protected, this property persists. Every old subject outside the final protections and prohibitions can be marked conditionally, with unchanged map.
\end{lemma}
\begin{proof}
Induct on the final derivation with the successor restrictions. A free step uses the final restriction and rank transfer. Composition uses transfer after the first occurrence. In a completion, a mark new over a member $X$ comes from a member $Z$ and was new there over $X\wedge Z$. Use the induction hypothesis on that premise and transfer from $Z$ to the completion. For rule (iv) the mark is also new on $X|k\to Y|k$. Apply the earlier phase assertion there. The two decoded arguments belong locally to the face. Transfer the comparison back to that face and then up by clear-face equality. This does not assume anything about the past of the face. Local membership suffices for this comparison, whereas the lift in Lemma~\ref{lift} needed global clearance.

Old marks retain their comparisons. Conversely a proposed free mark avoiding the final restrictions avoids all the earlier ones by \eqref{protect}. Induction up the projections therefore admits the mark. The same argument admits every neutral lower arrow with unchanged map.
\end{proof}

\subsection{Filling the auxiliary map}

Call a state good if no existing comparison mark is protected at the last position of its phase. Call a good cap state saturated if every input outside $\dom G$, called a gap, has the form $e_{n+1}(d,z)$ with $d\in\addr_{n+2}$. Take saturated states with $K_\Theta$ arrows as $\bd_{n+2}$. Each gap is a label with subject $d$.

\begin{lemma}[Prescribed gaps]\label{fill}
Let a good cap state $U$ receive cap arrows from at most $\lambda$ saturated sources. Let $J$ be a named subset of its gaps of allowed form agreeing exactly with the gaps on the inputs of each source. There is a saturated $H$ with gaps $J$, cap arrows from the sources and a neutral lower arrow from $U$. Every rank on $U$ is retained, including $\infty$.
\end{lemma}
\begin{proof}
Choose $b<\Theta$ above all dates used. Take a neutral lower extension adding a real $t$ fresh over $U$. On the resulting template extend the map by
\[
               G(a)=(b,t)\qquad
         (a\notin\dom G_U,\ a\notin J)
\]
for \emph{every} such real, including the newly appearing ones. All new prohibited addresses compute $t$, so none belongs to $U$. The lower arrow adds no mark. Thus $U|b$ is a clear face of $H$ by the free step and also of $U$ by identity. Lemma~\ref{transfer} gives rank agreement and goodness. A single $t$ suffices because there is no injectivity requirement on this auxiliary map.

On a designated source the map has not changed on any old input. Through phase $b$ compose its projected arrow with the free step. At each subsequent phase use rule (iv) with $U|b$, since all new marks over that source are in $U$. This gives its cap arrow. We need no cap arrow from $U$, whose own undefined values may have changed.
\end{proof}

For a diagram start with the specified plain lower completion and the union of maps. Lemmas~\ref{lift} and~\ref{protectlemma} give a good cap state. Prescribe just the union of source gaps, consistent by the meet argument, and use Lemma~\ref{fill}. For the empty case use an unmarked start, empty map and no prescribed gaps. At cofinality $\lambda$ the literal union already works since every input is locally old. To add one upper occurrence take a neutral lower fresh $z$ with unchanged map and use Lemma~\ref{fill} over the original source, keeping additionally $e_{n+1}(d,z)$ on the required region. With only the old gaps we get neutral freshness. For a sequence consisting entirely of these comparison blocks the fresh-real steps can be taken neutral at every lower boundary, starting with a dummy slot. Here each filling adds only another such neutral fresh real. This stronger assertion is used in Section~\ref{sections}.

Set
\begin{align*}
 S_n(v)&\ \longleftrightarrow\ r_\Theta(v)<\infty,\\
 S_{n+1}(v)&\ \longleftrightarrow\
 \neg\Poss_{\text{neutral }\bd_{n+2}}
          (\exists z\, S_n(p_{n+1}(v,z))).
\end{align*}
Identity excludes the corresponding counterwitness in both cases, since all phase projections have the same underlying lower data. The first test is invariant. If an upper arrow followed by a neutral arrow gives a counterwitness to the second test at $U$, apply Lemma~\ref{fill} over the original source keeping only its gaps. The witness retains its rank and the condition retains its projection to the source. This gives a neutral counterexample already there. Hence the second test persists as well.

A failure at the second place has its response by definition. A failure at the first place gives a cap extension with actual lower evidence on a refinement. Use Lemma~\ref{fill} over the source with only its old gaps. The evidence persists along the lower arrow. For any permitted mark use Lemma~\ref{protectlemma} and the same filling. Permissions are fixed on old subjects by rank transfer and the frozen map, with $h(x)$ always permitted. Earlier neutral tasks lift freely and then through filling. This completes the boundary induction.

\section{When reduction holds at a pair of levels}\label{paircases}
Fix $n\ge3$ with the two reduction signs $\PI n,\SI{n+1}$. Sections~\ref{chooser}--\ref{search} give both graphs. For the two remaining cases use the two norm comparisons of Section~\ref{ranks}, with no parity requirement. These give reduction by Lemma~\ref{tags} and \eqref{project}. We need only the boundary assumptions at $n$.
\subsection{Neither uniformization}\label{paI}

Use the paired comparison construction of Section~\ref{ranks} at $n$, with a reserved always permitted range $h(x)$ in the selector slice. Its proof of the boundary at $n+2$ uses no parity assumption. In particular the filling lemma uses an extension neutral at $\bd_n$. This last feature applies also when filling over a source after a neutral fresh point was added. A cap state with no comparison conflicts and only allowed auxiliary gaps is saturated.

At this block use the fixed relation
\[
 R(x,y)=
 \begin{cases}
 \Psi(h(x),y),&n=3,\\
 \neg D_{n-1}(e_{n-1}(h(x),y)),&n>3 .
 \end{cases}
\]
It is $\PI{n-1}$ and its domain is total in the final order by the permitted marking schedule. At $n>3$ it reads \emph{individual} $\bd_n$ occurrences with label $e_{n-1}(h(x),y)$. For a preceding one-degree block this is precisely a banned omission. For a preceding pair the label is a gap of its auxiliary map. The inductive reading uses equality at every such auxiliary address. For $n=3$ use the actual absolute matrix, where labels need not be identified.

At a saturated source $X$ and given a proposed $\SI{n+1}$ graph $C(x,y)$ with parameters in $X$, add a fresh $x$ by a neutral lower step and fill over $X$ retaining just its gaps. This gives a neutral upper $Z$ with no new degree-$n$ marks. No subject in $X$ computes $x$. Consequently every later $R$ witness at $x$ is fresh over $Z$. At $n>3$ this follows from old label preservation and recursive decoding. At three the exact template theorem excludes any old witness in $Z$, and downward absoluteness excludes equality to an old real on any later positive part.

In upper states search for an occurrence as above (or the actual matrix at three) together with particular evidence $S_n$ for the existential presentation of $C(x,y)$. Search over \emph{all} $\bd_{n+2}$ arrows from $Z$. An impossibility on a refinement persists by composition. It excludes an eventual uniformizer since the final order itself extends $Z$ there and $R$ will be total. In the positive case take a pointed witness and resaturate its endpoint over $Z$ with only the gaps of $Z$. This retains the present ranks, underlying lower facts and the witness, and gives a neutral upper arrow from $Z$. Use independent copies over $Z$ and a plain upper completion to obtain two distinct successful $y$ on a positive refinement. Distinctness uses freshness. The resulting arrow from $X$ is neutral and the defect persists. These are ordinary requests, one per graph presentation and parameter tuple. This defeats even boldface $\SI{n+1}$ uniformization, hence $\PI n$ uniformization by projection. In fact the same relation witnesses both failures by padding.

This use of the rank construction ends after the pair. Neither the continuations searched nor the candidate graphs involve arbitrarily high degrees.

\subsection{Only the successor uniformization}\label{paII}

We give the details because the upper selector changes which copies can be combined. All operations use the same underlying $\bd_n$ and set-sized recursion as in Section~\ref{ranks}. The relation to defeat lower choice is now
\[
                       R(x,y)=\neg D_n(h(x,y)).
\]
The input $x$ will carry the oracle of a proposed selector. We make it possible to repeat a lower positive answer for this input even if a higher graph chooses an output uniquely.

\headerline{Data and ranks}

Use disjoint recursive selector ranges $c^\le(v,w),c^<(v,w)$ for the rank comparisons, $h(x,y)$, and $s(u,w,t)$ for a selector with an extra real $t$. Use $e_n(a,t)$ for the ordinary auxiliary map. For the universal $\PI n$ presentation $A_n(v)$ let $E(v)$ denote the persistent lower evidence refuting it. Fix a recursive map $v(u,w)$ so that a universal $\SI{n+1}$ relation on $(u,y)$ has the form $\exists z\,A_n(v(u,\langle y,z\rangle))$. Here $u$ packs the code, oracle, and input.

At phase $i\le\Theta$ a state consists of a lower state carrying

\begin{itemize}
\item an undated binary relation $F(x,y)$ on reals, prohibiting $h(x,y)$,
\item dated partial functions $G(a)=(\beta,t)$ and $J(u)=(\beta,w,t)$, with $\beta<i$, prohibiting $e_n(a,t)$ and $s(u,w,t)$ respectively.
\end{itemize}

Prohibited subjects are unmarked. At the cap $\Theta$ require a common ground bound below $\Theta$ for the dates. Write $X|k$ for erasing dates $\ge k$ with their entries and nothing else. Require legal earlier projections. At each $J$ entry require the rank of $v(u,w)$ to be defined in the projection to the end of its date $\beta$. There is no minimality condition. Application of this requirement refers only to earlier phases.

A structural arrow is a lower arrow preserving $F$ on all old \emph{pairs}, both maps on all old \emph{inputs} including undefined values, with projections in the terminal arrow classes $K_k$ for $k<i$. A clear face at $k<i$ of $D$ is a $K_k$ arrow $Q\to D|k$ such that all dated prohibitions in $D$ at dates $\ge k$ miss the reals of $Q$ with Boolean value one. Check the whole subject globally, including the $t$ coordinate. Once $K_i$ is available, a $K_i$ arrow into $D$ serves as an automatically clear face at $i$.

An \emph{origin} for an $F$ pair in $D$ consists of
\[
                  B\ \longrightarrow\ Q\ \longrightarrow\ D|k
                  \quad\text{in }K_k ,
\]
with the second arrow clear. Locally, $x$ belongs to $B$, $y$ to $Q$, $F_Q(x,y)$ holds, and $y$ is fresh over $B$. Here and below a family of origins covers a pair if the join of these local regions covers the specified event. Freshness is evaluated on the $Q$ side for the identified names. No clearance condition is localized. For $k=i$ read $D|i=D$.

At position $d=(i,\alpha)$ generate the least class $C_d$ of structural arrows by the following rules. All uses of the current class as premises are positive.

\begin{enumerate}[label=\arabic*.]
\item Identities and composition.
\item A neutral lower step or a single conditional lower mark of an old subject, with unchanged data, respecting prohibitions and avoiding comparison protections of earlier thinnings in this phase. In addition allow a neutral lower fresh-real step, unchanged dated maps, adjoining to $F$ just $(x,y)$ where $x$ is old and $y$ is the fresh real. It may be unconditional. No new comparison mark is made by this extra generator.
\item For every nonempty independent diagram with comparable arrows already derived, use any plain lower completion, taking the union of the three records. Admit all legs.
\item Admit a structural arrow $X\to D$ if every new mark has its subject covered by clear faces at phases $k<i$, and every new $F$ pair over $X$ has a covering by origins at phases $k<i$. These tests make no reference to the current class. Distinct occurrences may use different faces.
\end{enumerate}

Define $T_d(X,v)$ by possibility of $E(v)$ along $C_d$ arrows. Let $r_d(X,v)$ be the lexicographically first position through $d$ with false $T$, using the corresponding projection, or $\infty$. Protect $c^\triangleleft(v,w)$ when the left rank is defined and $r_d(v)\mathrel{\triangleleft}r_d(w)$, putting infinity above all ranks. Iterate until equality with the successor and call the terminal class $K_i$. Goodness means no comparison mark hits terminal protection. These are the set recursions of Section~\ref{ranks} with the displayed changes. In particular one regenerates the least relation at limits, and uses the successor derivation at equality.

\headerline{Geometry and the origin invariant}

Induct on phase. For a completion a shared pair or input comes from the meet locally. Agreement there makes the maps functional, fixes their old domains and freezes all old $F$ pairs. A conflict between an $F$ prohibition and a mark across axes would put the entire pair at the meet. A conflict with a dated prohibition would already put its input at the meet and the identical entry on both axes. Plainness adds no current mark. Earlier projections are completions with the very same lower start. The rank test of each $J$ entry transfers in its defining projection by earlier invariance. Cap bounds combine by regularity.

The following assertion at each terminal class will let us copy one output without moving the input. \emph{On a $K_i$ arrow, every new $F$ pair has origins at phases $\le i$.}

Assuming it at earlier phases, let $S\to D|k$ be clear and $S\to Q$ an independent $K_k$ arrow. Take a plain lower completion $T$, uniting $F$ and dates below $k$ and retaining the later entries of $D$. As in a completion, common pairs come from $S$. Later prohibitions of $D$ miss all of $Q$ by intersection and clearance over $S$. Common map inputs retain their value at $k$ including nonassignment, so the later entries fit. Through $k$ use the completion rule. In particular $Q\to T|k$ is clear.

At each higher phase through $i$, the projections already obtained ensure legality of the $J$ tests at all defining dates. Every new mark over $D$ comes from $Q$, which is clear at $k$. A new $F$ pair comes from $Q$ and is new over $S$. Use the earlier relative assertion on $S\to Q$. Its origins compose into $T$ in their projections and stay clear. The extra prohibitions through $k$ have inputs outside $Q$ and the later prohibitions miss $Q$ entirely. Thus rule 4 gives $D\to T$ at every thinning of the current phase, and gives the intervening projections successively. This proves the lifting assertion without using the current relative assertion.

For the relative assertion at $i$ induct on a terminal derivation. In the fresh generator the source and target themselves give the origin at $i$. Other free steps and identity add no pair. Under composition an old origin persists because added dated entries have inputs outside the intermediate state and the projections compose. For completion a pair new over one member is brought by another and new there over the meet. Use the premise for this latter leg and compose its origins into the completion. Added entries have inputs outside that member. Rule 4 supplies its origins directly. These arguments transport the local events by complete embeddings. This finishes the induction for the geometric statements, interleaved with the following rank facts at each phase.

\headerline{Comparisons and free steps}

At a position $d$ every admitted arrow preserves all earlier possibility values through $d$ on old tuples. Pull back by composition in the appropriate projection. In the other direction place an independent witness against a contrary endpoint condition over the source and use rule 3. The particular lower evidence persists, and the two conditions with overlapping projections are compatible. Hence all ranks through $d$ are invariant, including infinity.

Across a clear face at $k$, the rank of each tuple in that face agrees from phase $k$ terminal to the current position. A defined rank agrees by projection. For an undefined rank, attach a $K_k$ refutation over the face below the projection of any proposed failure condition, using the lift just proved. The same lift at each intervening phase prevents a skipped first failure. In particular an actual rank at the cap agrees with the rank at any proper phase above the dates of that very state, by the identity face.

On a $K_i$ arrow a new comparison mark is unprotected at the endpoint. Use the successor derivation at the fixed point. Free marks obey the final restriction, composition uses invariance, and in a completion use the leg over the meet on which the mark was new. For rule 4 project the arrow to the phase of a covering face. The mark was new on the projection because no marks are erased. Apply the earlier guard, transfer the comparison to the face and back by clear-face equality. Both comparison arguments are locally in the face. Old marks keep their comparisons. This proves persistence of goodness.

Conversely a permitted old mark, a neutral lower step, and the fresh $F$ generator lift with the indicated records by induction over projections. Earlier comparison protections imply later ones on the same state by priority of first failure. The $J$ tests transfer on the earlier projections. For the fresh generator the new pair was not old and no earlier subject computed its new output. This completes the phase induction.

\headerline{Saturation}

Say a cap state is saturated if good, every $F$ pair has covering origins, $G$ has gaps only at $e_{n+1}(d,z)$ with allowed $d$, and $J(u)$ is defined whenever some $K_\Theta$ extension has some ranked $v(u,w)$, interpreted by Boolean possibility. Existence of a ranked output on a vertical extension is invariant on old inputs at any terminal phase. This follows from composition in one direction and a plain independent completion plus rank invariance in the other. In particular an unassigned input in a saturated source cannot acquire such attainability along a vertical arrow at a proper phase above the dates of the source. Indeed any proper-phase witness lifts across the identity clear face of the cap source, retaining its rank on the opposite clear face.

\begin{lemma}[Saturation with delayed registration]\label{delaysat}
Suppose a good cap state $U$ with origins receives cap arrows from at most $\lambda$ saturated sources. Prescribe a subset of its allowed $G$ gaps agreeing exactly with every source on source inputs. There exists a saturated $H$ with precisely these gaps, cap arrows from the sources, and a lower arrow from $U$ retaining ranks there, including infinity, as well as the $F$ pairs there. The lower arrow need not be neutral.
\end{lemma}
\begin{proof}
Start at $U|b$ for a proper $b$ above the dates of $U$ and all sources. The origins of $U$ can be taken at phases $\le b$. Indeed project any origin at a higher phase to $b$. The projections are arrows there, and no prohibition of $U$ is dated at or above $b$. Origins at lower phases remain clear. Goodness at $b$ follows by rank agreement.

A step from a proper phase $i$ takes a $K_i$ extension $W$, possibly identity. It then takes a freely lifted neutral lower step giving a single real $t$ fresh over \emph{all of $W$}. Call this last endpoint $V$. Pick any unassigned $J$ input of $W$ with a present ranked witness $w$ there, on any desired success region, and register $(i,w,t)$ at that input on that region. One may omit this registration. Fill all unassigned $G$ inputs present in $W$ outside the prescribed gaps by $(i,t)$. The prescribed gaps are from the starting state and retained as that set. The result is at phase $i+1$. Idle increases in phase with no work are allowed too.

All new prohibitions compute $t$ and miss $W$. Consequently $W$ is clear at $i$ after registration. Every mark is from $W$ and every $F$ pair has an origin there by the relative assertion and previous origins. These origins remain clear after registration. Rank transfer on $W$ proves goodness, and the new $J$ test holds in the defining projection. This is why an extra real in $s(u,w,t)$ matters. No prohibition has to avoid a previously marked $(u,w)$ by a cut inside the witnessing extension.

Use plain lower completions at proper limits with union data. For each earlier phase the projected tail is a chain of terminal arrows, since the later registrations vanish there. Rule 3 on that tail gives the required projected arrows. Each step start stays clear at its phase, and so does the intermediate $W$ before its own registration. Vertical additions prohibit only at inputs outside the earlier state, and subsequent registrations compute a fresh real. Old marks and origins thus continue to have clear faces. Marks and $F$ pairs at a limit come from earlier members. Functionality, no prohibited hit, and all date tests follow by comparability, plainness and the projected arrows. Goodness follows by clear-face rank transfer. This also covers an idle interval with fixed data.

For each designated source $X$, the arrow to every phase of this run is vertical in the corresponding projection. Through $b$ compose the given projections with the projected run. Inductively for $j>b$, the projections to $k<j$ follow by composing the already available arrow at $k$ with the projected tail. No $G$ registration changes an old source input by the prescribed gaps. A $J$ registration changing an old source input would give a ranked witness on an extension of $X|i$ where it was unassigned, excluded by saturation and the identity-face lift above. The $F$ agreement is inherited. To apply rule 4, new marks from $U$ use the clear face $U|b$ and subsequent marks use their respective $W$ faces. New $F$ pairs from $U$ use its origins truncated at $b$, and those added at steps have origins through the corresponding step phase, still clear. Thus rule 4 applies, including at the cap when the dates used are bounded.

To ensure saturation use $\lambda$ rounds as in Section~\ref{search}. For each earlier name $u$ and bounded condition $p$ visit the request cofinally. Seek any continuation of the above steps, with proper bounded phases, ending with an unassigned $u$ and a $K_i$ extension with a ranked $v(u,w)$ on a refinement of $p$. Include limit completions, idles and the empty continuation. If found, take it and the witnessing vertical extension as $W$, registering there on the indicated region. At every round include a nonidle step filling $G$, even if no $J$ search succeeds. All searches are over sets. At the supremum $\sigma<\Theta$ of the round phases take the literal union of cofinality $\lambda$ and continue unchanged to the cap.

Every nonprescribed $G$ input is filled by bounded appearance. If an unassigned $J$ input had a cap possibility on a positive region of the final state, localize the input and a concrete condition $p$ to an earlier round. At its later visit success would have produced a persistent registration on a positive refinement, impossible under $p$. But the actual tail up to $\sigma$ followed by idles to a proper phase \emph{above the dates of the witnessing cap endpoint} is a searched continuation. Project the witnessing arrow there and use the endpoint identity face for the actual rank. This contradicts unsuccessful search. The clear start $U|b$ gives the asserted rank agreement on $U$. \end{proof}

\headerline{The new boundary}

Take saturated states with $K_\Theta$ arrows. Upper occurrences are exactly the gaps of $G$, as in Section~\ref{ranks}. On the given plain lower completion of an independent diagram take union data by rule 3. Origins persist on the legs, and goodness follows by the guard. Saturate with just the union of the source gaps. The meet argument gives agreement on every source input. An empty start uses empty data and no prescribed gaps. At cofinality $\lambda$ use the literal union. Every input appears locally earlier, attainability is vertically invariant, and the origins arriving along each leg remain clear. For a single new occurrence add a neutral fresh $z$ and retain also the gap $e_{n+1}(d,z)$ on its region. With just the old gaps obtain neutral freshness. The same saturation lifts earlier neutral tasks and the conditional marks permitted by the comparison guard, $F,G,J$. Permission is invariant on old arguments. In particular old \emph{pairs} for $F$ are frozen even though a fiber can grow.

Take $S_n$ to mean existence of a rank. Refutation is excluded by identity. On its failure a cap extension giving lower evidence can be saturated over the source with only the old gaps, preserving that evidence. This is a neutral response. As in Section~\ref{ranks}, $S_{n+1}$ denies a counterwitness with $S_n$ on neutral upper arrows. If an arbitrary upper arrow followed by a neutral one gives such a witness, resaturate the endpoint over the original source with only the original gaps. Rank agreement keeps the witness, giving a neutral counterexample already. This proves persistence and the remaining response property.

\headerline{Repeating a lower answer}

The key request concerns any $\PI n$ presentation $C(x,y)$ with no separate oracle. At a saturated source $D$, suppose $F(x,y)$ and $S_n(C(x,y))$ on a positive condition. Refine to a covering origin $B\to Q\to D|k$. The same positive rank test holds for the identified $x,y$ in $Q$ by rank transfer, and $y$ is fresh over $B$ there. Make an independent copy $Q'$ over $B$ disjoint from $D$ elsewhere. In $D$, $B$ itself is a clear face at $k$ by composition and containment. For $k<\Theta$ lift the copy across this face. For $k=\Theta$ use plain completion directly. The original condition, refined as above, is compatible with the copy of its projection to $Q$, since their further projections to $B$ agree. In the completion, both $F$ pairs survive and the two ranks hold by vertical invariance and opposite clearance. The two outputs differ by intersection over $B$. The endpoint is good with origins by the relative assertion. Saturate over $D$ retaining only its gaps. Both positive rank tests persist by saturation, and the pairs are retained. This gives a neutral request with persistent success. For totality also schedule the fresh $F$ generator for each $x$, followed by saturation with the original gaps.

A proposed boldface uniformizer may use an arbitrary real $a$. Put $x=a$ (or the join of its parameters) and substitute $x$ for the oracle in its presentation. This gives precisely a parameter-free $C(x,y)$ of the kind scheduled. In the final state every $x$ has some $F$ output. If a graph picked exactly one, localize its input, output and a condition to earlier enumeration entries. Membership in $F$ and $S_n$ is reflected there. The request gives two distinct accepted outputs on a refinement, a contradiction. The argument does \emph{not} repeat a test with parameters independent of $x$ unless they are also available in the copying base.

\headerline{Final reading}

The permitted marking requests and prohibition rules give exactly
\[
\begin{aligned}
 \neg D_n(h(x,y)) &\iff F(x,y),\\
 \neg D_n(s(u,w,t)) &\iff \exists\beta\ J(u)=(\beta,w,t),\\
 \neg D_n(e_n(a,t)) &\iff \exists\beta\ G(a)=(\beta,t).
\end{aligned}
\]
Therefore $D_{n+1}$ reads $\operatorname{dom}G$ on the next auxiliary arguments and $D_{n+2}$ reads precisely the gaps with the specified subject. At comparison addresses, $A_n(v)\land\neg D_n(c^\triangleleft(v,w))$ reads the starred rank comparison. Final truth identifies ranked instances with $A_n$. The rank is an ordinal-valued name by the bounded set of positions and extensionality of the tests. These comparisons give $\PI n$ reduction by assigning ties to the first tag. They also project to a norm and reduction at $\SI{n+1}$ by the usual minimum of fiber ranks, or use uniformization there.

The upper graph is
\[
             \exists z,t\ \neg D_n(s(u,\langle y,z\rangle,t)).
\]
A $J$ entry was ranked at its date and the first failure remains a failure in every later projection of that state. An actual witness gives cap attainability by identity, hence an entry. Functionality holds even before projection of $z,t$. This is a $\SI{n+1}$ graph with the original parameter. The lower failure uses the protected pairs in $F$. The graph of $J$ concerns triples. The origin argument deliberately transfers truth at $n$ for old tuples. It makes no transfer claim for a fresh existential witness at $n+1$.

\section{One existential reduction without a graph}\label{binary}
For arbitrary $n\ge3$ we construct a transition from $\bd_n$ to $\bd_{n+1}$ giving $\SI n$ reduction with the original parameter and a lightface $\SI n$ relation with no boldface $\SI n$ uniformization. We must arrange that two trials agree on every common binary decision without obliging them to agree on a real output. We first compute a table on the common part, then realize its positive entries by independent extensions. Its remaining blanks require a separate argument.
\subsection{Closed states}

Use disjoint selector slices $g(u,i)$ and $h(x,y)$ and the usual auxiliary range $e_n(d,t)$. The input $u$ packs a universal pair of existential tests $A_i(u)$ with codes, parameters and argument. A $g$ mark gives a partial binary function $f(u)=i$ and requires actual $E(A_i(u))$. Repetition on the same side is harmless. At $h$ use arbitrary positive marks. Allow bans on unmarked $h$ and $e_n$ addresses, the latter only when $d$ is an allowed next subject. Also allow arbitrary locks on unassigned $u$, requiring no $g$ mark there. The working arrows are lower arrows between such intermediate states retaining bans and locks. Thus they compose. For trials from a given source it suffices to retain exactly its bans and locks. Extra ones at a target can be forgotten, with the same underlying lower arrow and the same witnessing evidence.

Call an intermediate state justified if at every locked input both kinds of evidence are impossible by working arrows from it. This tests the class with locks already imposed, including the identity. It persists by composition. The definition of working arrow itself makes no reference to justification.

Call a state closed if all missing $h,e_n$ addresses are banned and every $u$ with a possible $E(A_i(u))$ for either $i$ by a working arrow has $f$ defined. This includes locked inputs and in particular implies justification. The latter requirement implies that \emph{all} decisions on old inputs are fixed along working arrows from it, since any later new choice would itself witness possibility, including locally. This observation is stronger than mere functionality.

Any justified intermediate state can be closed preserving exactly its auxiliary bans. Freeze all still unmarked $h$ addresses on current pairs, and schedule filling all unbanned auxiliary addresses and treating all unlocked unassigned inputs with earlier conditions, cofinally in $\lambda=\omega_1$ steps. For an unassigned input with some possible evidence below the given condition take a witnessing trial, discard extra bans and locks and, if still unassigned there, mark the witnessed bit on the success region. The conditional mark is legal by persistence. At limits use plain lower completions with inherited bans. Any conflict in functionality, a ban against a mark, or a dishonest mark would contradict comparability and lower persistence. Extra reals of short completions need no advance decisions. At the literal last union a violation on an unassigned input and a condition would localize to an earlier name and bounded condition. A later visit either supplies an assignment on a refinement or excludes the witnessing arrow by composition. The two filling requirements follow by the same localization. One may run this closure with already assigned inputs untouched, regardless of when their marks were obtained.

For independent diagrams of closed states, unite bans, locks and marks on the specified plain lower completion. A common $u$ is old at the meet and its decision is fixed there. Common pairs and addresses have frozen statuses there. This excludes every conflict, even between a lock on one axis and an actual assignment on another. Each inherited lock remains justified by the working arrow from its originating member. Close starting there. The only upper occurrences are missing auxiliary addresses, with the inherited union of those bans. Unmarked starts have no bans or locks. At cofinality $\lambda$ the literal union is closed by bounded localization and composition. From a source a neutral lower task lifts by closure. To add an upper occurrence introduce a neutral fresh $t$ and ban $e_n(d,t)$ just on the requested region before closing. It computes $t$, so is unused. These checks and the trial closure above give the single-degree boundary by Lemma~\ref{close}. Explicitly $S_n(\neg B)$ denies possibility of $E(B)$ by working arrows. A negative has a neutral response by discarding its extra bans and locks and closing with just the inherited restrictions. All retained locks are justified by composition back to the source. Positives persist by composition. No target ban invented in a trial has to become a new upper occurrence.

After final truth and reading, $D_n(g(u,i))$ reduces the universal pair. Identity gives possibility whenever either side holds. Specialization retains the parameter. The graph test will be
\[
                  R(x,y)=D_n(h(x,y)).
\]
Its values here are positive marks, distinct from the protected omissions in the paired construction.

\subsection{Fixing the old binary choices without fixing an output}

Fix a closed source $X$, a proposed existential graph $B(x,y)$ with all parameters in $X$, and a positive condition. Add a neutral lower fresh $x$ over $X$ to get $Z$. Retain the old bans and locks and ban all $h(x,y)$ with $y$ in $Z$. This is legitimate because no old subject computes $x$ and the step adds no mark. There is no reason for $Z$ to be closed. In particular one cannot simply multiply arbitrary working extensions of it.

A table $t$ is a $Z$-name for a partial binary function on the reals of $Z$ extending $f_Z$. A trial for $t$ is a working extension of $Z$ whose $g$ marks on inputs in $Z$ belong to the graph of $t$. It need not realize any of the new decisions. There is no test of $t$ at inputs outside $Z$. Extra bans and locks can always be omitted. Enlarging the graph of the table \emph{increases} this class of trials.

Start at $f_Z$. As long as possible, choose a name $u$ from the fixed injective enumeration of $Z$, a bit $i$, and a pointed trial for the current table with $E(A_i(u))$ on a positive condition $q$ projecting into the region where $u$ is unassigned in the table. Add the decision $i$ on $\pi_Z q$ and save the pointed trial. At limits take unions of tables on this same base. Any one enumeration index can receive at most $\lambda$ disjoint positive increments, by density of the base algebra. Thus the process stops below $\lambda^+$ using at most $\lambda$ trials. At the terminal table $t$ one has
\[
 u\in Z,\quad t(u)\text{ undefined}
 \ \Longrightarrow\ \text{no trial for }t\text{ can have }E(A_i(u))
 \quad(i=0,1).
\]
The assertion holds locally by refining to enumeration entries. Every saved trial is still legal for $t$, since it imposed only a subset of the now allowed answers. If a saved trial is for an increment, append the single conditional mark of $g(u,i)$ on its witnessing condition. At the old table the input was unassigned on this region, so the trial could not have used it there. The appended trial is legal for the final table. Its projected success region is the original increment.

\subsection{Combining the trials}

Decide by Boolean possibility over trials for this same final $t$ whether one can get a real $y$ with both an $h(x,y)$ mark and $E(B(x,y))$. On a positive refinement of the specified condition, either this is impossible or take one such pointed trial. Any successful $y$ is fresh over $Z$ on the success region, since every old output at $x$ was banned.

Form one independent family over $Z$ with $\lambda$ copies of each saved, augmented trial and, in the positive case, $\lambda$ copies of the trial with $y$. On the specified plain lower completion all $g$ choices agree at common inputs by intersection over $Z$ and the one table. All evidence persists. No bans or locks beyond those of $Z$ were used. Include $Z$ itself in the diagram even when no trial was saved. In particular no unspecified upper omissions must be retained. By the independent copies lemma, the binary choices on $Z$ are exactly $t$ with Boolean value one. For each increment the copies cover its whole projection, and containment is automatic. In the positive case at least two distinct outputs with actual proposed answers occur on a positive refinement by the very same lemma.

\headerline{Keeping the remaining blanks}
Realized marks force every later trial to respect the defined part of $t$. On each remaining blank of $t$ put a lock. No contributing trial used that input there, so these locks can be imposed simultaneously. Every extension respecting them and preserving the realized marks is now a trial for $t$ over $Z$. The terminal test therefore justifies all the locks at once. This step matters because an unrestricted new assignment could itself supply evidence for filling a blank.

In the negative case now take a fresh output $y$ over the combined state and mark $h(x,y)$. It is unbanned. This is still a trial for $t$ and the impossibility persists, so the proposed graph cannot select any member of this nonempty section. In both cases finish by the justified closure, preserving the original upper omissions only. All further upper arrows still give trials for $t$ over $Z$, by the realized bits and locks. In the positive case the two answers persist. In the negative case any eventual selected member would give actual evidence and an eventual mark in such a trial, contrary to the test. Thus the defect is permanent. One can use as success predicates two marked answers with evidence, or a nonempty marked section and impossibility of a marked answer on working continuations respecting current locks. These are local and persistent.

This is a neutral request for each proposed presentation and parameter, so the ordinary array handles all of them. The extra real $x$ is an input to the fixed relation. It is never an oracle for the reduction formulas. The proof relies on binary labels being ground integers, so that a specific answer on a pointed trial can be inserted on its entire projection before taking copies. A real fresh over $Z$ would not supply such an entry.

\section{Two simultaneous failures}\label{failures}

We construct the three one-sided or empty separation signs at a degree $n\ge3$ where neither reduction is wanted. Throughout these sections a proposed ambiguous partition is a pair of existential ($\SI n$) presentations $B_i$ with arbitrary final parameters. No test of their correctness is required before acting. For $\Sigma$ separation we must extend a disjoint existential pair. For $\Pi$ separation we must partition a cover by existential sets subordinate to it. The distinction will matter when two extensions are combined.

\subsection{A principle for single degrees}

Work over $\bd_n$ and write $M(w)$ for a mark with subject $w$. In the next three constructions some missing addresses are protected by a set $F$. On the auxiliary range they must be of the form $e_n(d,t)$ with $d\in\addr_{n+1}$. In a closed state every missing auxiliary address is protected. These omissions alone are the next occurrences, with label $e_n(d,t)$ and subject $d$. Thus \eqref{next} reads them exactly as soon as $D_n$ reads $M$. Marks and protected omissions persist. We detail a recurrent argument.

\begin{lemma}[Closing a single degree]\label{close}
Suppose closed states have an intermediate extension rule, allowing unfinished endpoints and retaining old restrictions. It admits identities and composition. Require that every trial after adding restrictions still composes to a trial at the earlier source. Suppose further that
\begin{enumerate}
\item one can close a trial from a closed source keeping just the old auxiliary omissions, by lower arrows preserving the evidence used in the trial, with a resulting intermediate arrow from the source,
\item neutral lower tasks lift this way, and after a neutral fresh real $t$ one may also retain $e_n(d,t)$ as one additional conditional omission,
\item the plain completion, empty start and literal union clauses hold for the closed states with these occurrences.
\end{enumerate}
Then these states, with the retained restrictions, give the next boundary. For a complement presentation $B$ use
\begin{equation}\label{singlecert}
       S_n(\neg B)=\neg T_X(B),\qquad
       T_X(B)=\Poss_X(E(B))
\end{equation}
over all permitted intermediate extensions from $X$.
\end{lemma}
\begin{proof}
By composition an impossibility persists when the restrictions increase. Identity gives exclusion. On failure take a trial with a particular witness on a refinement and close it by (i). Actual evidence persists by the lower arrow and the response is neutral upstairs. Old labels have a mark or a protected omission. A new $e_n(d,t)$ is fresh since it computes $t$. Retaining just the old omissions gives neutral freshness. These and (ii)--(iii) are exactly the remaining requirements.
\end{proof}

In each application all restrictions hold on the whole template. For instance forbidding $a(x)$ in a search means that every witnessing arrow must keep that address unmarked everywhere, even if its evidence for $B(x)$ is obtained only on a small region. Negative possibilities are used only while their restrictions remain in force.

\subsection{Neither separation}

Use separate ranges $a_i(x),b_i(x)$, $i<2$. Require at most one $a$ mark at a point. A trial over $F$ respects this and omits $F$, which can contain both $a$ addresses at a point but at most one $b$ address. Impose no requirement of a $b$ mark until closure. Take all such lower arrows, with omissions retained or increased.

Close by forbidding the still missing $a$ addresses at each current point and adding no further $a$ marks. Over $\lambda$ steps fill all $b$ and auxiliary addresses outside $F$, freezing missing $a$ addresses on new points as well. Use the conditional single action and the scheduling convention. At intermediate limits take plain lower completions. No extra mark appears, so disjointness and omissions persist. At the literal final union every real occurs earlier, and each missing address outside the intended omissions would contradict a visit on a bounded condition. The omissions are now exactly $F$ as enlarged. In particular every point has at least one $b$ mark.

On a given plain lower completion of a closed diagram unite the omissions. Conflicting $a$ marks, a mark against an omission, or two $b$ omissions at one point would already conflict at a meet, by intersection and the frozen statuses there. Close, retaining exactly the union of the auxiliary omissions. An unmarked start uses no omissions. In a chain of cofinality $\lambda$ all inputs occur earlier and their statuses are final, so the literal union works. Neutral lower arrows change no marks and lift by closure, also with a fresh conditional auxiliary omission. Any trial attaining evidence can be closed with just the source prohibitions initially retained. Lemma~\ref{close} applies.

\headerline{Defeating $\Sigma$ separation}
Use the disjoint pair $D_n(a_i(x))$. Given a closed $X$, a condition and proposed halves $B_i$, take a neutral lower extension with a fresh $x$. Neither address is used or protected. Temporarily forbid both at $x$ and decide the two possibilities for $E(B_i(x))$ on a refinement. If one holds, attain that witness while both addresses are absent, release the temporary prohibitions and mark $a_{1-i}(x)$. Close over the original omissions. The answer $i$ conflicts with a compulsory opposite answer. If neither is possible, keep both prohibitions and close. Neither answer can then hold at $x$. This argument uses only persistence of \emph{evidence} in the first case.

\headerline{Defeating $\Pi$ separation}
Use the disjoint pair $\neg D_n(b_i(x))$. Again take a neutral fresh $x$, now freezing \emph{every} missing $a$ address throughout the resulting source $Y$. For $i$ test $E(B_i(x))$ with this common restriction and the additional omission $b_i(x)$. If one test fails, retain that omission and close. The answer $i$ fails where it is compulsory. If both succeed, realize them on independent axes over $Y$. Choose the first condition below the joint decision, then the second below its projection to $Y$. Their evidence survives together in a plain lower completion. The freeze prevents conflicting $a$ marks, since every common input comes locally from $Y$. Release the temporary $b$ prohibitions and close. The answers now overlap.

Both responses are neutral upstairs. In the final interpretation the two disjoint pairs resist all ambiguous separators. Their complements and tags give both reduction and graph failures. We justify passage to the final interpretation in Section~\ref{assembly}.

\section{Separating disjoint existential sets}\label{register}

This block gives $\Sigma$ separation alone, with neither reduction. It adapts the register of~\cite[\S\S6--8]{H}. The issue is how to settle the direction of a separator when future extensions may still change whether the two sets meet. A direction is imposed only after intersection has become impossible under a specified set of rules. We retain those rules, even when later restrictions would give a different possibility test.

\subsection{Historical permissions}

Let $p$ pack a pair of existential codes and the input oracle. Denote the pair by $A_i^p(x)$. Use addresses
\[
            s(p,k,x,i),\quad c_i(x),\quad e_n(d,t)
                \qquad(k\in\omega,\ i<2).
\]
Require the set $U(p)$ of indices $k$ used by any $s$ mark at $p$ to be finite. A specification $H$ contains omissions on $c,e_n$ and, on a domain of parameters, fixed finite initial segments $K(p)$ containing $U(p)$. A parameter with such a bound can have a direction record on a Boolean region. It gives an index $k\in K(p)$, the recording base, and the strictly earlier specification $J$ there, which already has the bound and has no direction for $p$ on this region.

Retain every record with all its ancestors. On overlapping regions of equal parameters require agreement of bounds and of inherited records. More explicitly, one can store the recording templates, names and Boolean regions as ground objects. Membership in an earlier domain is the join of local equalities to its names on their recording regions. A new record is made only where none exists, using an injective enumeration on that template. At unions identify copies of the same inherited record. Take well-founded histories of size at most $\lambda$ and rank below $\Theta$. A union of at most $\lambda$ histories followed by one new record still has these bounds by regularity of $\Theta$. No test will read the history from $p$.

An $H$ state extends the recording bases, obeys the finite-use, bound and omission rules, and is a state for every stored specification. At a direction record require on its region for each mark $s(p,k,x,i)$
\begin{equation}\label{dir}
        i=1\quad\longleftrightarrow\quad
                \Poss_{J}(E(A_1^p(x))) .
\end{equation}
Require this equality at the state and on every $J$ extension of it, recomputing the possibility there. For fixed $H$ the arrows are underlying arrows between such states. This is a recursion on strictly earlier specifications. All later restrictions include the earlier ones.

\begin{lemma}[Fixed permissions]\label{spec}
Two independent $H$ extensions of an $H$ state admit any plain lower completion as an $H$ extension of both. The possibility of persistent lower evidence on old names is invariant along $H$ arrows. This includes evidence of an intersection.
\end{lemma}
\begin{proof}
Two finite sets of indices have finite union, using the empty set for absent parameters. Every mark in the completion is inherited. Check the stored specifications in order. At a record the completion is already a $J$ extension of each axis, so \eqref{dir} and the full stability demand transfer by composition. This proves legality without any completeness assumption on choices. Possibility pulls back by composition. For the other inclusion, under an endpoint condition meeting the old possibility attach an independent witnessing extension over the source with condition below its projection. The joint condition retains the evidence, giving the required possibility on a refinement.
\end{proof}

Neutral lower arrows and allowed $c,e_n$ marks with fixed $H$ are legal. For a direction request at an old $x$, mark the indicated side conditionally. To check this single action induct through the stored specifications. On the relevant region each predecessor either has no bound, has the same bound without a direction, or carries that very record. There is no earlier competing requirement at this column. Invariance for $J$ gives the full stable equality at the new mark. All other records persist. This also works where the parameter locally equals the recording name.

\subsection{Activation and actual intersection}

Start with fixed omissions to retain on $e_n,c$. Suppose every bounded parameter already has either a direction recorded when intersection was impossible, or an actual common point with both lower witnesses. These alternatives may be local. We describe one round for all parameters of the present template, called the center.

First bound every still unbounded parameter there. Use
\[
        k_p=\min\{k\in\omega:(\forall l\in U(p))\ l<k\},
             \qquad K(p)=\{0,\ldots,k_p\}.
\]
Thus $k_p=0$ for empty use and in every case the last column is untouched. On this same template, in the current specification $J$, activate all still untreated new parameters on the parts of their regions where
\begin{equation}\label{intersection}
    \Poss_J\bigl(\exists x\,[E(A_0^p(x))\land E(A_1^p(x))]\bigr)
\end{equation}
fails. Activate by storing $J$ and the direction at $k_p$. No new mark is made. Repeat with the enlarged specification, taking unions at limits. This stops below $\Theta$. For each of the $\lambda$ enumerated parameter names the positive additions are disjoint in an algebra of density at most $\lambda$. Thus there are at most $\lambda$ steps with a change. At the stop the whole untreated region for each parameter is covered by \eqref{intersection}.

\begin{lemma}\label{actual}
In one lower extension legal for the final fixed specification all those untreated regions have actual intersection evidence.
\end{lemma}
\begin{proof}
For each central name take at most $\lambda$ pointed trials whose projected conditions cover the untreated region, by a maximal antichain of refinements. Attach $\lambda$ copies of each, independently over the center. One may take a single plain lower completion of this family. At a $p$ shared by two axes, intersection puts $p$ locally in the center, where the bound was imposed \emph{before} taking copies. Outside the center any contributing axis is unique. Thus finite use holds even for this family. The remaining checks in Lemma~\ref{spec} apply verbatim. Lemma~\ref{copies} gives the asserted Boolean coverage by actual witnesses.

One may instead attach these copies successively over the center. Once an off-center $p$ appears, intersection prevents any later independent copy from contributing there. At limits take plain lower completions. The same bounds and the complete inclusion of the original axes survive.
\end{proof}

Run $\lambda$ rounds, freezing still missing $c$ addresses at the start of each round and scheduling all earlier auxiliary addresses for filling outside the prescribed omissions. At a limit take a plain lower completion with the union of the restrictions. Any parameter contributing a mark was bounded by the next round, so no infinite set of uses can accumulate. New parameters without contributions have empty use. Transfer all direction requirements by induction on their stored predecessors. Earlier actual evidence persists. At the literal final union every parameter is bounded, every missing $c$ is frozen, and precisely the prescribed auxiliary addresses are missing. Call this state \emph{closed}, including in the definition the historical justification of each activation and the actual intersection alternative elsewhere.

\subsection{Combining different histories}

Closed arrows retain the entire earlier specification, including the presence or absence of a direction on old parameters. In an independent diagram take the specified lower completion, unite the restrictions and keep every record with its original ancestry. A common parameter lies locally at the meet, where the entire decision had been made. Thus all axes using it agree on its bound and record. A protected address is likewise safe by the meet.

There is a further check here because \eqref{dir} uses the whole stored specification. For a specification inherited from one axis, check its predecessors first. Any mark at a restricted parameter contributed by another axis was made under the same restriction, by passing to their meet. In particular for a directed column the contributing axis had the very same recording base and earlier rules on the region in question. Once these earlier rules have been checked in the union, the stability required on that axis gives \eqref{dir} there and in every subsequent extension by those rules. This proves legality by well-founded induction. The original negative tests at the recording bases are unchanged. Actual intersections are carried by the lower arrows. Close as above. The completion has exactly the inherited auxiliary omissions.

At cofinality $\lambda$ each parameter and address is already present somewhere, so the literal union is closed. The empty start has no restrictions. A neutral lower action lifts by closing with the old auxiliary omissions, also with the option of a single new one at a fresh address. A trial under the full source specification retains the alternatives for all its bounded parameters from the source. Close it starting with just those bounds and omissions. Lemma~\ref{close} therefore gives the new boundary. The direction action followed by this closure is neutral there.

\subsection{The signs}

Schedule each direction request at each input. In the final order a disjoint pair must have a record, since a common certified point would be real evidence of intersection. On the recording region the two $J$ possibilities at any one $x$ cannot coexist. Independent witnesses over the current state would combine by Lemma~\ref{spec}, contradicting the impossibility at activation by composition. Identity makes any actual side possible. Hence
\[
                  D_n(s(p,k_p,x,i))\qquad(i<2)
\]
gives a separating partition. Only an integer was added to the formula. Proposition~\ref{list} with all original-parameter formulas supplies a fixed lightface obstruction to boldface $\Pi$ separation. By Lemma~\ref{tags}, \eqref{diag} resists boldface $\Sigma$ reduction.

There is also a direct negative pair useful for identifying the construction in the formal proof. Allow a real padding coordinate in $p$, ignored when evaluating the input pair. Put
\[
 P_i(p)\ \longleftrightarrow\
     A_0^p\cap A_1^p=\varnothing\ \land\
         \forall k\,\neg D_n(s(p,k,p,i)).
\]
These lightface $\PI n$ sets are disjoint by the partition at the activated index. Given two proposed existential definitions of $C,C^c$, schedule a neutral fresh padding real over a closed state containing their parameters. Use the resulting $p$ for that pair and impose the bounds at the new center before making any further mark. No old mark could contain $p$, so $K(p)=\{0\}$. Close with just the original auxiliary omissions. For complementary definitions the partition must agree with them exactly, and only index zero can have any mark here. Thus $P_0(p)$ says $p\notin C$ and $P_1(p)$ says $p\in C$. This is the fresh-parameter diagonal of~\cite[\S8]{H}. The padding occurs in the test input, never as an extra parameter of the positive separator.

For the remaining failure use $\neg D_n(c_i(x))$. Given proposed $\Pi$ halves $B_i$ and a condition, take a neutral lower fresh $x$. For each $i$ test $E(\neg B_i(x))$ under the source specification with $c_i(x)$ additionally forbidden. Decide both tests on a refinement. If one succeeds, attain it, retain that omission and mark the other address if necessary. This defeats the compulsory answer. If neither succeeds retain both omissions. The negatives persist under the stronger restriction, so the two proposed halves both hold at $x$. In either case close keeping just the old auxiliary omissions. This separate attack on $\Pi$ reduction is essential, since $\Sigma$ separation alone is compatible with it.

\section{Partitioning covers and preserving a missing point}\label{covers}

For $\Pi$ separation we need a subordinate partition whenever the existential pair covers $\R$. Extending this to all pairs on their unions would give $\Sigma$ reduction, which we want to fail. We shall be able to leave an input unanswered once some point, possibly a different one, is permanently outside both sets.

\subsection{Partial choices}

Keep the notation $A_i^p$ and use disjoint ranges $g(p,k,u,i),a_i(x),c_i(x),e_n(d,t)$. An intermediate state has the following data.
\begin{enumerate}
\item Every $p$ has a finite nonempty set $K(p)$ of indices containing all indices used at $g$ for $p$, and a distinguished $j(p)\in K(p)$. At $j(p)$ marks give a partial function $f(p,u)=i$ and require actual $E(A_i^p(u))$. The other indices carry no requirement of honesty.
\item At most one $a$ mark is allowed per point. An omission set $F$ protects missing $a,c,e_n$ addresses, with both $a$ or both $c$ addresses allowed at a point.
\item A set of pairs $(p,u)$, called locks, requires $f(p,u)$ to be undefined.
\end{enumerate}
Intermediate arrows preserve $K,j$ on all old $p$, retain omissions and locks and satisfy the endpoint rules. Use $K=\{0\}, j=0$ by default on fresh parameters when taking a neutral lower step or a single allowed mark. New assignments to $f$ require an unlocked unassigned input and actual evidence. Put $T_X(B)=\Poss_X(E(B))$ over \emph{all} intermediate arrows, including ones adding unjustified locks. If evidence is attained, one can forget the new omissions and locks beyond the source, retaining $K,j$ and all marks. This gives an arrow from the source. It need not give an arrow from the trial endpoint.

A \emph{hole} at $p$ is a $u$ with both $T_X(A_i^p(u))$ false. Holes persist by composition. Call a state justified if for each $p$ with a lock there is a hole at $p$. A closed state is justified, protects all missing $a,c,e_n$ addresses and satisfies, on unlocked inputs,
\begin{equation}\label{lock}
       T_X(A_0^p(u))\lor T_X(A_1^p(u))
                         \ \Longrightarrow\ f(p,u)\text{ is defined}.
\end{equation}
All old choices including undefinedness are then fixed along \emph{every} intermediate arrow from it. Otherwise a new assignment gives the earlier possibility, or violates a lock. Also any missing choice implies a hole at that parameter, by \eqref{lock} or justification.

\begin{lemma}\label{coverclose}
Any justified intermediate state can be closed with precisely its prescribed auxiliary omissions and no additional locks. Closed states with intermediate arrows give the next boundary.
\end{lemma}
\begin{proof}
Over $\lambda$ steps schedule earlier inputs $(p,u)$ and dense conditions, fill auxiliary addresses outside $F$ and freeze the missing $a,c$ addresses on current points. For an unlocked unassigned input seek an intermediate arrow giving evidence for some side on a strengthening. If successful, take its underlying arrow, retain its index data, discard added prohibitions, and mark that side where the input remains unassigned on the success condition. A choice made during the trial also suffices. Old holes persist. At limits use plain lower completions, uniting restrictions and index decisions and using default data elsewhere. Every $g$ mark already has its parameter on some member. Functionality and disjointness follow by comparability, and the completion extends each member as an intermediate state.

A violation of \eqref{lock} at the literal final union localizes to an earlier input and condition. A later successful visit contradicts nonassignment. A failed search is contradicted by the tail to the union followed by the possibility witness. Thus closure holds.

In a specified plain lower completion of closed axes take the same unions. At common inputs the meet is closed. Its entire decision persists to both sides, excluding a functional conflict or a lock against an assignment. The frozen addresses at the meet ensure consistency of omissions and disjointness. The result is an intermediate extension of each member, so inherited locks still have holes. Close it. An unmarked start uses default indices and no restrictions. At cofinality $\lambda$ closure is inherited literally, using composition back to an earlier closed state for \eqref{lock}. Neutral lower actions lift by defaults and closure, with the usual option of a new omission at a fresh auxiliary address. For a trial from a closed state discard extra prohibitions before closing. Lemma~\ref{close} applies.
\end{proof}

For a cover there can be no hole in the final state by identity and truth of lower certificates. Thus $D_n(g(p,j(p),u,i))$ gives a subordinate partition with the original parameter. The $a_i$ diagonal of Section~\ref{failures} works unchanged against $\Sigma$ separation. Give the fresh input default index data, retain both $a$ prohibitions during the test, and discard any extra locks and omissions of a witnessing trial before making the opposite mark. If neither side is possible, keep both prohibitions. The resulting pair also excludes $\Pi$ reduction by complementation.

\subsection{Reopening an omission}

It remains to defeat $\Sigma$ reduction of the fixed pair $D_n(c_i(x))$. A direct product of two trials could make incompatible choices at a shared input. We first make a closed trial, then reopen just the addresses needed for the two tests. Its old impossibilities may no longer be true. Independent copies of the original trial will provide the missing points we still need.

Fix closed $X$, proposed existential halves $B_i$ and a condition. Take a neutral lower fresh $x$, omit both $c_i(x)$ and close to $Y$ with just the old auxiliary omissions and no new locks. Hereafter in this argument \emph{old} means from $X$. Introduce temporary locks
\[
    L^*=\{(p,u)\text{ in }Y:p\text{ old},\ f_Y(p,u)\text{ undefined}\}.
\]
On the same underlying $Y$ form $Y_i$ by adding these locks and dropping only the prohibition of $c_i(x)$. Each is intermediate over $X$. Decide $T_{Y_i}(B_i(x))$ for both $i$ on a common refinement.

\headerline{One test fails}
Use that $Y_i$, mark $c_i(x)$, keep the other address absent and call the result $V$. The compulsory answer fails permanently on the refinement. The arrow from $Y_i$ is intermediate, so the negative test used here was made \emph{after} reopening.

\headerline{Both tests succeed}
Take independent witnessing arrows over the common lower $Y$ with compatible projections. In a plain lower completion keep $F_Y$ except for both test addresses, and keep the locks of $Y$ and $L^*$ only. Retain $K,j$ for old $p$. A common $u$ belongs locally to $Y$. If a choice was made there it agrees on both axes. Otherwise for old $p$ the temporary lock prevented either assignment. For $p$ outside $X$ take all indices actually used on either axis and adjoin a previously unused integer as the new distinguished index. The union is finite, and no retained lock refers to such a $p$. Conflicting marks at these parameters have thus become unrestricted marks, without erasing anything. All $a$ decisions agree at common points by the retained prohibitions of $Y$. This gives an intermediate $V$ over $X$ with both actual witnesses on a common condition. Only lower arrows from the witnessing endpoints are asserted.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,point/.style={font=\normalsize,inner sep=3pt},a/.style={->,color=accent,semithick},b/.style={->,densely dashed,color=ink,semithick},lab/.style={font=\footnotesize,text=ink,align=center}]
\node[point] (x) at (0,0) {$X$};
\node[point] (y) at (2,1.05) {$Y$};
\node[point] (v) at (5.8,1.05) {$V$};
\node[point] (c) at (4,-1.05) {$Y_\xi$};
\node[point] (z) at (8,0) {$Z$};
\node[point] (h) at (10.65,0) {$H$};
\draw[a] (x)--(y);
\draw[b] (y)-- node[above,lab]{reopen and test} (v);
\draw[a] (x)--(v);
\draw[a] (x)--(c);
\draw[a] (c)--(z);
\draw[a] (v)--(z);
\draw[a] (z)--node[above,lab]{close} (h);
\node[lab,below=3pt] at (c.south) {$\xi<\omega_1$,\quad both omissions retained};
\end{tikzpicture}
\caption{The two uses of the trial. Solid arrows preserve the intermediate restrictions. The dashed arrow preserves only the lower structure. The copies supply a hole for the same old parameter in $Z$, so closure to $H$ is justified.}\label{fig:trial}
\end{figure}

\Needspace{8\baselineskip}
\begin{lemma}[Keeping the hole]\label{hole}
In both cases $V$ admits a justified intermediate extension with precisely the old protected auxiliary omissions.
\end{lemma}
\begin{proof}
Take $\lambda$ independent copies of the original closed $Y$ over $X$, disjoint also from $V$ outside $X$. In each, both test omissions at its own fresh point remain intact. On a plain lower completion $Z$ of $V$ and the copies over $X$, unite the restrictions and index data, using defaults for new parameters. Common inputs now occur locally in closed $X$. Even $V$ was intermediate over $X$, so all choices agree there. Hence $Z$ is intermediate over every axis, and the only prescribed auxiliary omissions are the old ones.

Fix a name for $p$ over $X$. Let $b_p$ be the value in $Y$ of some $u$ having no choice at $p$. On $b_p$, closedness of $Y$ supplies a hole at $p$. In $Z$ the join of the images of the copy values is $\pi_X b_p$ by Lemma~\ref{copies}. The event that a temporary lock for $p$ is present on the $V$ axis lies under this projection, since the underlying $Y$ is included there. On each copy event the corresponding hole persists by the intermediate arrow from that copy. Thus the entire lock region has a hole for the same $p$. Localizing to old names covers every temporary lock. Earlier locks already had justification.
\end{proof}

Close $Z$ by Lemma~\ref{coverclose}, as in Figure~\ref{fig:trial}. This is neutral above $X$. In the first case the singleton and its failed answer persist, in the second the two witnesses persist. This proves the remaining reduction failure once the final reading is justified. The point left outside the cover need not be the input on which we have prevented an assignment.

\section{Separating on both sides}\label{double}
In row 9 we must both extend disjoint pairs and partition covers. It is tempting to keep a definable list of successful separator codes. Lemma~\ref{directory} rules out even a $\bSI{m+1}$ list of covers containing complementary presentations for all the required partitions. We first give local rules that make no promise to fill a separator column. Section~\ref{assembly} will decide which requests to answer using all continuations through the prescribed sequence.

Work in $L$ with $\lambda=\omega_1$, $\Theta=\omega_2$. All references to reals of a template, membership, equality, graphs and subsets are forcing names with the local Boolean conventions of Section~\ref{states}. A restriction on a whole arrow holds with value one. In particular a witness on a small region is never an excuse to use a partially legal product. Use any ordinary boundary $\bd_m$, $m\ge3$, with the specified lower-completion clause of Section~\ref{states}. Call its arrows lower. Write $E(A_i^p(x))$ for a particular lower certified witness to side $i$ of the pair of existential presentations coded by $p$. In Boolean tests existentially join over the witnessing names. These events persist under lower arrows. The only later interpretation needed is their agreement with actual existential truth after the ordinary truth schedule.

\subsection{Records and the two kinds of columns}\label{two1}

At $m$ use three disjoint recursive ranges
\[
                   g(d,x,i),\quad s(d,x,i),\quad e_m(w,t),
                   \qquad i=0,1.
\]
The first two are selector slices. All coordinates can be recovered. Use $w$ in the allowed upper subject range for the auxiliary bans. A column has a real label $d$. A record specifies its label and a pair code $p$, including the input oracle. Neither the history of that record nor the oracle need be computable from $d$. Its eventual partition will use $d$ as a new real parameter. Use the following records.

\begin{itemize}
\item A coverage record $r$ uses $g(d_r,x,i)$. Any marks there must give a partial binary function $f_r(x)$, and a value $i$ requires $E(A_i^{p_r}(x))$.
\item A direction record $v$ uses $s(d_v,x,i)$. Such a record also stores a preceding specification $J_v$. Its choices must be functional and satisfy the rule in Section~\ref{two2}. There is no totality requirement for an arbitrary direction record.
\end{itemize}

No rule applies on unrecorded columns. The final construction will install the records it needs using fresh labels. Arbitrary states need not have been created by that construction.

A specification $H$ consists of a lower anchor, at most $\lambda$ records, a Boolean flag $D_H(r)$ for each coverage record, and a set $F_H$ of individual auxiliary addresses to leave unmarked. It includes every specification used by a direction record in it, in the following sense. The anchor extends the earlier anchor by a lower arrow, all its records are retained as the very same records, its auxiliary bans are retained and its flags can only increase. The earlier specification stays stored as it was. In particular no earlier test changes its domain when a flag increases. Distinct records of one kind have distinct labels with Boolean value one. A flag concerns a \emph{whole coverage record on a region}, while a lock below will concern an individual input. Call a record retired on its flagged region. Its past and future marks still have to be honest there.

For precision one can store records as ground objects with the lower templates on which their names were specified, transported by literal inclusions. Store the ancestors with their original anchors and identify inherited copies of a record. A direction record is added above its stored specification, which cannot contain it. Require ranks $<\Theta$ for this well-founded ancestry. Each inclusion uses the agreed names on the recording templates. For a common record, flags are names on the current anchor, and their images on subsequent extensions retain any earlier positive region. All our operations admit this convention. Unions take the union of the inherited records and the join of flags for each shared record. They introduce no new edge in the ancestry. Adding a record above at most $\lambda$ stored records still gives rank below $\Theta$. Each record and its ancestry use at most $\lambda$ objects, with all slots in the ambient pool of size $\Theta$. This is a set of presentations, stable under renaming. An anchor may be advanced by a lower inclusion with the same data. This does not alter the tests from an endpoint already above the new anchor, since precisely the same further lower extensions are available there.

\subsection{Fixed specifications, including unjustified flags}\label{two2}

An $H$ object is a lower extension $V$ of the anchor and a name $L$ for locks $(r,x)$ on inputs of its coverage records. A lock is allowed only on $D_H(r)$ and requires $f_r(x)$ undefined. Impose the auxiliary bans, the coverage rules and the direction rules below. For a stored subspecification $J$ the projection retains \emph{all} lower data and marks, and just the locks
\[
                     L|J=\{(r,x)\in L:r\in J,\ D_J(r)\}.
\]
It must be a $J$ object. Fixed-$H$ arrows are lower arrows between $H$ objects preserving locks, with arbitrary further admissible locks. In these tests neither a flag nor a new lock needs a justification. Their use in actual boundary states will be different. The projection of a fixed-$H$ arrow is a fixed-$J$ arrow. An extension to a larger specification also projects to a fixed-$H$ arrow if its endpoint retains the records, bans and flags, satisfies their rules and retains the old locks. Indeed one drops the requirements on the new columns while retaining their physical marks. Every earlier direction uses exactly its own fixed specification, and restriction of locks is transitive. This verification applies to included older specifications even if not stored as an ancestor of a particular direction record.

For a lower evidence test $E$ use
\[
             T_H(V,L;E)=
             \bigvee_{(V,L)\to (W,L')\ {\rm fixed}\ H}
                            \pi_V[ E(W) ].
\]
Use the analogous test for common evidence, with one common input and both witnesses. The possibility of a witness at an extension pulls back by composition. Write $T_J$ at an object of a larger specification for the test on its projection to $J$.

Here is the rule for an $s(d_v,x,i)$ mark. With $J=J_v$, require at the projection
\[
 \begin{split}
       i=1 &\ \Longleftrightarrow\ T_J(E(A^{p_v}_1(x))),\\
              &\neg T_J(E(A^{p_v}_{1-i}(x))).
 \end{split}
\]
Require the first equality also at \emph{every fixed-$J$ extension} there, on the image of the marking region. The second assertion already persists by composition. Functionality follows as well from equality to the common bit. These tests are by recursion on strictly earlier specifications. For any $H$, after their definition one forms $T_H$. This procedure does not use an assumption of totality, future availability of a bit, a generic extension, or the global word.

An $H$ object will be called decided for its coverage records if on every input of every such record there is a choice or a lock. In particular this requires an answer on the entire unflagged part. The definition is inherited by every projection in which the locks used at the base are still allowed, but not automatically by all subspecifications. The following product proof does \emph{not} presume that projections are decided.

\begin{lemma}[Product over a decided base]\label{decided}

Two or at most $\lambda$ independent fixed-$H$ extensions of a decided base admit the specified plain lower completion as a fixed-$H$ extension of each, with the union locks. Consequently $T_H$ for persistent lower evidence is invariant from a decided base to any fixed-$H$ extension, including one that is not decided on new inputs.

\end{lemma}
\begin{proof}
Any input shared by two axes comes locally from the base. Its assignment there persists with honesty, or its base lock forbids assignment on both axes. Locks thus fit, and new positive assignments keep their lower evidence. No new marks arise in the lower completion. Check the remaining requirements in order of the stored ancestry. On projecting the proposed union to an earlier specification the coverage and lock checks are already true by the checks for $H$. Forgetting some locks cannot introduce a conflict at an input already checked in the \emph{actual union}. The projection is a fixed earlier extension of each axis once its earlier records have been checked. The stability and the opposite exclusion on each contributing axis therefore give the prescribed bit in the union, and stability there by composition. This excludes conflicting direction marks even if the base had neither bit. This direct verification for the particular product avoids needing any product lemma over an undecided earlier base.

For invariance, if a condition in an extension under a positive base possibility denies further possibility, take an independent witnessing extension of the base below the projection of that condition. Apply the product just proved. The two conditions are compatible and the evidence persists, contradicting denial. The other inclusion is composition. The same proof covers a common-point test. \end{proof}

\subsection{Justified states and closure}\label{two3}

Say that $x$ is a hole for $r$ at an $H$ object if
\[
                 \neg T_H(E(A_0^{p_r}(x)))\ \land\
                 \neg T_H(E(A_1^{p_r}(x))).
\]
Holes persist on extensions projecting to fixed-$H$ arrows, since any later evidence would pull back. A state is justified if on $D_H(r)$ there is some hole for $r$, for each $r$. The point can depend on the region. It need not be an input where a lock is used. The term \emph{retired} thus means that in a justified state a genuine cover is already excluded on that region. It does not mean the column is frozen.

A closed state is a justified state with

\begin{enumerate}[label=\arabic*.]
\item the missing auxiliary addresses exactly $F_H$,
\item every unlocked coverage input with either side possible by $T_H$ assigned a bit.
\end{enumerate}

The anchor may be advanced to this state. On \emph{every} fixed-$H$ extension of a closed state the coverage choices on old inputs are frozen, including undefinedness. Indeed a new bit would either contradict a lock or supply the earlier possibility by actual evidence. Thus at a closed state any missing bit at a coverage input implies a hole somewhere in that record, by justification on a lock and by condition 2 otherwise.

Every justified object can be closed at fixed specification. Over $\lambda$ steps schedule filling unbanned auxiliary addresses, and at each earlier unlocked unassigned coverage input and earlier condition seek actual evidence of either side on a refinement by a fixed-$H$ arrow. If possible take the entire arrow. Any lock added during it is allowed on an already justified flag. Keep a bit already made, or on the still unassigned and unlocked success region add the witnessed conditional lower mark. A lock placed by the trial on this very input is also adequate for condition 2. All old flag justifications persist. A single allowed coverage mark is legal by checking the preceding specifications in order. Where the record is present it has the same honesty test, with at most the current locks. At any other place it is unrestricted. Directions already marked persist by stability. The same induction permits auxiliary fills outside $F_H$ and neutral lower arrows. At limits use plain lower completions and union locks. Conflicts in the positive data would already occur on a common leg of the chain. Stability is transferred by the ancestry check of Section~\ref{two2}. At the literal union an unlocked unassigned input with a possible witness would localize to an earlier name and bounded condition. A later visit supplies an answer or lock on a refinement, or the actual tail followed by the putative witness contradicts a failed search. The same localization proves the filling clause.

Take these closed states as $\bd_{m+1}$. Arrows extend the lower state and the specifications as above, preserve all old locks, and add records only with labels fresh over the source on the whole template. No fresh-input requirement applies to an increase in flags or to a lock newly put on an old blank. Each arrow projects to a fixed-specification arrow at its source by restricting locks. A new flag cannot erase an old direction test or allow a lock in its projection when its earlier specification did not permit it.

\headerline{Joining closed states}

For any given independent diagram use the specified plain lower completion. Take union records, flags, bans and locks. A label in two members belongs locally to their meet. A record not inherited from the meet has a label globally fresh over the meet, so such a shared recorded label must be the same inherited record. This also excludes an arbitrary mark at an active label from an axis on which it was unregulated. Each extra record has label fresh over every member not containing it. Conflicting coverage choices or locks would have common input locally in the meet, where the earlier closed decision persists. A ban against an auxiliary mark is excluded by the meet's complete auxiliary status. For direction marks the contributing member carries the very same ancestor specification. Project the proposed union to that ancestor. The coverage checks are inherited from the actual union, and the projected locks contain the earlier locks of the contributor restricted to the ancestor. By induction over the records this is a fixed-ancestor extension of the contributor's projection. Stability transfers the bit and its opposite exclusion. There is no need for unrelated axes to extend that ancestor separately.

This gives a valid object projecting to each member. Each positive flag has a hole from a contributing member, still a hole by projection. Close with exactly the union bans. At cofinality $\lambda$ the literal union is already closed by old-input localization, preservation of holes and composition. For the empty case use no records or bans on an unmarked lower start and close.

\headerline{The ordinary interface}

The occurrences at $m+1$ are precisely the bans of $e_m(w,t)$, with label that full address and subject $w$. A lower neutral fresh real $t$ permits one new ban on any requested upper subject on the requested region. The address computes $t$, hence was not old. Increase $F$ accordingly and close. With the old bans alone one gets neutral freshness. Earlier neutral tasks lift by closure. Set
\[
                    S_m(\neg B)=\neg T_H(E(B)).
\]
This is a persistent certificate, excluding a counterwitness by identity. Failure has a neutral response by taking the witnessing arrow and closing with the same bans. No unverified new flag need be created in any such response. The individual readout is exactly $D_{m+1}(w)=\exists t\,\neg D_m(e_m(w,t))$. Thus the ordinary boundary requirements of Section~\ref{states} hold. In particular this construction can be followed by any of the other local blocks or by another copy of this one.

\subsection{Four neutral operations and one comparison}\label{two4}

These are operations on the just defined boundary. A neutral extension here fixes the upper occurrences. Any intervening lower witness or lower mark is allowed subject to the rules.

\begin{itemize}
\item \emph{Register coverage.} Introduce a neutral lower fresh label for a specified pair, without closing first. Add its coverage record with zero flag and close. It was wholly unused. No obligation to show that this is a cover is needed. If it is a cover at final truth, a missing bit would give an actual hole there.
\item \emph{Flag a known hole.} Increase an old flag on a region with a current hole. Keep the old locks. The enlarged test class projects into the old one by ignoring the additional lock permissions, because all old direction records still use their own specifications. Hence the hole persists. Close. No earlier obligation whose correctness requires this to be a cover is assumed.
\item \emph{Install a direction record.} Suppose $J$ is an included specification, possibly based much earlier, with $D_J\le D_H$ on the common coverage records. Take a neutral lower fresh label, store this $J$ and the desired pair at its new direction record and close. There is initially no mark there. The record by itself makes no promise about intersections or future answers.
\item \emph{Lock blanks and answer.} Suppose on a closed state every coverage input of such a $J$ has a choice wherever $D_J$ is false. On all its flagged blank inputs put locks. This is permitted because $D_H$ includes $D_J$, and the current state is justified. All projections to previous direction specifications are extensions with their own permitted locks. The $J$ projection is now decided. Suppose further that the common-witness test for the recorded pair was impossible on the designated region at an earlier $J$ base from which this projection is a fixed-$J$ extension. For an old requested point take the bit from Section~\ref{two2}. Both possibilities cannot coexist on that region by the fixed-$J$ product at the \emph{now decided} projection and composition to the earlier base. The direction bit is stable by Lemma~\ref{decided}. The opposite side is impossible. A single conditional lower mark of that bit, if missing, is legal. Indeed the label is unregulated in its own earlier $J$, and in each specification where its record appears the identical bit rule applies. Induct over ancestors, using the just established stability in $J$ to check the new mark, and preserving existing marks by projection. Close. One may perform the action on a refinement deciding the bit.
\end{itemize}

The following comparison is needed when $J$ has been computed before making the flags justified.

\begin{lemma}[Using provisional flags]\label{provisional} Let $X$ be closed with specification $H$. Let $J$ be this specification with larger flags on the same coverage records and with unchanged anchor, directions and auxiliary bans. Consider $X$ as a $J$ object with its original locks. It is legal, though it need not justify the new flags. Suppose $Y$ is a closed boundary extension of $X$ in which the flags of $J$ are included and justified. A fixed-$J$ arrow $X\to Q$ can be taken independently over the lower $X$ from $Y$. On any plain lower completion over $X$ one can retain the specification of $Y$, unite the locks, and close, obtaining a \emph{neutral upper extension of $Y$} retaining all the lower evidence from $Q$.

\end{lemma}
\begin{proof}
$Q$ projects to a fixed-$H$ extension by dropping the extra locks, so coverage decisions on the common old inputs agree by closedness of $X$. A lock on a blank from one axis cannot conflict with a bit of the other there. Added locks from $Q$ have permission in $Y$. A mark from $Q$ cannot use a new record of $Y$, by freshness of its label over $X$ and intersection. It also cannot hit a new auxiliary ban of $Y$, by the complete auxiliary status at $X$. Marks on old directions from $Q$ use ancestor specifications already present at $X$. The ancestry argument above checks the union, projecting to $Y$ and to $Q$ with their respective permitted locks. Every flag is justified from $Y$. Close with just its bans. The old conditions combine when their projections overlap. The trial has supplied evidence without itself needing to be a closed or justified boundary state. In particular the extra auxiliary bans of $Y$ were never discarded.
\end{proof}

\section{One order for the entire sequence}\label{assembly}
Work at $\lambda=\omega_1$ and parse the given prescription as in Section~\ref{intro}. At any number of the permissible places we may have two-sided separation, even at consecutive levels. We must serve the outstanding requests at these places without assuming any compatibility between arbitrary later choices. The tests below range over continuations of the prescribed word, all defined in the ground.
\subsection{Geometry for a given infinite composition}\label{fc1}

Let $3=b_0<b_1<\cdots$ be the block starts for the prescribed word. The local constructions recursively give the systems $\bd_{b_i}$ with arrows projecting to earlier boundaries. They include the ordinary specified-completion clauses, neutral lower tasks, and the certificates and response arrows at each degree within a block. In a two-sided block there is deliberately no promise yet that any direction will have to be filled. All its ordinary axioms were verified without that promise.

A full state consists of compatible boundary states at all $b_i$ on \emph{one} template, with the same coherent choice data. A full arrow is an arrow at every boundary. These are sets of presentations since there are only countably many systems, each constructed by set recursion before taking full states. In particular they are defined before testing any separation request of Section~\ref{fc3}.

\begin{lemma}[Full completion]\label{fullcomp} A full state exists. Every independent diagram of at most $\lambda$ full states has a full completion containing the template union as a closed part. Moreover, at any block start $b_i$ one may prescribe the first plain completion of the projected diagram there, using an unmarked start for the empty diagram. The resulting full completion receives a $\bd_{b_i}$ arrow from that prescribed start. A full chain of cofinality $\lambda$ and size $\le\lambda$ has its literal full union.

\end{lemma}
\begin{proof}
The arrow from the prescribed start in this lemma may introduce further occurrences at $b_i$. In Section~\ref{sections} we will need a stronger conclusion for the special rank construction. Here is the argument that also accommodates blocks which fill lower addresses.

Make $\lambda$ rows with columns $i,i+1,\ldots$. At a column $j$ the diagram to be completed consists of the original family projected to $b_j$ followed by the chain of previous rows' entries of columns at least $j$, also projected there. Those entries extend every original member there. This is a well-founded meet diagram, with intersection at every meet, since a chain entry contains the templates of the members below it. The first entry of the first row is the prescribed start, or an ordinary unmarked start in the empty case. Later rows start with a plain completion at $b_i$. Passing from $j$ to $j+1$, the entries of earlier rows in columns at least $j+1$ are cofinal among their entries from column $j$ on. Thus the entry at $j$ already gives the specified plain lower completion for the diagram at $j+1$. At the first row this holds directly for the original diagram. Apply the local completion clause, with its lower arrow and all the upper legs. For an empty original family the first row uses the unmarked-start clause in succession. This proves both the plain-completion condition at the new column and the projected chain condition.

The template union has size at most $\lambda$. At every column the cofinal chain of that and later columns has cofinality $\lambda$, with this same literal union. Extend the coherent choices once on this union. The literal union clauses give compatible states by the cofinal subchains, and the columns below $i$ are obtained by projection. Taking each projection directly gives the literal full-chain assertion too. The construction starting with the empty family at $b_0$ gives existence. All old whole templates are included completely. When a prescribed start was chosen at $b_i$, the chain there starts with that very object, so the arrow from it to the union is in $\bd_{b_i}$.
\end{proof}
Two consequences will be used repeatedly.

\begin{enumerate}[label=\arabic*.]
\item A neutral $\bd_{b_i}$ arrow from the projection of a full $X$ is a plain completion of its singleton there. It can therefore be followed by a full arrow \emph{from $X$} with a $\bd_{b_i}$ arrow from the specified endpoint. Only persistence of the requested result is needed. No neutrality of the resulting full arrow is asserted.
\item The independent copies lemma of Section~\ref{states} applies to full extensions over a fixed full base. The density calculation is in the literal union of the independent copies. Even a later completion using further slots retains the resulting Boolean coverage by complete inclusion. No compatibility of arbitrary conflicting decisions was postulated. The needed full diagram was just constructed.
\end{enumerate}

\subsection{Simultaneously realizing possible holes on the old records}\label{fc2}

Fix a two-sided block at $m$, a full state $X$, and its closed $\bd_{m+1}$ projection, also denoted $X$ where no confusion results. Let $H$ be its current specification with anchor advanced to $X$. For each of its coverage records $r$ put
\[
    b_r=\bigvee_{X\longrightarrow W\ \mathrm{full}}
          \pi_X\big[\,\exists u\ \text{$u$ is a hole for $r$ in }W_{m+1}\,\big].
\]
The hole uses the \emph{current} fixed specification and locks of the projected endpoint. Its meaning was defined locally before the full systems were formed. It is persistent on boundary arrows. In particular $D_H(r)\le b_r$ by justification and identity.

There is one full arrow $X\to Y$ on which, for every old $r$, a hole actually exists on the entire image of $b_r$. For each nonzero concrete condition below $b_r$, choose one pointed witnessing extension with projection nonzero below that condition, refining the witness if needed. Density and the join definition give at most $\lambda$ such witnesses whose projected regions cover $b_r$. Do this for all the at most $\lambda$ old records. Take $\lambda$ independent copies of each of these pointed arrows over $X$ and a full completion by Section~\ref{fc1}. In the literal union any concrete condition meets at most countably many copies outside $X$. Use an untouched copy whose pointed event is compatible with the restriction to $X$. Hence the copy events cover the indicated projections. The events retain their holes in the full completion. Conversely a hole on the complement of $b_r$ in any further full extension of $X$ contradicts the definition. Thus on the complement of $b_r$ every input of $r$ is assigned at \emph{every} full successor of $X$, since a missing answer in a closed state entails a hole somewhere in that record.

If the chosen family is empty take $Y=X$. On $Y$ increase the old flags to include the images of the $b_r$, by the flag operation of Section~\ref{double}. The operation works for all these increases at once. Its justifications are the actual holes just obtained. Lift the operation to a full extension using Section~\ref{fc1} and still call it $Y$.

Define $J$ on the \emph{original} anchor $X$ by changing just the flags of $H$ to $b_r$, with the old records, stored specifications and auxiliary bans unchanged. All the old direction records still refer to their original flags. The projection of $X$ with its original locks is a legal fixed-$J$ object. It need not justify the $b_r$ there. The projection of $Y$ is a fixed-$J$ extension of that object. We now have two facts for every later full extension $Z$ of $Y$.

\begin{itemize}
\item On the unflagged region of each $J$ coverage record \emph{every} input in $Z$ has an answer.
\item On its flagged region all blank inputs in $Z$ can be locked simultaneously by a neutral $\bd_{m+1}$ operation, because $Z$ retains the flags and their holes. Then its $J$ projection is decided.
\end{itemize}

One need not classify new coverage records acquired in $Y$ or $Z$. They are not in $J$. In particular this is a single operation on a fixed set of records. No stopping argument over a continually growing list is needed.

\subsection{The two separation services}\label{fc3}

\headerline{Universal-side separation}

On any proposed pair of existential sets $A_i^p(x)$ to be handled \emph{if they cover}, take a fresh coverage record for $p$ by the neutral operation of the local proof. Lift to a full extension by Section~\ref{fc1}. At final truth a hole would imply a point outside the union, since identity would detect either actual witness. If the pair covers, the record is therefore assigned on every input by closedness and justification. Its choices are honest by the actual lower evidence. The two positively read columns give a partition subordinate to the cover, which separates the complementary disjoint universal pair on swapping sides.

\headerline{Existential-side separation}

Fix a pair of existential presentations $p$ with parameters from a full $X$, and a nonzero condition $q$ in $X$. Apply Section~\ref{fc2} for this $X,m$, getting the enlarged test specification $J$ and a full $Y$. Evaluate \emph{at $X$ with its original locks} the fixed-$J$ possibility of a common $x$ with evidence for both $A_0^p(x),A_1^p(x)$.

If it meets $q$, take a pointed witnessing fixed-$J$ arrow into $Q$ with nonzero projection below $q$, independent of $Y$ over the lower $X$. Lemma~\ref{provisional} joins $Q$ to $Y$ with a neutral $\bd_{m+1}$ arrow from $Y$, giving both actual lower witnesses on a positive refinement. In particular any locks that helped the trial are now legitimate on the records that allow them, because the holes are on the $Y$ axis. An auxiliary ban from $Y$ or a new recorded label from $Y$ cannot collide with a trial mark by intersection over $X$. Lift this neutral operation to a full arrow. The common point and both witnesses persist. Thus disjointness has been refuted on a refinement.

If the possibility misses $q$, on $Y$ install a fresh direction record $v$ for $p$ with \emph{stored specification $J$}. In particular we keep the original anchor of $J$ through the change to $Y$. Its fresh real label does not belong to $X$. Lift the neutral operation to a full arrow. Record in the external schedule that this column needs service on the image of $q$. At a later full state and any requested point, use Section~\ref{fc2} to lock its $J$ blanks, then perform the direction operation in the local proof. This is a neutral action at $\bd_{m+1}$ and hence lifts. The projection before and after locking is a fixed-$J$ extension of the original test base. If both sides were possible at the decided projection on any part of $q$, the product of Lemma~\ref{decided} would contradict the earlier common-point impossibility. The marked bit and the exclusion of the other side persist. This establishes a service at every later full state.

In each case there is success on a positive refinement. In the second case one real $d_v$ of the extension will be used in the separator for all points on the given region. It need not be computable from the pair. We use no operation requiring the real code of a successful separator to be recognized projectively.

\headerline{Why the order of these steps matters}
The number $b_r$ is computed over full continuations. The intersection test is made on the old template with the enlarged flags, before using the new labels of $Y$. Only the subsequent direction decision needs a decided base. Using the current local trials for the first calculation, or testing intersection only after adding new records, would lose the comparison in Lemma~\ref{provisional}.

\subsection{The single order}\label{fc4}

Start with a full state for the prescribed word. Form an increasing chain of length $\lambda$ of full states, using full completions at nonzero limits and the literal union at the end. Include the following three kinds of requests.

\begin{enumerate}[label=\arabic*.]
\item All ordinary responses to certificate failures at the first boundary past their degree, and all marking, filling and failure requests of the other blocks in Section~\ref{intro}. Take their neutral steps at their own boundaries and then lift by Section~\ref{fc1}.
\item For every two-sided position, both services in Section~\ref{fc3} for earlier pairs, with earlier conditions for the disjointness searches.
\item For each direction record \emph{requested in the second service} the pointwise direction actions on its designated region, on all earlier inputs and conditions. Other direction records acquired in a completion or a witnessing extension carry rules but no promise of service.
\end{enumerate}

Use the bounded enumerations of reals and concrete conditions at earlier stages, with formula indices and integer block indices. Use the insertion stage to index a requested column. This avoids enumerating all raw names. Repeat each finite tuple cofinally past all of its indices, checking applicability on a positive refinement. There are $\lambda$ slots in this schedule and each action uses at most $\lambda$ template slots, including Section~\ref{fc2}. At limits, previous successes and all external requests for records on the chain survive. Earlier projections in a later state are related by actual boundary arrows. In particular the off-flag assertion of Section~\ref{fc2} still applies when many steps at other degrees have intervened.

\begin{lemma}[Final truth]\label{finaltruth}
Every certificate in the final order agrees with truth for its specified presentation. The mark test at every block beginning reads exactly its occurrences.
\end{lemma}
\begin{proof}
Start with $S_2$. Given truth below $j$, an actual counterwitness gives a lower certificate, excluding $S_j$. Conversely localize a condition forcing failure with no counterwitness to an earlier tuple and bounded concrete condition. At a later visit no positive part of that condition can have $S_j$, by persistence into the final order. The response gives a particular lower witness on a strengthening, a contradiction. The same localization handles a missing permitted mark or unanswered direction, since the old permission or record persists. If a proposed partition or reduction succeeded on a condition, first decide its formula numbers, then localize \emph{all} its parameters and the condition. A later visit produces a permanent defect on a refinement. The negative tests used in these defects exclude actual answers by identity and the lower truth just proved. Actual witnesses force the indicated answers. This also explains why the responses need only succeed locally.

Now induct separately through block beginnings. Lemma~\ref{template} gives the base, on the allowed address range. For one step \eqref{next} reads the protected omissions, with $e_n(d,t)$ itself as the label. For a pair the two readings are
\[
 D_{n+1}(a)\ \longleftrightarrow\ a\in\dom G,\qquad
 D_{n+2}(d)\ \longleftrightarrow\ \exists z\
                         [e_{n+1}(d,z)\notin\dom G].
\]
Indeed for defined $G(a)$ just its recorded value escapes marking on the auxiliary slice. The second test reads the gaps, again individually before projection. Thus every interpretation used for the next block has been verified.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{joint}]
For the graph of Section~\ref{single} use $\exists z\,D_n(h_n(u,\lft{y,z}))$. Functionality holds even before projection. An actual lower witness is possible by identity. In Section~\ref{search} use $A_n(u,y)\land\neg D_n(h_n(u,y))$. An actual member has rank, so a least rank is attainable, the protected output has rank, and all competitors are marked. Projection gives the next graph. The other two paired rows have precisely the graph failures proved in Section~\ref{paircases}. In each single row the decisions, partitions or failures proved at closure now apply to the actual sets by Lemma~\ref{finaltruth}.

At a two-sided row, suppose a condition forces a disjoint existential pair to have no separator. Then localize its parameters and a concrete strengthening to a prior stage. A later visit cannot give the common-point alternative. The other alternative has a designated direction column, and every input is marked there by the further visits on that region. Functionality and exclusion give a complementary extending pair. This contradicts the condition. For covers the first service gives the partition as proved in Section~\ref{fc3}. In both cases the formulas use the fresh column label as allowed by unrestricted boldface. The diagonal~\eqref{diag} excludes both reductions and both uniformizations there.

At every reduction sign the lightface reduction of that diagonal supplies the opposite failures by Lemma~\ref{tags}. This accounts for all nine rows, with the two initial levels from Section~\ref{logic}. The template bounds give preservation. Everything is on one template in $L$, built before any of the eventual parameters. This includes a prescription with two-sided separation at every degree from three on.
\end{proof}

\section{Independent witnesses and the section dichotomy}\label{sections}

The rank construction must do something the word construction did not require. A failed search for a witness in a section must exclude the \emph{eventual order itself} as a source of such a witness. For this we construct the class of possible full continuations before conducting the search.

\subsection{All finite degrees on one template}

Repeat row 3 from degree three onwards. We use full states and arrows as in Section~\ref{fc1}. The following strengthening is what makes a single fixed relation possible.

\begin{lemma}[Full completion without new bottom marks]\label{full}
At an odd $m\ge3$ prescribe a plain $\bd_m$ completion $V$ of the projected full diagram, unmarked for the empty family. The full completion can receive a \emph{neutral} $\bd_m$ arrow from $V$. Full chains of cofinality $\lambda$ within the size bound have literal full unions.
\end{lemma}
\begin{proof}
Run the array of Lemma~\ref{fullcomp} with columns $m,m+2,\ldots$. Moving one column to the right now adds only the neutral fresh-real step of Lemma~\ref{fill} to the prescribed lower completion. By the observation after that lemma choose it neutral at every lower boundary. Thus throughout the first row no new $m$ mark appears. Each subsequent row starts with a plain completion, so by induction it adds none either. The cofinal column unions have the same template and agree on the common cofinal subchains as before.
\end{proof}

Thus full states exist. A neutral $\bd_m$ move from the projection of a full state is itself a plain completion of the singleton diagram there, and so lifts to a full arrow retaining its persistent result. In particular, over a full $X$ add a dummy slot and use this observation at three. We obtain a full $Z$ with a real $x$ fresh over $X$ and no new bottom mark. No old subject equals $h(x)$ on any positive region since it computes $x$. By Lemma~\ref{template},
\begin{equation}\label{blank}
                      Z\ \forces\ \neg\exists y\,\Psi(h(x),y).
\end{equation}
Here and below forcing by a state means forcing by its underlying order. The assertion concerns all reals of $Z$, including those added in completing the diagram.

\subsection{The witness calculation}

At $Z$ choose the enumeration names for its reals. For every such parameter $a$ and every odd-degree presentation $A_j(v(a,x,y))$, $j\ge3$, form the possibility over \emph{all full arrows} from $Z$ of
\begin{equation}\label{event}
              \exists y\,[\,\Psi(h(x),y)\land S_j(v(a,x,y))\,].
\end{equation}
Use a separate request for each code and parameter, and denote its Boolean value of possibility by $b$. Both conjuncts persist for a particular witness. Such a witness is fresh over $Z$ on the region of success. Equality there to any $Z$ name on a positive part would contradict \eqref{blank} by downward Shoenfield absoluteness for the first conjunct.

\begin{lemma}[Simultaneous repetition]\label{multiply}
One full extension of $Z$ ensures that in every further full extension, simultaneously for all these requests, \eqref{event} has $\lambda$ distinct witnesses on $b$ and none off $b$.
\end{lemma}
\begin{proof}
There are at most $\lambda$ requests. For each, choose at most $\lambda$ pointed witnessing arrows whose projections have join $b$. Indeed below every nonzero concrete condition under $b$ take one success with nonzero projection below it. Make $\lambda$ independent copies of each over $Z$. The family fits the size bound. First take the plain bottom union, then apply Lemma~\ref{full}. By Lemma~\ref{copies}, on $b$ there are successful copies of arbitrarily large index and distinct successful witnesses across copies. Regularity of the preserved $\lambda$ gives $\lambda$ witnesses. All these lower bounds persist. Conversely any witness in a further full state is on an arrow included in \eqref{poss} by composition. Its condition therefore lies under the image of $b$.
\end{proof}

The second argument would fail for a search over a chosen list of preferred continuations. The first would fail if one tested only the higher certificate. It is the actual low-complexity conjunct in \eqref{event} that puts every witness outside the common part.

\subsection{The terminal order and the norms}

Construct a chain $(X_\alpha)_{\alpha<\lambda}$ of full states, using full completions at nonzero limits. From $X_\alpha$ take $Z$ and $x_\alpha$ as in \eqref{blank}. Use the same family as in Lemma~\ref{multiply}, enlarged by two lists of requests over the enumeration of $Z$.
\begin{enumerate}
\item For every $j>2$ and instance $v$ request a particular $z$ with $S_{j-1}(p_j(v,z))$.
\item For each odd $n\ge3$ and subject in $\addr_n$ request a mark at that subject.
\end{enumerate}
The first possibility covers failure of $S_j$ and the second covers permission to mark. For instance, at odd $n$ a permitted mark is made by a neutral $\bd_{n+2}$ step. Each such finite request on any positive part lifts by the singleton case of Lemma~\ref{full}. Its condition stays nonzero with the same projection bound. For these two lists one realization on the indicated region suffices, with no freshness requirement. Take the full completion for $X_{\alpha+1}$, and finally the literal full union $X_*$.

Every real in the final extension belongs locally to an earlier enumeration. Induction from $S_2$ gives $S_j=A_j$ there. A positive certificate excludes an actual lower witness by induction. A negative on a tuple implies a negative already at the corresponding $Z$ by persistence of positives. The first list supplies the required lower witness. Similarly the second list and invariance give every permitted mark. Goodness and the map prohibitions exclude every forbidden one.

In particular all $h(x)$ are marked, so \eqref{R} is total. For a final $a$, all sufficiently late $Z$ contain it. Any predicate projective in $(a,x_\alpha)$ can be padded to an odd $\Pi$ presentation of degree at least three. Its code was included at that very $Z$. Lemma~\ref{multiply} and final truth give \eqref{dich} simultaneously for the entire tail of pairwise distinct $x_\alpha$. In particular, were $F\subseteq R$ a projective relation with nonempty countable sections, first join all its real parameters into $a$, then take such an $x_\alpha$ and use $C'=F_{x_\alpha}$. This contradicts \eqref{dich}.

Finally \eqref{reader} starts the decoding induction. If $D_n$ reads the marks at odd $n$, the only missing $e_n(a,t)$ are the value components of $G$. Hence $D_{n+1}$ reads $\dom G$, and $D_{n+2}$ reads the gaps with the indicated subject by \eqref{next}. On $A_n$ use the ordinal $r_\Theta$ of the final state. Its values agree on locally equal names by \eqref{poss}, so this is an ordinal function in the extension. Its domain of ordinal values is exactly $A_n$. For $\triangleleft$ equal to $\le$ or $<$ the formula
\begin{equation}\label{normtest}
       A_n(v)\ \land\ \neg D_n(c_n^\triangleleft(v,w))
\end{equation}
is lightface $\PI n$ and gives exactly \eqref{starred}, by \eqref{protect} and the marking calculation. Equal ordinal ranks give both weak comparisons and neither strict one. An absent left member fails both tests, and an absent right member passes both for each present left member. Thus these are genuine norm comparisons.

Pull back along the presentation of each instance, including its free parameter and tuple coordinates. Use \eqref{project} for the even degree. Together with the coanalytic base, this gives all the claimed positive norms. Reduction on the tagged union and Lemma~\ref{tags} exclude dual norming, even with extra real parameters. This proves Theorem~\ref{norms} and supplies model C of Corollary~\ref{four}. It gives no convergence condition for a scale.

\Needspace{26\baselineskip}
\subsection{How much can the four models share?}
Return to the four examples of Corollary~\ref{four}. Their projective answers differ, so their reals must differ. Yet we can arrange for the intersection of any two of these sets of reals to be one fixed set.

\begin{proposition}[Common intermediate extension]\label{common}
The four models can be taken over the same initial product extension $W$, inside one cardinal-, cofinality- and $\GCH$-preserving extension of $L$. Their sets of reals intersect pairwise in exactly the reals of $W$, properly contained in each. Each forcing over $L$ can have density exactly $\aleph_1$.
\end{proposition}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={text=ink,font=\small}]
\node (base) at (0,0) {$W$};
\node (top) at (0,3) {product extension};
\foreach \model/\x in {A/-4.8,B/-1.6,C/1.6,D/4.8}{
 \node[font=\bfseries\small] (\model) at (\x,1.5) {Model \model};
 \draw[->,accent] (base) -- (\model);
 \draw[->,accent] (\model) -- (top);
}
\end{tikzpicture}
\par\smallskip
{\small Arrows denote inclusion. Each of the four middle models adds its own reals.}
\end{center}
\begin{proof}
Use the same trees, and relabel the columns in $L$, padding as in Lemma~\ref{template} if needed. Unused columns add no reals over the corresponding old extension, so all asserted signs are unchanged. Let $W$ be the extension by $C_\lambda\times P^0$. In $W$ take the product of the four evaluated coding iterations. Each is Knaster. Given an uncountable family of concrete conditions, thin their finite label supports to a $\Delta$-system with identical stems on the root. Two combine by union of guards at common coordinates and retention of the other labels, since \eqref{guard} tests only new stem digits. Thinning four times gives the product assertion. Its dense size is at most $\lambda$, and the name counts of Lemma~\ref{template} apply. There is only one branch product.

The coordinate generics give the four models. The rectangle argument of Section~\ref{states} shows that common reals are exactly those of $W$. The first coding slot of each iteration adds a real over $W$ by the fresh-digit argument. We may include a dummy slot at the start of each construction. We assert no particular spectrum for the product extension.

For the density lower bound prescribe the bits on one countably infinite set of closed coordinates in all ground ways. These $\lambda$ conditions are pairwise incompatible. The reverse bound follows from Lemma~\ref{template}.
\end{proof}

\parthead{IV}{Choosing the size of the continuum}
\section{The attainable sizes of the continuum}\label{scaleup}
Consider $\lambda=\aleph_{\omega_1}$. We must get $2^\omega=\lambda$ but $2^{\aleph_1}=\lambda^+$, since in $L$ we have $\lambda<\lambda^{\aleph_1}\le 2^\lambda=\lambda^+$. What has to fit inside $\lambda$ is the supply of \emph{countable} lists. A separate, regular ordinal bounds the dates.
\begin{proof}[Proof of Theorem~\ref{continuum}]
Work in $L$ with $\lambda$ as in that theorem. The iterations of Sections~\ref{forcing}--\ref{search} were formulated with this change of size in mind. We spell out the limit arguments because there is no regularity assumption on $\lambda$. Set $b_0=3$ and parse the tail into $\ps,\s,\nn$, with successive starting degrees $b_i$. Use Section~\ref{single} for both single cases and Sections~\ref{chooser}--\ref{search} for the pair. We do not need full continuations or the separation requirements here.

In $L$ construct an array indexed in row order by $\lambda\times\omega$. Entry $(\alpha,i)$ is a $\bd_{b_i}$ state. For each $i$ the entries in columns at least $i$, projected to this boundary, are to form a chain in chronological order. At column $i$ of a new row require a plain completion there of those projections from strictly earlier rows.

Begin a row with the literal bottom union and coherent choices, starting with the empty template. Before recording the first entry add a last dummy slot, plain at three. No lift of that slot on its own is required at a higher boundary. To go from $i$ to $i+1$, the projections from columns at least $i+1$ in previous rows are cofinal among those from columns at least $i$. Thus the current entry is already a plain lower completion for the required upper family. Use precisely it as the specified starting object. The resulting lower arrow and the arrows from the upper family give both induction requirements. In the first row use the unmarked clause. One neutral request may be performed at its designated column before finalizing the entry. It preserves plainness there, though it can be substantial at lower degrees.

Use the schedule of Section~\ref{states}, one request per row. Include responses to failure of every certificate at the first boundary beyond its degree, every permitted mark of a paired block, and every proposed pair of reductions for the tests at $\nn$. Use tuples of enumeration entries from strictly earlier rows together with earlier dense conditions. For a conditional request work on a refinement of the region requiring action if it meets the given condition. Lower tasks can be lifted through the intervening constructions.

Take the literal template union. For each fixed $i$ the subchain in columns at least $i$ has cofinality $\cf(\lambda)>\omega$ and the same union. Its inherited data give the boundary on this very template. The projections agree since the subchains are cofinal, and one extension of the coherent choices suffices throughout. There is a single forcing before any final parameter is given.

All the smaller searches used in the array have the same bounds. In closing a single state the end of $\lambda$ visits has uncountable cofinality. A putative missed assignment localizes to an earlier active entry and a concrete condition, and the actual suffix to the end followed by the alleged witness was a possible trial. In a paired state at most $\lambda$ projections suffice for any requested Boolean cover, by density. Reserve $\lambda$ independent copies per projection and separate supplies for the two sorts of requests. A concrete condition in their union uses only countably many off the base. Lemma~\ref{copies} therefore gives coverage. Use the first successful copy only on the active region of its index. The proof of Lemma~\ref{batch} needs no enumeration of length $\lambda$ by distinct reals in a smaller state.

A union of $\lambda$ bounds on dates is bounded in $\Theta$. At the end of $\lambda$ rounds of saturation the strictly increasing endpoints have supremum of cofinality $\cf(\lambda)$, again enough for a literal union. The localization argument in Lemma~\ref{saturate} uses a bound above the dates of the witnessing endpoint. The ordinal bounding the thinning of the arrow classes may be larger than $\Theta$ and is independent of this calculation. Thus the truth and reading inductions of Lemma~\ref{finaltruth} apply on the cofinal columns. Each row adds a distinct fresh real by its first slot. Lemma~\ref{template} and the name count in Section~\ref{forcing} now give the claimed powers. For necessity apply Section~\ref{logic} and K\"onig's theorem.
\end{proof}

For $\lambda=\omega_3$ this gives the plateau and preserves stationary subsets of $\omega_3$ from $L$. Indeed the order is $\omega_2$-cc. Below a condition forcing a club, bound the possible next members above each ordinal by a maximal antichain. The limit closure points of the resulting function form a ground club forced into it. These facts already suffice for Part V. The rest of this part proves the additional assertion about the \emph{specified} sentence in Theorem~\ref{main}.

\section{The sentence to be preserved}\label{keyspec}
The extra requirement in Theorem~\ref{main} is a definable enumeration of all subsets of $\omega_2$, each accompanied by a correct stationarity bit. Its definition is prescribed in advance. To see why an extra argument is needed, imagine adding the reals for the desired projective spectrum \emph{after} building the enumeration. There would be new subsets to list, and even a test on the old indices could acquire new witnesses. We instead build the enumeration around the real-adding forcing. First we control false witnesses to its test on triples of reals. Then we take an intermediate model containing exactly the branches that record the new enumeration.

We use Paper I in its version of 26 December~\cite{Coding}. Write
$\nu=\omega_1,\ \mu=\omega_2,\ \kappa=\omega_3$ in the rest of the argument. These are respectively $\mu,\kappa=K,\lambda$ of that paper at height three. We recall the specification so the extra compatibility to be proved is unambiguous.

At the true cardinals the graph is $G_3(b,X,d)\equiv\exists w\,R_3(\omega,\nu,\mu,b,X,d,w)$, with the bounded matrix of~\cite[\S7]{Coding}. The sentence asserts that the continuum is at least $\kappa$, this graph is total on the ordinals below $\kappa$, single-valued in both outputs, covers $\mathcal P(\mu)$ in its first output, and gives $d=1$ exactly for stationary $X$. More precisely its six clauses have matrices as in~\cite[\S2, (L)--(N)]{Coding}. For a positive bit every club must meet $X$, and for a negative bit some club must miss $X$, with the graph witness universally quantified in these implications. To remove the cardinals, combine the matrices as $\Theta_0(\vec a,\vec y,\vec z)$ and take exactly
\[
 \forall\vec a,\vec L,\vec y\ \exists f,\vec z\
 [\neg\mathsf{Lists}(\vec a,\vec L)\lor\mathsf{Escape}(\vec a,f)
                  \lor\Theta_0(\vec a,\vec y,\vec z)].
\]
The lists certify $a_0=\omega$, increasing ordinals, and injections of every $\xi<a_i$ into $a_{i-1}$ for $i=1,2$. Escape gives an injection of some $a_i$ itself into its predecessor. Without escape the cardinals are correct. Throughout, $\sigma_3$ is this sentence $\sigma_3[R_3]$.

\headerline{Reading the graph from the key}
Use the tuple rank $\pi$ of~\cite[\S7]{Coding}, by maximum and then lexicographically, separately at each arity. Write $\pi_\rho=\rho+\pi$ with ordinal addition. A partial binary table $P$ on $\rho^2$ reads bit $s$ at $b\in[\rho,\rho^+)$ if, for a bijection $e:\rho\to b$, we have
\[
                    P(\xi,\operatorname{otp}(e[\xi]))=s
                           \quad\text{on a club of $\xi<\rho$.}
\]
Two such readings agree since the initial images of two bijections agree on a club. The witness for $(b,X,d)$ supplies the following data.
\begin{enumerate}
\item A key $a\subseteq\nu$ passes $E(\pi(l,\chi_a(l)),\nu,\mu)$ for every $l<\nu$. It specifies $P_1$ on $\nu^2$ by $P_1(u,v)=s$ iff $\pi(u,v,s)\in a$. For $P_2$ on $\mu^2$ read the truth value of $P_2(u,v)=s$ in $P_1$ at $\pi_\nu(u,v,s)$. A missing entry requires two negative readings.
\item For a tree of height $\rho$ on a subset of $\rho$, use the three predicates $M_h(u,v)$ for node membership with $v=0$, strict precedence and height $v$, respectively. Include the tree checks of~\cite[\S7]{Coding}, in particular height onto $\rho$ and linearly ordered predecessors, one at each lower height. For upper tree $j$ of height $\mu$, read every predicate bit in $P_2$ at $\pi_\mu(j,h,u,v)$. For bottom tree $j$ of height $\nu$, certify each bit $e=M_h(u,v)$ by giving the upper tree at $\pi_\mu(j,h,u,v,e)$ and a cofinal branch through it.
\item Give bottom trees with cofinal branches at all indices
\[
        \pi_\mu(b,\eta,y_{X,d}(\eta)),\quad
        \eta\le\mu,\qquad y_{X,d}=\chi_X{}^\frown\langle d\rangle .
\]
The final position carries the stationarity bit.
\end{enumerate}
Even the bottom indices use offset $\mu$. Each certificate has hereditary size at most $\mu$. These are positive tests. We obtain uniqueness by excluding the other side at each step, using the table, independent tree and decoding lemmas of~\cite[\S\S7--9]{Coding}.

\headerline{The test for the key}
We recall $E$ and the precise inputs from~\cite[\S\S3--4]{Coding}. A binary real $t$ presents $i<\nu$ if it codes a strict well-order of $\omega$ of type $\omega+i$. To the $n$th vertex of a ray attach a cycle of length $5+2n+t(n)$ at one vertex. Adjoin two vertices $c,d$. The hypergraph $H_t$ has all triples containing $c$ and all triples of $d$ with an edge of the graph. A copy is an injection preserving edges. Set
\[
 B_{\rm tr}(x,y,z)=\{m:(\exists^\infty k)\ (m,k)\in x\cap y\cap z\}.
\]
Use Cantor pairing. For $\operatorname{val}$ use even positions for the domain and odd paired positions for the strict well-order on it, requiring both endpoints of each pair to lie in the domain, with value its type and default zero for invalid codes. $E(i,\nu,\mu)$ asks for a presentation $t$ and a sequence of $\mu$ reals such that for each $\delta<\nu$ the indices can be colored with $\nu$ colors with no monochromatic copy of $H_t$ on triples of $\operatorname{val}(B_{\rm tr})<\delta$. Distinct indices may carry equal reals.

There are countable hypergraphs $\mathcal K_j$ containing a copy of $H_t$ precisely for presentations of $j$, even new ones in $\nu$-preserving extensions. Write $G_i$ for the disjoint union of the $\mathcal K_j$ for $j\ne i$ on ordinals below $\nu$. A triple of functions $\nu\to\nu$ is free for $i$ if at its first split the values are distinct and form an edge of $G_i$. No copy of $H_t$ for $i$ can have all its edges free.

Given $S\subseteq\nu$, force the functions $z_v:\nu\to\nu$ for vertices $v\in S\times\mu$ by countable partial functions. The grouping lemma of~\cite[\S4]{Coding} applies to $\mu$ disjoint lists of vertices of a common countable or finite length with the tag at each position fixed. For $j\notin S$ it gives disjoint countably infinite groups of lists indexed by the vertices of $\mathcal K_j$. Choosing one list per vertex of an edge gives a free split at every corresponding position, for its tag.

Label a triple of vertices of one tag $i$ which is not free for $i$ by a fixed real coding its splitting height. All other labels code zero, with one common default. The order $Q$ assigns binary strings of a common finite length to a finite support of vertices. Extend by increasing length and support. At a new digit $(m,k)$ allow three simultaneous ones on an old triple only when $m$ belongs to its label. Zero padding gives complete restriction to any set of vertices. The order is Knaster, and the generic reals give exactly the labels under $B_{\rm tr}$ by density~\cite[\S4]{Coding}.

The issue is to prevent a new sequence of reals from passing an unintended test. For this we need a single ordinal bound \emph{before} deciding the colors of the indices.

\section{Stability under changes of columns}\label{stability}
We first work with small diagrams. In one temporary calculation we will allow corresponding columns to be equal. We need only a bound there, so no occurrence theorem for equal columns is required.
\subsection{Concrete diagrams}\label{st1}

Work in an outer model with the same countable ordinal sequences as \(L\). Use Section~\ref{writer1}. A small diagram consists of

\begin{itemize}
\item a countable restriction \(Q_0\) of the finite triple-label order of Paper I, and the full ground \(B\),
\item countably many finite-label writer slots in a fixed well-ordered dependency extension, each with a specified unbounded column \(g_i\subseteq\nu\),
\item a countable recipe at each slot for the subject real, and countable recipes for finitely many output reals.
\end{itemize}

Columns have constructible initial segments. The recipes below are Borel tests on the generic data with ground countable lists. For actual restrictions first choose deciding antichains after the closed forcing. Each bit is read by asking whether some listed positive concrete entry holds. Concretely root membership is membership in the two root filters. At a writer label \((a,F)\) test \(a\subseteq r_i\) and
\[
                  (r_i\setminus a)\cap d_\xi=\varnothing
                         \quad(\xi\in F\cap Y_i).
\]
This is exactly label membership. Necessity follows by extension. Conversely every generic condition at that slot is compatible with the label if the test passes, since its own guarded sets have received no forbidden digit in the union. The generic meets the dense decision between extending and incompatibility. Apply the criterion successively to the finite support. Each particular payload bit, at fixed columns, uses just the static data, earlier subject and branch tests. Thus this is a countable recipe, even for evaluating a concrete condition that mentions a guard whose status the condition did not decide. On other columns we \emph{define} the subject or output bit by this same disjunction whether or not the list is then an antichain. This gives a legitimate diagram for arbitrary columns, including repetitions. A countable partial order of dependencies can also be used if the recipes reference predecessors only. Take any well-order respecting it.

The order is ccc by independence, Knaster of \(Q_0\), and the finite-support argument. Use for its regular open algebra the following presentation. A finite concrete condition is called active if the prefix at each label forces all its guards in \(Y_i\). These conditions are dense in the separative sense. At the last label decide the finitely many guard bits, discard those decided inactive (equivalent below that prefix), and use induction to refine the prefix. Original finite labels can still be used in recipes. For two active conditions compatibility is exactly root compatibility and, at every shared slot, each stem's extra digits missing the other label's guard sets. Necessity uses activity, and sufficiency follows by taking the union of the labels over a common root strengthening. The stronger prefixes retain activity. The same union argument works for any finite collection satisfying these tests with a joint root bound. A sufficient order for active refinements uses literal inclusion of stems and guards with the avoidance test. When a literal condition must be strengthened, an equivalent refinement in the active presentation suffices for all forcing assertions. In particular maximal antichains of active conditions decide names.

\subsection{What an initial segment of the columns decides}\label{st2}
A bound on a countable order type will be useful only if it holds for many different continuations of the columns. We first show how to keep the decisions in one countable elementary submodel intact.

\begin{lemma}[Stability]\label{stablelemma}

Let \(M\prec H(\chi)\) be countable in this model, for sufficiently large regular \(\chi\), containing the whole diagram, the guard and writer conventions, and the parameters of the tests under consideration. Put \(\delta=M\cap\nu\). All slots and all members of \(Q_0\) are in \(M\). Suppose the columns are replaced by unbounded columns with the same restrictions to \(\delta\). We allow the replacement in any further extension with the same countable ordinal sequences, in which \(B\) is still ccc. Ground comparisons below refer to the original diagram. All the following hold.

\begin{enumerate}[label=\arabic*.]
\item Every ground active condition in \(M\) is still active, with the same structural comparisons and incompatibilities among those conditions.
\item Every maximal antichain of active conditions belonging to \(M\) stays maximal.
\item For the recipes in \(M\), the Boolean values are transported from the countable collapse, in the sense that in a new generic they are evaluated by the induced generic on the old conditions in \(M\). This also holds for countable Borel tests in \(M\) on the indicated outputs.
\end{enumerate}

In particular let \({\rm val}(z)\) be the countable order type of a coded well-order, with the default of Paper I otherwise. For three output reals, in the ground diagram choose a positive countable ordinal \(\zeta\) strictly bounding every possible value of
\[
            {\rm val}\bigl(B_{\rm tr}(y_0,y_1,y_2)\bigr),
\]
where \(B_{\rm tr}\) is Paper I's triple-of-reals operation, unrelated to the branch product \(B\). Such a bound exists by ccc. Choose \(M\) containing it and the decision data. The \emph{same strict bound} holds in the replaced diagram. This conclusion requires no absoluteness of the forcing relation for arbitrary formulas.

\end{lemma}
\begin{proof}

Regard \(M\) as collapsed when using its forcing statements. All finite positions, countable lists in \(M\), and countable ordinals there are identified with their original values. For \(\xi<\delta\), the recipe for a particular \(Y_i(\xi)\) agrees as a test on the subject and branch data. Indeed all ordinal arguments of an in-range address are in \(M\). The original bounded information for a hit or first-hit test is bounded in \(\delta\), by elementarity. Both the positive and preceding negative answers persist. Permanent bits are unchanged. This is why bounded local reading of the flag set was used.

Induct on prefixes, including the full small order. For the root alone the forcing is unchanged, and a maximal antichain in \(M\) is countable, contained in \(M\), and maximal in the unchanged order. The same statements hold in the allowed further extensions because the underlying ground conditions and their comparisons are unchanged. In the induction step, activity at a slot of an old condition in \(M\) transfers by the earlier prefix assertion for the relevant \(Y_i(\xi)\). This proves 1 before proving 2. Agreement on compatibility of active conditions uses the structural criterion just given. At a limit every active condition has finite support, so 1 follows on earlier prefixes too.

Fix a maximal antichain \(A\in M\) of active conditions of the prefix under consideration. It is countable and \(A\subset M\). Let \(q\) be any new active condition. Split its guards into early (\(<\delta\)) and late. Keep the root, all stems and the early guards in a formal record \(q^-\). This record is not assumed active in the old order.

For each early guard in \(q\) at slot \(i\), take in \(M\) a maximal active antichain deciding the corresponding \(Y_i\) bit in the \emph{strict} prefix. It remains maximal by induction and gives correct decisions by 3 there. Choose positive entries from these finitely many antichains simultaneously compatible with \(q\), by evaluating them in a new generic containing \(q\). They are all in \(M\). Their simultaneous structural tests with \(q\) pass, including compatibility of every extra stem digit with the late guards. Take the union of the entries and \(q^-\), with a common root strengthening. In the old order this gives an active condition \(q_0\). To see this, go in increasing slot order. The indicated earlier deciding entries are extended by the combined prefix, by the structural tests against their guards. They force the early bits from \(q^-\) positive, and their own guards are active by the same refinement. This proves legality and activity. All finite data here are old. If necessary the joint root bound is chosen in the old root, where the conditions are unchanged. In particular no assumption that the old prefix of \(q^-\) by itself makes the same decisions is needed.

Introduce one variable in Cantor space for each distinct late guard, repeated wherever that guard occurs. For these variables form the open set \(O\) saying that some member of \(A\) passes the structural compatibility tests with the record of \(q\) using the variable prefix sets in place of the late guards. Each test against those variables is clopen because only finitely many stem digits are involved. This open set has a code in \(M\). The following detail matters for the possibly large branch part of \(q\). Only coordinates used by \(A\) are relevant, a countable set in \(M\). Fix an infinite countable height in \(M\) bounding all nodes used in \(A\). Replace any higher node of \(q\) on those coordinates by its predecessor at this height. The compatibility pattern with \(A\) is unchanged. All the finitely many retained nodes now belong to \(M\), by countability of those levels, and \(Q_0\) is countable in \(M\). The remaining data are finite slot positions, stems, early guards and the finite repetition pattern. This proves the coding assertion without requiring \(q\in M\).

Let \(V\) be the clopen neighborhood requiring that the extra digits in \(q_0\) beyond the stems of \(q\) miss the variable sets at their relevant slots. It contains the actual tuple, by the choice of deciding entries. The finite code for \(V\) is in \(M\). For any tuple from the dense permanent family lying in \(V\), add the corresponding permanent guards to \(q_0\). This is an active condition of the old order. Some member of \(A\) is compatible with it. That member passes the tests against the original record with these substitutions, since the extra stem digits in \(q_0\) already pass by \(V\). Thus \(O\) is dense in \(V\). By Section~\ref{writer1} the actual tuple of distinct late reals belongs to \(O\). For zero late guards the same conclusion follows directly from \(q_0\). Consequently \(q\) is compatible with some member of \(A\) in the new order. This proves 2. The proof also handles a limit prefix since each bit decision was taken in a strict earlier prefix.

For clarity about 3, the new generic on the retained active conditions is generic over the countable collapse. Every dense set there has a maximal antichain there, and elementarity gives an actual maximal antichain in \(M\). Directedness follows by meeting the dense decisions for any two such conditions, or by taking the joint union and refining the root in \(M\). Incompatibility and the literal active refinements are preserved. The induced generic agrees on smaller prefixes by complete restriction. Root filter queries in \(M\) and stem digits agree because the root decisions use root conditions in \(M\), and a stem bit can be decided positively by inclusion or negatively by an active guard preventing it. These decisions are dense, since an unguarded digit can be added. For a decision in a prefix, membership in the lifted cylinder is the same as membership for the restricted generic. Thus induction on the countable lists gives agreement on subject and output bits, using the earlier agreement on all consulted payload bits. All the lists in \(M\) are contained there pointwise. Equivalently the distinct ground Boolean decisions are separated by the transferred maximal antichains. This proves 3 at the current prefix. The reasoning is a simultaneous induction, with 1 and 2 at that prefix preceding 3.

For the order-type assertion one can take, in \(M\), antichains deciding the countable ordinal and names witnessing either an isomorphism to that ordinal or a defect or descending sequence. These use only countable lists after bounding the ordinal by \(\zeta\). The transferred names still witness those facts by the arithmetic tests on reals and the fixed countable well-order codes. Equivalently well-order type is absolute from the transitive collapse's generic extension with these witnesses. \end{proof}

\subsection{The diagonal use of stability}\label{st3}

Suppose a fixed small diagram has a common part and three identically described petals, each with its own writer slots. Suppose given countable closed restrictions on the columns, identical at corresponding petal positions. There is a \emph{single} further countable restriction, identical on corresponding petals, and a single \(\zeta<\nu\) giving the above strict bound for all independent generic continuations of the columns.

In the old ground temporarily choose unbounded columns extending the restrictions, making corresponding petal columns literally equal. For example fill the unassigned bits by ones. This defines a ccc diagram with perhaps overlapping areas. Its Borel recipes are well-defined by Section~\ref{st1}. Use Lemma~\ref{stablelemma} with \(M\) containing its bound and the diagram, and freeze the columns through \(M\cap\nu\), keeping the original restrictions as well. The result is still countable and has the required symmetry. The proof of Section~\ref{st2} applies in a countably closed extension with the actual column generics. This gives the bound before any color decisions. At the temporary diagonal we used neither maximality of the original input lists nor absence of unintended subjects. In particular we did not require the equal columns to be mutually generic.

\section{No additional positive instances}\label{triples}
Start over a CH preparation with no new countable sequences over \(L\), where \(B\) is still ccc and the constructible independent family is still independent. Perform the splitting forcing of Paper I for the prescribed set \(S\subseteq\nu\), yielding the functions \(z_v\) on positive-tag vertices \(v\in S\times\mu\). Denote this model by \(N\). Use Paper I's triple-label poset \(Q\) on these vertices, with its actual labels. Over \(N\) take countably closed Cohen columns \(C_I\) followed by
\[
                    Q\times B\quad\text{and the finite-support writers}
\]
of Section~\ref{writer} on distinct private columns. Allow the earlier subject names of any ground template. Then the true instances of the \emph{unchanged} \(E(j,\nu,\mu)\) of Paper I are precisely the tags \(j\in S\).

For $i\in S$ take a presentation of $i$ and the $Q$-generic reals at tag $i$. At cutoff $\delta$ color vertex $v$ by $z_v\res\delta$, using the old $\CH$ list of prefixes. In a monochromatic triple the first split is at least $\delta$. A nonfree triple therefore has value at least $\delta$. A forbidden monochromatic copy would have every edge free, contrary to Section~\ref{keyspec}.

For exclusion we replace the final tree iteration and the bound on triples of~\cite[\S4]{Coding}. The order of the argument matters. First make the names for the reals comparable, then obtain one bound $\zeta$, and only then ask for the colors at $\zeta$. Extra bare columns are harmless throughout.

\subsection{Reducing a family of names before taking the bound}\label{tr1}

Suppose \(p\) forces a negative tag \(j\notin S\) to pass. Decide \(j\) and use names for its presentation, sequence \((y_\xi:\xi<\mu)\) and the colorings, with default values as necessary. Work in \(N\). Take the concrete presentation with closed coordinate \(c_p\) and a finite condition on \(Q,B\) and the writer slots. For each \(\xi<\mu\), choose \(c_\xi\le c_p\) fixing the following countable data in the extension by the closed columns.

\begin{enumerate}[label=\arabic*.]
\item Choose countable concrete maximal deciding antichains in the ccc forcing for \(y_\xi\). Close the writer supports under the supports of antichains for all the subjects encountered, using \(\omega\) rounds. Use \emph{one} system of names for all subject antichains in the closed extension. At a shared slot they then agree whenever the closed conditions are compatible.
\item Include all \(Q\) vertices mentioned in these lists, and retain the whole of \(B\). Restricting \(Q\) to that set is complete by Paper I's zero-padding projection. Starting with this smaller root, the same argument as in Section~\ref{writer3} verifies completeness at all included slots. Indeed the earlier included antichains lie in the smaller prefix and are maximal there, the subject agrees and the payload is computed from it, its own column and \(B\). As before the support-closure argument at limits is simultaneous for all closed restrictions. For a union of finitely many of these selected systems the same proof applies, when the closed conditions hold together. Slots in a shared list keep their whole reduced dependencies.
\item Keep the actual finite entries, bit signs and induced order of the countable list. Include also the positions of the columns touched by \(c_\xi\), whether writer positions or not. These are countable lists from a ground pool. Their selection below a closed condition is justified by countable closure. Large raw names themselves need not be small. For each selected slot the recipe can be taken to be exactly the positive-list test of Section~\ref{st1}. It agrees with the original name whenever its closed condition holds.
\end{enumerate}

Thin to \(\mu\) indices whose countable supports are a delta system, keeping the sorts of \(Q\) vertices and columns distinct, identifying writer slots with their columns. Use CH and the countable delta-system lemma at \(\omega_2\). Enumerate the root and petal positions on a common countable domain. Thin to identical descriptions on these positions, including the types of all slots, orders on them, antichain lists, closed assignments, tags and all \(B\) and guard data. This costs at most \(\nu^\omega=\nu\) types, since \(B\) has size \(\nu\) and \(Q\) entries on numbered supports are finite. We may arrange compatible closed conditions with identical root. At any common writer slot the dependencies used by its antichains are in the root, by compatibility and the fixed subject-antichain names. Hence the union of three lists has the common part first, then the three petals in any fixed order, keeping internal dependencies. More explicitly a recipe which only uses earlier coordinates via its listed conditions needs their subject data as well, already in the closure. This reordering does not change the forcing. There are no cross-petal dependencies after the restriction.

Separate the \(z_v\)'s of distinct \(Q\) positions within each support by a countable height. Thin to a common such height and identical prefixes at the numbered positions. There are at most \(\nu\) choices. Let \(v_\xi(l)\), for \(l\) in a common finite or countable list, be precisely the \(Q\) petal vertices. Their tags \(i_l\) are fixed and the ranges are disjoint.

For a triple of distinct indices call it eligible if at every corresponding \(l\) the three functions split freely for tag \(i_l\), in the sense of Paper I. On the three supports all \(Q\) labels are then fixed by the positions. For different tags the label is fixed. With a single tag and at least two distinct positions the first split occurs before the common separating height, so the fixed prefixes determine the label. With three occurrences of one position the vertices must be petal vertices and freeness gives the default label. This is the argument of Paper I's uniform bound lemma, applied only to the \(Q\) part. It follows that the countable root restriction \(Q_0\) and all recipes on the three petals have a common presentation. The \(B\) part is literally fixed.

\subsection{One bound before color choices}\label{tr2}

If no eligible triple exists the grouping lemma of Paper I applied to the surviving family already gives a contradiction (its fixed universal hypergraph has an edge). Otherwise take the common three-petal presentation. The closed conditions are identical at corresponding positions. Invoke Section~\ref{st3}. Obtain one countable strengthening of those column requirements, identical across corresponding petal positions, and a positive \(\zeta<\nu\). Transfer the common root portion to the root and the one petal portion to each petal, obtaining \(c'_\xi\le c_\xi\) with the same delta system. No fresh column positions are necessary. The conclusion is that for \emph{every eligible triple} of retained indices
\[
  c'_{\xi_0}\cup c'_{\xi_1}\cup c'_{\xi_2}
     \ \Vdash_{C_I}\
  {\bf1}_{\rm tail}\Vdash
       {\rm val}\bigl(B_{\rm tr}(y_{\xi_0},y_{\xi_1},y_{\xi_2})\bigr)<\zeta .
\]
Use increasing order for transporting a triple. The operation is symmetric. Indeed the closed conditions fix exactly the requisite antichains and give the complete restriction of Section~\ref{tr1}. On that restriction the actual diagram is a perturbation of the temporary diagonal with the required common initial segments. The countably closed extension has no new reals and keeps \(B\) ccc. Stability gives the bound, and completeness and absoluteness of the order-type calculation transfer it to the tail.

A bound from just one arbitrary independent triple would not justify this assertion. In particular the possible ordinal values over the closed product do not admit a ccc count just because its tail does. The diagonal argument is what allows the \emph{same} strengthening of every petal before the color is chosen.

\subsection{Realizing a monochromatic copy}\label{tr3}

For each retained \(\xi\), extend \(p\) with \(c'_\xi\) in the closed part and decide the color \(h_\zeta(\xi)\) on a concrete strengthening \((c''_\xi,q_\xi)\). Thin to \(\mu\) indices with the same color, countable closed supports forming a delta system with agreement on the root, identical finite \(B\) condition, and finite \(Q\) and writer supports forming delta systems with all root entries identical and one \(Q\) length. This uses CH again. The closed part is kept separate. The thinning can introduce new shared positions in this \emph{second} system and need not respect the shape of the first, whose estimates already hold on the strengthened cones. All thinning so far is in \(N\).

Apply Paper I's splitting-data grouping lemma in \(N\) to these indices and the original disjoint \(v_\xi\) lists. It gives disjoint countably infinite groups \(Y_b\) indexed by the vertices of \(\mathcal K_j\) such that each choice along an edge gives an eligible triple. Their union \(Y\) is countable. Therefore \(c^*=\bigcup_{\xi\in Y}c''_\xi\) is a single closed condition. This is where the groups must be obtained in the model \emph{before} the ordinary closed columns. Bounds and all color decisions for these indices are now available in their indicated form.

After \(c^*\), let \(q_*\) be the common finite root data of the \(q_\xi\), retaining the full common \(B\) entry and \(Q\) length. It is a concrete condition, even without decisions about its guards. In each group the \(q_\xi\) are predense below \(q_*\). Given a concrete strengthening, pick an index of the group whose finite petals it misses. Pad the petal of \(Q\) with zeros as in Paper I. Adjoin the disjoint writer labels. At shared labels comparisons to \(q_\xi\) are exactly those already required by comparison with \(q_*\), and persist on the stronger prefix. At the other old labels one uses reflexivity. This argument requires no disjointness of the original memories. A tail generic through \(q_*\) thus contains a member from each group.

In the resulting universe the chosen indices are distinct, have the same color, and lie below the original witness condition in the sense that each deciding condition extends \(p\). Every edge has value below \(\zeta\) by Section~\ref{tr2}. The finite triples of ordinals are old even though their selection need not be. This is a monochromatic copy of \(\mathcal K_j\) on the low-value triples. Paper I's universal embedding for the actual presentation \(t\) of \(j\) yields the forbidden copy of \(H_t\). This proves the claimed exclusion.

\subsection{Reinterpreting a previously chosen template}\label{tr4}

We also use this proof when a closed preliminary extension is enlarged, still without new countable ordinal sequences, and the particular classical template has been chosen before that enlargement. In the application the concrete column order, finite data, \(Q\), and \(B\) are unchanged. The extra extension can be commuted with the columns as a ground product. A ground regular open algebra maps completely into the new completion of its ground order for all \emph{old indexed joins} because an old maximal antichain remains maximal on exactly the same conditions. This statement refers to joins indexed in the smaller universe. No completeness claim for new sets of old Boolean values is needed.

Alternatively, after the closed columns take the old ccc presentation, one set of old subject antichains and its recipes. In the larger model the same prefix comparison holds by induction. Each old antichain is still maximal on that unchanged prefix. Writer bits are the same expressions in those names, and their values on concrete conditions are unchanged by the preceding dense-set observation. Finite supports give the same order at limits. The ccc in the larger model follows again from \(Q,B\) and the finite-label iteration, provided \(B\) is still ccc there. Thus the preceding arguments apply also to new names over this actual order.

\section{Keeping exactly the chosen branches}\label{sentence}
We now prepare $W_U$. Denote the bottom trees by $T_i^1$ and the upper trees by $T_i^2$, $i<\kappa$. In a larger auxiliary universe both sides of every bottom pair will have branches. We take a complete subalgebra which keeps just the necessary branches and all the reals.
\subsection{The preparation and a side product}\label{sig1}

Over \(L\) follow Paper I's preparation through the upper trees and both tables. In order, these are the height-\(\mu\) tree forcing and height-\(\mu\) table forcing, then the height-\(\nu\) table forcing. Use Paper I's indicated inputs to the tables. Call the model \(V_0\). Use the height-\(\nu\) tree-approximation forcing \(J\) of Paper I to add the bottom trees. In \(V_0[J_{\rm gen}]\) take the upper selection order \(T\) of Paper I, the countable-support product of the upper trees on the indices encoding the actual predicate bits of the bottom trees. Write
\[
                  V_1=V_0[J_{\rm gen}][T_{\rm gen}].
\]
The selection set depends on the bottom trees only. Force with the countably closed splitting-data order \(A\) of Paper I for the key \(a_*\) of its first table, i.e.
\(S=\{\pi(l,\chi_{a_*}(l)):l<\nu\}\), and write \(N=V_1[A_{\rm gen}]\).
All these steps are as in Paper I. No initial arithmetic collapse is needed. They preserve cardinals and cofinalities, add no countable ordinal sequences, keep \(2^\mu=\kappa\) and CH, and preserve stationary subsets of \(\kappa\) from \(L\) by the chain conditions in Paper I. In particular the original constructible finite Suslin products remain ccc by countable closure. The upper tree pairs have branches exactly on their chosen sides.

In \(N\), for \(D\subseteq\kappa\) equal to all indices or all but one fixed index, let \(R_D\) be the \emph{countable-support} product of the bottom node orders on \(D\). This is a ground order already available immediately after \(J\). The following facts concern the actual \(R_D\), independent of the ordinary template.

\headerline{The side-product calculation}

Over \(V_0\), \(J*R_D\) has a dense countably closed, \(\mu\)-Knaster presentation. A condition has countably many tree approximations, and on every displayed coordinate in \(D\) a distinguished node at the top of its approximation. If desired require the same height on all displayed coordinates. Extend by end-extension, extending the distinguished nodes. For density first decide the countable branch condition by countable closure of \(J\), include its coordinates, raise approximations to display those nodes, and extend them to the new tops. At a decreasing omega sequence take the limit approximations with a final level containing the distinguished paths on coordinates in \(D\). There is room for these paths and countably many others covering all earlier nodes, just as in Paper I's tree lemma. Stabilized heights cause no problem. This is a lower bound. By CH there are \(\nu\) choices for the local data at each coordinate and \(\nu^\omega=\nu\). Thin \(\mu\) conditions to a delta system of supports with identical root data. Two are compatible by union and raising heights. The presentation has size \(\le\kappa\).

Consequently in the extension by this joint order the upper tree products on any countable index sets are still \(\mu\)-cc. The index sets and tuples have not changed, and \(\mu\)-Knaster preserves this chain condition. The upper node orders are still countably closed for the same reason. Thus \(T\) is still the very same countably closed \(\mu\)-cc order, with every opposite upper tree still \(\mu\)-cc after it, by Paper I's branch-selection lemma. We may therefore analyze
\[
                    J*(T\times R_D)
\]
in the order \(J*R_D*T\). After \(J\) the two factors are fixed. In the order doing \(T\) first, its countable closure ensures the product \(R_D\) has exactly its former conditions. Likewise \(A\) can be placed after \(R_D\), since its index set was already fixed in \(V_0\) and all these stages add no countable sequences. Equivalently commute the ground products after \(J\). This proves the following facts in the order \(N\) then \(R_D\).

\begin{itemize}
\item \(R_D\) adds no countable ordinal sequences over \(N\), preserves cardinals and cofinalities and leaves every unselected upper tree \(\mu\)-cc. Indeed in the reordered construction \(A\) is \(\mu\)-Knaster by CH. The \(\mu\)-Knaster property of \(R_D\) itself in \(N\) also follows from CH and the countable support delta-system argument, since each node order has size \(\nu\).
\item The model \(N[R_D]\) is still obtained from a CH model with the same countable ordinal sequences as \(L\) by the splitting-data forcing as its \emph{last step}. Thus Paper I's grouping lemma holds there for lists selected in this larger model.
\item \(B\) is ccc there, as are the finite products required for coding of Section~\ref{writer}, by the reordered countably closed forcings. When \(D=\kappa\setminus\{i\}\), also \(B\times T^1_i\) is ccc. For this, separate the single unmarked approximation coordinate \(J_i\) from the other marked coordinates in \(J*R_D\). This is a product on dense presentations, using separate heights. Over the other coordinates \(B\) is ccc, \(J_i\) adds a Suslin tree by Paper I's sealing proof, and \(J_i*T^1_i\) has the single-coordinate countably closed marked presentation. Thus \(J_i\) forces \(T^1_i\) ccc and its node forcing preserves ccc of \(B\). The product criterion gives ccc of the pair. The subsequent \(T,A\) preserve it by countable closure.
\end{itemize}

The same conclusions about ccc and about upper \(\mu\)-cc hold after an extra independent countably closed Cohen rectangle on at most \(\kappa\) columns. For the upper bound that rectangle is \(\mu\)-Knaster by CH. The rectangle will be taken \emph{after} the model in which the grouping lemma is invoked.

\subsection{The ordinary order over \(N\)}\label{sig2}

In \(N\) apply the array of Section~\ref{scaleup} at \(\lambda=\kappa\), using the direct coding of Section~\ref{writer} and adjoining Paper I's fixed triple-label forcing \(Q\) to the common branch root. Call the resulting forcing \(P\). Concretely it is the ordinary countably closed columns \(C_I\), followed by \(Q\times B\) and the finite-support guard orders. This is a recursion in \(N\), with no side branch generics available. The proof of exactness is Section~\ref{writer3}, so no theorem about the original countable writer over an arbitrary CH universe is required.

Here are the size and preservation checks in this ground. It has \(\kappa^\mu=\kappa\) from \(2^\mu=\kappa\). \(Q\) has size \(\mu\) and is Knaster, still so after the closed rectangle by Paper I's finite-string proof. The fixed common root is retained in every template, so its size is included in every dense list. All closed and finite data have at most \(\kappa\) choices. The inclusion, quotient, localization, active-index enumeration and freshness arguments apply without change. A countable list of root data can be frozen by the closed factor. Consequently \(P\) preserves cardinals and cofinalities, is \(\mu\)-cc, and forces the requested classical pattern at continuum \(\kappa\).

For either choice of \(D\) consider the ground product \(R_D\times P\) over \(N\). First take \(R_D\). As there are no new countable ordinal sequences the columns are unchanged. The concrete ccc order after the columns is still the same iteration with the same comparisons by Section~\ref{tr4}. After the columns the root is ccc, and in the one-omission case its product with the omitted tree is ccc by Section~\ref{sig1} and Knaster of \(Q\). The finite-support guard iteration is Knaster over the root by thinning to identical stems on the finite root and uniting the guards. Thus in the omission case the omitted tree is still ccc, hence branchless, in \(N[R_D][P]\). For both \(D\)'s the ccc tail adds no first cofinal branch to an opposite upper tree by Paper I's preservation lemma at the larger height. The earlier positive upper branches persist.

For the full product, write \(R=R_\kappa\) and \(\mathcal B={\rm RO}(R\times P)\) in \(N\). The product has a dense presentation of size \(\le\kappa\) and is \(\mu\)-cc because \(R_D\) and the closed rectangle are \(\mu\)-Knaster by CH, and the rest is ccc. In the order \(R,C_I,\text{tail}\) it preserves cardinals and cofinalities by Section~\ref{sig1} and the closure and chain conditions. It follows from Section~\ref{triples}, applied in \(N[R]\) with its reordered last splitting step, that the exact positive instances of \(E\) in the full product extension are precisely \(S\). This includes potential witnesses using the side product.

\begin{lemma}\label{samereals}
The side product adds no reals over the $P$-extension.
\end{lemma}
\begin{proof}

First, \(R\times C_I\) adds no countable ordinal sequences, by doing \(R\) first. Over the \(C_I\)-extension the additional ground \(R\) therefore adds no countable ordinal sequences either. The ground ccc tail after \(C_I\) remains ccc after this \(R\), by the preceding calculation. A real in the full extension has a countable antichain name on the tail there. This is a countable list of conditions from the same ground tail and integers, so is already present before \(R\). Its evaluation uses only the tail generic. Equivalently factor the product by the complete \(P\) projection. \end{proof}

\subsection{Retaining only the chosen branches}\label{sig3}

A branch through every bottom tree exists in the full extension, so we now take a subforcing. Work inside \(N\). Let \(\mathcal B_0\) be the complete image of \({\rm RO}(P)\) in \(\mathcal B\). Recursively construct increasing complete subalgebras \(\mathcal B_b\) for \(b\le\kappa\). At a limit take the complete subalgebra generated by the union, i.e. the intersection of complete subalgebras containing it. At the beginning of block \(b\) choose a \(\mathcal B_b\)-name \(X_b\subseteq\mu\), on a schedule specified below, and let \(d_b\) be the Boolean bit for stationarity of \(X_b\) in that prefix. For \(\eta\in\mu+1\) use Paper I's actual selector
\[
            i(b,\eta)=\pi_\mu\bigl(b,\eta,y_{X_b,d_b}(\eta)\bigr),
\]
where the last position is the stationarity bit. Here \(\pi_\mu\) denotes exactly Paper I's offset rank \(\pi_K\), with \(K=\mu\). Each index is one of two fixed indices. Different positions have disjoint pairs. In the full algebra take the name for the \(R\)-generic branch at this selected index by Boolean mixing on the selector. Let \(\mathcal B_{b+1}\) be completely generated over \(\mathcal B_b\) by the Boolean values of all node-membership queries for these mixed names, for all the positions in the block. The name for the selected branch thus belongs to the next submodel. At the end force with \(\mathcal B_\kappa^+\).

We verify the omitted side even for subsequent choices depending on the retained branches. Fix a position and one candidate index \(i\) there. Let \(\mathcal D_i\) be the complete image of the product with just coordinate \(i\) of \(R\) omitted, retaining \(P\). This product factorization holds for countable supports by splitting off one coordinate. Up to the start of the block \(\mathcal B_b\subseteq\mathcal D_i\) by induction since all earlier pairs are disjoint from \(i\). Let \(a\in\mathcal B_b\) be the event that this position selects the \emph{other} side. Then
\[
           \{a\wedge x:x\in\mathcal B_\kappa\}
                         \ \subseteq\ \mathcal D_i .
\]
Indeed the set of \(x\in\mathcal B\) satisfying \(a\wedge x\in\mathcal D_i\) is a complete subalgebra, since \(a\in\mathcal D_i\). On \(a\) the new branch at this position uses the other coordinate only. At every other position the raw branches used are both in \(\mathcal D_i\), and the local mixing decision belongs there on \(a\) by the induction hypothesis. Complete generation at successors and limits therefore preserves the displayed inclusion. If \(a>0\), the final model on this cone embeds as an intermediate model of the one-omission extension there. By Section~\ref{sig2} that extension has no cofinal branch on tree \(i\). This proves exclusion. The argument applies to each side separately, even when neither is decided at the top.

\subsection{Coverage, stationarity and preservation}\label{sig4}

Project a dense set of the full algebra by least upper cover. Thus every prefix has density at most $\kappa$ and is $\mu$-cc. A nice name for a subset of $\mu$ uses at most $\mu$ conditions. Since $\kappa^\mu=\kappa$ in $N$, list representatives of all such names at each prefix in length $\kappa$. Schedule $(\alpha,\xi)\in\kappa^2$ injectively at blocks $b>\alpha$, using the $\xi$th name of $\mathcal B_\alpha$ there. Put the empty set elsewhere.

At the final limit the union itself is complete. For any collection in it take a maximal disjoint family of nonzero refinements in the full algebra, each below a member of the collection. It has size $<\mu$. The corresponding members have the same join as the whole collection by maximality, and lie in a bounded prefix by regularity of $\kappa$. That prefix contains the join. Complements are already in the union. Hence every nice name for a subset of $\mu$ is supported in a bounded prefix, since $\mu<\cf(\kappa)$. This proves coverage even for names first appearing at intermediate limits.

Cardinals and cofinalities are preserved. A collapse or shorter cofinal map in an intermediate extension would persist in the full one. The quotient from a prefix to the end is $\mu$-cc there by the chain condition of the two-step forcing and preservation of $\mu$. Thus the stationarity bits remain correct. Below any condition forcing a club, bound possible next members by antichains of size $<\mu$ to obtain an old club inside it. A disjoint old club persists. By Lemma~\ref{samereals} all the intermediate models over $P$ have the same reals and hence the same projective spectrum. Every stationary subset of $\kappa$ in $L$ survives the preparation and the final $\mu$-cc order.

\subsection{Checking the precise formula}\label{sig5}

The final submodel contains the splitting data and triple-label generics witnessing the positive tests. A false-tag witness to $E$ would survive to the full model. Indeed a search tree for a forbidden copy has an ordinal ranking when well founded, and both models preserve the cardinals. Thus the key is exact. The club readings persist, the positive upper branches belong to $N$, and the opposite upper branches are absent even in the full model. Section~\ref{sig3} settles the bottom branches.

Paper I's decoding lemma now gives precisely $(X_b,d_b)$ at each $b<\kappa$. Section~\ref{sig4} supplies coverage and correct bits. The reals supply the lower bound. By Paper I's graph-to-sentence proposition this model satisfies the plateau and $H(\kappa)\models\sigma_3$. This is $W_U$. We can now choose \emph{any} second-order prescription belonging to it.

\parthead{V}{Changing the second hierarchy}
\section{Changing second-order truth}\label{compsec}
Fix $W=W_U$ from Section~\ref{sentence}. Choose a word $w$ in $W$, with no condition connecting its successive letters. For example, prescribe universal uniformization at level one and neither sign at level two. We will realize even this violation of the projective successor rule without a new element of $H(\omega_3)$.

Use $\R=\omega^\omega$ from now on, by the coding in Section~\ref{fourSec}. Write $\mu=\omega_2$, $\kappa=\omega_3$ and reserve $U$ locally for an intermediate universe. We need the agreement of cardinals with $L$, the surviving stationary sets of Section~\ref{ground} and the plateau of Theorem~\ref{main}. Thus $|\HC|=\kappa$ by countable membership codes and $\kappa^{<\kappa}=\kappa$. The sentence $\sigma_3$ will persist by preservation of its entire structure. We do not use it to define the stationary sets.

\subsection{The comparison needed for the proof}

There is a difficulty in recording choices by new sets of reals. A new set might itself be a witness to an existential statement. A relation could acquire a solution at an input for which we made no choice, or lose the solution we recorded. We need to know how the relations change as we record more choices.

Theorem~\ref{comparison} will let us specify a set \(T_n\) of reals for each level \(n\). Two features make this useful. First, a fixed \(\Sigma^2_n\) formula will read membership in \(T_n\). Second, enlarging \(T_n\) can only add solutions to \(\Sigma^2_n\) relations when the earlier sets are fixed. Later sets have no effect at all on level \(n\). Thus we can record an existential choice by putting a real into \(T_n\) and a universal choice by taking one out.

For this \(w\) let
\[
 \CC=\Fn_{<\kappa}\bigl(\{n:w(n)=\nr\}\times 2\times\R,2\bigr)
\]
consist of partial functions of size \(<\kappa\), ordered by extension. It is trivial if there is no \(\nr\). Write \(g\) for its generic function. The next result separates the construction of the forcings from the choice of a pattern.

\begin{theorem}[Simultaneous comparison]\label{comparison}
In the prepared \(W\) there is a fixed order \(\RR\). In \(U=W[g][r]\), obtained by \(\CC\times\RR\), there are tables
\[
          V_n(T_1,\ldots,T_n\,; A,\vec x)\in\{0,1\}
\]
for \(\Sigma^2_n\) formulas \(A\) on finite real tuples and \(T_i\subseteq\R\). They are defined by one set-theoretic rule in \(U\) using \(r\) and fixed ground data, without \(g\) as a parameter. The rule need not itself be definable over \(\HC\) at any prescribed complexity. They are increasing in \(T_n\) with the earlier entries fixed.

There are fixed lightface \(\Sigma^2_n\) formulas \(\cd_n(x)\) such that for each sequence \((T_n)_{n\ge1}\) in \(U\) a single set forcing \(\QQ\) in \(U\) forces, simultaneously,
\begin{align}
 A(\vec x)&\ \longleftrightarrow\ V_n(T_1,\ldots,T_n\,;A,\vec x)=1,\label{sotruth}\\
 \cd_n(x)&\ \longleftrightarrow\ x\in T_n.\label{read}
\end{align}
The product and the further forcing preserve cardinals and cofinalities and add no ordinal sequences of length \(<\kappa\).
\end{theorem}

We follow the comparison principle of Hoffelner~\cite[Theorem 2.2 and \S9]{Hoff}. In his notation (A1) gives decisions, (A2) reads membership, (A3) preserves \(\Pi^2_n\) truth on shrinking \(T_n\), and (A4) permits arbitrary simultaneous changes above \(n\). With his uniform definability assumption these hypotheses already permit the two directions of the selection in Section~\ref{select} for binary sequences in \(L\), using his code range for the addresses. Indeed (A1) and contraposition of (A3) give the increasing direction. At an \(\nr\) level we need to compare four versions of the data inside \emph{one} universe. We will define the tables there before choosing any final forcing. We do not use Hoffelner's forcing construction as an input.

\section{From the tables to the classification}\label{select}

Assume Theorem~\ref{comparison} and work in \(U\). We will define \(\vec T\) recursively in the positive integers. At any stage take the truth of a \(\Pi^2_n\) formula to be the complement of the table entry for its negation. Use fixed syntactic conventions for negation and for interleaving variables. The tables are consistent with these operations since any prefix can be continued, for instance by empty sets, and realized by \eqref{sotruth}.

\subsection{Choosing an output and recording it}

Fix in \(W\) the constant reals \(b_i(k)=i\) for \(i<2\) and the recursive surjection
\[
               x\longmapsto k(x)\quad\text{from }\R\text{ onto }\omega\times\R .
\]
Read the first integer and the tail. A key \(k=(e,p)\) gives a formula index and a real parameter. At level \(n\) enumerate the \(\Sigma^2_n\) formulas on \(x,y,p\), allowing repetitions, and use their complements for the \(\Pi^2_n\) enumeration. The same key on the two sides thus gives complementary relations. In either enumeration include formulas ignoring \(p\).

Suppose \(w(n)=\sr\) or \(\pr\), and let \(A_k(x,y)\) denote the entry for that side evaluated using the tentative set \(T\) at level \(n\). A request is a triple \(q=(j,k,x)\) with \(j<2\). Its possible answers are
\begin{equation}\label{requests}
 \begin{array}{ll}
 j=0 & y\ \text{such that } A_k(x,y),\\
 j=1 & b_i\ \text{such that } A_k(x,b_{1-i})\quad(i<2).
 \end{array}
\end{equation}
Only the first line is needed for positive uniformization. The second interchanges two outputs for the diagonal below.

Use disjoint recursive injections \(\ell(q,y)\) and \(c(i,x)\) into \(\R\), given by integer tags and interleaving. Fix a well-order of all pairs \((q,y)\) in \(W\). Start with no assignments, and \(T=\varnothing\) for \(\sr\) or \(T=\R\) for \(\pr\). At each step take the least pair with unassigned request and currently possible answer. Assign \(y\) to \(q\) and change only the membership of \(\ell(q,y)\), putting it in for \(\sr\) and taking it out for \(\pr\). At limits take the union of the assignments, hence the union of the tentative sets for \(\sr\) or their intersection for \(\pr\).

Each answered request stays answered correctly. Indeed its truth is increasing along the entire chain by Theorem~\ref{comparison}, including comparison directly with any limit. We never infer continuity. The search must stop before \(\kappa^+\), since distinct steps assign distinct requests and there are only \(\kappa\) requests. An initially empty section could have acquired a member. The stopping test covers all such sections as well. Use the last \(T\) for \(T_n\).

At levels with \(w(n)=\nr\) simply put
\begin{equation}\label{bits}
                  T_n=\{c(i,x):g(n,i,x)=1\}.
\end{equation}
This specifies a single sequence in \(U\). Apply Theorem~\ref{comparison} to it. In the resulting extension put
\begin{equation}\label{graph}
 G_n(q,y)\ \longleftrightarrow\
 \begin{cases}
 \cd_n(\ell(q,y)) &\text{if }w(n)=\sr,\\
 \neg\cd_n(\ell(q,y)) &\text{if }w(n)=\pr .
 \end{cases}
\end{equation}
These are separate formulas, with no reference to \(w\) in either formula. By injectivity and \eqref{read} their extensions are exactly the assignments. By \eqref{sotruth} no later choice has changed the sections to which they apply. The variables in \(q\) are merely arguments of a recursive coding. In particular the definition does not evaluate the formula numbered \(e\).

For the input formula with index \(e\), use \(G_n((0,(e,p),x),y)\). Its only parameter is \(p\), and the same formula works for every \(p\). For a lightface input one can even substitute \(x\) for the ignored parameter \(p\), since the choice is correct at each parameter value. Here and below substitution of a first-order definable, total, single-valued coding into a matrix preserves the class prefix. The value can be bound within the first-order matrix, since it is unique and independent of all class variables.

\begin{lemma}[Two outputs]\label{opposite}
At each positive choice the other side has a lightface total relation with two allowed output constants and no boldface uniformization of that side.
\end{lemma}
\begin{proof}
Use the relation
\[
      y\in\{b_0,b_1\}\ \land\ \neg G_n((1,k(x),x),y).
\]
It has the opposite sign and every section is nonempty. Suppose a graph of that sign uniformizes it. Let \(k\) index the complementary formula on the chosen side, with the graph's parameter. Pick \(x\) with \(k(x)=k\), and let the graph's value there be \(b_i\). Then \(A_k(x,b_i)\) fails and \(A_k(x,b_{1-i})\) holds. Thus the second request in \eqref{requests} has the unique answer \(b_i\), exactly the value the displayed relation excludes.
\end{proof}

\subsection{Changing two bits}

At a level with \(w(n)=\nr\), consider the lightface \(\Sigma^2_n\) pair and its \(\Pi^2_n\) complements
\[
       A_i(x)\ \longleftrightarrow\ \cd_n(c(i,x)),\qquad
       \R\setminus A_i\quad(i<2).
\]
Membership in \(A_0,A_1\) is given by the two bits in \eqref{bits}. Suppose that two boldface formulas reduce the first pair. Their codes and actual real parameters belong to \(W\), since the further forcing adds no reals. By \eqref{sotruth}, in \(U\) the corresponding table entries give a reduction of the two bit sets, for all \(x\). For example the first inclusion in this assertion says that for every \(x\), a positive table entry for the first proposed formula at \(x\) implies \(g(n,0,x)=1\). Disjointness and coverage likewise use only sets in \(U\). By the truth lemma some \((p,u)\in\CC\times\RR\) forces it over \(W\) for those fixed codes and parameters.

Choose \(x\in\R\) so that neither \((n,0,x)\) nor \((n,1,x)\) occurs in \(\dom p\). This is possible since \(\abs{\dom p}<\kappa=\abs{\R}\). The four automorphisms flipping any subset of these two bits fix \((p,u)\). Applied to the generic through it, they give all four assignments and the same root \(r\). Invertibility gives literally the same extension \(U\). Consequently the rule for computing the tables is unchanged. The earlier \(T_j\) are also identical, by induction on \(j<n\). Earlier bit columns agree, and each earlier search uses the same tables, prefix and ground well-order. This last point is why we fixed the priority order before forcing.

\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Bits at \(x\) & Reduction of \(A_0,A_1\) & Reduction of the complements\\
\midrule
\(10\) & side \(0\) required & side \(1\) required\\
\(01\) & side \(1\) required & side \(0\) required\\
\(11\) & both persist upwards & neither allowed\\
\(00\) & neither allowed & both persist downwards\\
\bottomrule
\end{tabular}
\end{center}

For the first pair, the memberships forced by coverage in the two singleton cases both hold at \(11\) by monotonicity in the current set. This contradicts disjointness. If instead there were a boldface \(\Pi^2_n\) reduction of the complements, take a condition forcing its table assertion and a fresh \(x\) in the same way. The reversed singleton answers both persist at \(00\) by antitonicity, again impossible. There is no symmetry requirement on the final \(\QQ\). Even the later entries of the sequence can change.

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{comparison} and the preparation]
For the given \(w\in W\) use the product followed by a name for the order realizing the computed sequence. The maximum principle supplies the name in \(W\). The preceding arguments give the choices and the two-output obstructions. For the latter at \(\nr\), allow \(b_i\) precisely on side \(i\) of the indicated pair. The preservation conclusions give equality of the hereditary structures by Lemma~\ref{fixes} below. By Section~\ref{sentence} this $W$ already satisfies $\sigma_3$ and has the chosen classical spectrum. Both assertions persist, since all projective quantifiers still range over exactly the same reals and $H(\kappa)$ is literally fixed. Proposition~\ref{prep} below verifies the required stationary sets.
\end{proof}

\section{Stationary sets recognizable by a class formula}\label{ground}

We need stationary sets that serve two purposes. To write a bit we will destroy the stationarity of one of a pair and preserve the other. To protect a set from destruction we must be able to end a long descending sequence at a member of it. A construction in $L$ provides both properties, even after the addition of the reals in Part IV.

\begin{proposition}\label{prep}
In \(W\) there are disjoint stationary sets
\[
            S_*,\qquad S_{i,b}\quad(i<\kappa,\ b<2)
\]
of ordinals of cofinality \(\mu\) in \(\kappa\), with \(S_{i,b}\subseteq(i,\kappa)\), and one list \(\pair{a_j:j<\kappa}\) of sequences of ordinals below \(\kappa\) of length \(<\mu\). For a fixed club $D$ in $\kappa$, each $\delta$ in the intersection of one of these sets with $D$ has a strictly increasing cofinal \(s_\delta:\mu\to\delta\) such that
\begin{equation}\label{ladder}
       (\forall\eta<\mu)(\exists j<\delta)\quad
                           s_\delta\restr\eta=a_j .
\end{equation}

The fibers themselves are definable over $L_\kappa$ with the ordinal inputs and $\mu$.
\end{proposition}
\subsection{A sequence definable over the constructible initial segment}\label{fi1}

Work in \(L\). Fix the canonical well-order of the constructible hierarchy with older levels initial and the order at each new level given by least definitions, with a fixed syntactic coding. Its restriction to levels is coherent. Write \(S=\{\delta<\kappa:{\rm cf}(\delta)=\mu\}\). We construct \(F:S\to\kappa\), \(F(\delta)<\delta\), with every fiber stationary, by a localized version of the constructible diamond recursion.

At \(\delta\in S\), take the constructibly least ordered pair \((i,C)\) with \(i<\delta\), \(C\) club in \(\delta\), and
\[
       C\cap\{\epsilon\in S\cap\delta:F(\epsilon)=i\}=\varnothing .
\]
Put \(F(\delta)=i\), or use 0 if no such pair exists. In fact there is a club of order type \(\mu\) with all points of smaller cofinality, by taking a continuous cofinal sequence with successors at the isolated places. Only the recursion and its default matter.

Suppose some fiber is nonstationary. Take the least pair \((i,C)\) witnessing this at \(\kappa\). Work in a sufficiently large \(L_\theta=H(\theta)^L\) for regular \(\theta>\kappa^+\), with all these data. Take \(M\prec L_\theta\) of size \(\mu\), containing the parameters and \(\mu\cup\{\mu\}\), with \(M\cap\kappa=\delta\) an ordinal of cofinality \(\mu\). For detail, any such hull containing all smaller ordinals below \(\mu\) has initial intersection, since for each nonzero \(\alpha\in M\cap\kappa\) a surjection from \(\mu\) onto \(\alpha\) lies in it. Take a continuous increasing chain of \(\mu\) such hulls, raising the intersection strictly at successors, and take its union. Regularity gives the desired cofinality. In particular \(i<\delta\), and \(C\cap\delta\) is unbounded by elementarity, hence \(\delta\in C\).

Condensation identifies the collapse with \(L_\beta\). It sends \(\kappa,S,F,i,C\) to \(\delta,S\cap\delta,F\upharpoonright\delta,i,C\cap\delta\) respectively. Here \(S\) is carried as a set, so no cofinality computation at the collapsed top is being assumed. The image pair is least \emph{there} for the fixed restricted data. Being club and avoiding those fixed entries are absolute. Any earlier pair in the true constructible order is in this initial segment and would also pass the bounded test there. Consequently the same pair is genuinely least for the recursion at \(\delta\). This gives \(F(\delta)=i\), contradicting \(\delta\in C\).

The \emph{definition} of \(F\) works over \(L_\kappa\) with the true \(\mu\). Indeed every relevant function, club at a proper stage, pair, and preceding partial run belongs to \(H(\kappa)^L=L_\kappa\) by condensation, and cofinalities below \(\kappa\) are computed correctly there. One may require existence of a run through the indicated ordinal satisfying the recursion at every earlier member of \(S\). This does not demand \(F\in L_\kappa\). In particular it avoids looking for a uniform Ulam-matrix row by testing stationarity at \(\kappa\) inside \(L_\kappa\).

Use a fixed injective ordinal rank convention, by maximum and then lexicographic order. Use fiber 0 for \(S_*\), and fiber \(\pi(i,b)+1\) for \(S_{i,b}\), \(i<\kappa,\ b<2\). The latter label is \(>i\), so every member is above \(i\). These sets are disjoint and stationary, and their definitions are first order over \(L_\kappa\) with the indicated ordinal inputs. Ordinary condensation has supplied the definable stationary partition.

\subsection{The common ladder list}\label{fi2}

In \(L\) list all increasing sequences of length \(<\mu\) of ordinals below \(\kappa\) as \((a_j:j<\kappa)\), using GCH. For each \(\alpha<\kappa\) all such sequences bounded by \(\alpha\) have first listing indices bounded in \(\kappa\), since \(\mu^{<\mu}=\mu\). Let \(D\) be a club of limit closure points of the bounding function. We keep the original fibers and intersect with $D$ only when choosing the last point of a fusion. For $\delta$ of cofinality $\mu$ in $D$, every proper initial segment of a cofinal increasing ladder in $L$ is bounded below $\delta$, so its first index lies below $\delta$. The ground club and all these stationarities survive to \(W_U\) by the chain condition proved in Section~\ref{sentence}. The list retains this particular property, even though there may be many new short sequences. No list, ladder or club \(D\) will be used in the class formula.

This proves Proposition~\ref{prep}. We always code tuples of a specified arity by their rank in the maximum-then-lexicographic order. In particular a triple rank $\pi(\xi,\eta,\zeta)$ is at least each coordinate. No offset from the graph of Part IV is used in this part.

\section{The root and the orders with fixed guesses}\label{orders}

The first problem is to recognize a set of points by a single existential class quantifier. A related result of Lücke~\cite[Theorem 1.5]{Lucke} makes a given ground subset of \(\kappa^\kappa\) persistently analytic for further $\sigma$-strategically closed forcings preserving regularity of $\kappa$, assuming \(\kappa^{<\kappa}=\kappa\). Here the points can depend on the construction itself. We use a club test and compare extensions by the omissions they preserve. The sequence used for the test must itself be recognizable without parameters, and the orders to be compared will be chosen only after this sequence is available.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={text=ink}]
\node (w) at (0,0) {\(W\)};
\node (m) at (3.55,0) {\(M=W[g]\)};
\node (u) at (7.7,0) {\(U=M[r]\)};
\node (v) at (11.55,0) {\(U[G]\)};
\draw[->,accent] (w) -- node[above] {\(\CC\)} (m);
\draw[->,accent] (m) -- node[above] {\(\RR\)} (u);
\draw[->,accent] (u) -- node[above] {\(\QQ\)} (v);
\foreach \x/\t in {0/{stationary sets},3.55/{two-bit columns},7.7/{guesses and tables},11.55/{full class truth}}
  \node[below,font=\small] at (\x,-.19) {\t};
\draw[accent,thin] (3.55,-.91) -- ++(0,-.12) -| (11.55,-.91);
\node[below,font=\small] at (7.55,-1.03) {one argument for \(\RR*\dot\QQ\) over \(M\)};
\end{tikzpicture}
\end{center}

The first step \(\CC\) has size at most \(\kappa\) and is \(<\kappa\)-closed. It preserves cardinals, cofinalities and the stationary sets of Proposition~\ref{prep} and their intersections with $D$. For the last assertion, below a condition forcing a club, construct a descending sequence of length \(\kappa\) deciding successively larger members, taking lower bounds at proper limits. The suprema at limit stages contain a club. A lower bound at a stage with supremum in the desired set forces a point of intersection. Thus \eqref{ladder} still holds in \(M\), as does \(\kappa^{<\kappa}=\kappa\).

\subsection{How to take a long lower bound}

\begin{lemma}\label{fusion}
Suppose in \(M\) that a dense set of conditions has heights below \(\kappa\), and that such conditions can be strengthened to arbitrarily large heights. Assume a specified lower bound in this set at the supremum of the heights for each descending sequence in it of strictly increasing heights and nonzero limit length \(<\mu\). Assume the same at length \(\mu\) when the supremum lies in a fixed stationary set \(S\) satisfying \eqref{ladder} on its intersection with $D$. Then \(\mu\) dense open sets can be met by a single condition below any start. One can also force a given club name to meet \(S\). The assertions hold on cones with the same hypotheses.
\end{lemma}
\begin{proof}
Fix a start in the dense set and deterministic choices for the following recursion. At stage \(\eta<\mu\) take the preceding condition, using the specified bound at limits. Given one extra ordinal \(\alpha<\kappa\), meet the \(\eta\)-th dense open set, if given, and decide some member \(\beta\) of the club above \(\alpha\) and the current height, if a club is given. Return to the dense set with height above all these bounds.

For each \(a_j\) in the old list run the recursion for its length, using its entries successively for \(\alpha\). Let \(f(j)<\kappa\) strictly bound all heights and decided ordinals in that run, including heights at internal limits. Take \(\delta\in S\cap D\) above the start with \(f[\delta]\subseteq\delta\). Run the recursion on \(s_\delta\). Every step agrees with a step of a run indexed below \(\delta\), by \eqref{ladder} and the fixed choices from the preceding history. Thus all heights are below \(\delta\), and they are cofinal there. So are the chosen club members when present. The last bound meets all the requirements and forces \(\delta\) into the club by closure.
\end{proof}

Only the ordinal calculations need bounds below \(\delta\). The recursion can have an arbitrarily large fixed parameter. Since every length below \(\kappa\) has size at most \(\mu\), the first conclusion gives \(<\kappa\)-distributivity, in particular simultaneous decisions of \(<\kappa\) ordinal names.

\subsection{A root recorded by stationary sets}

A point is a function in \(\pts=\kappa^\kappa\). A guess \(d_\xi\) is blank or a function \(\xi\to\kappa\), with a nonblank allowed only at cofinality \(\omega\). In particular \(d_0\) is blank. Define a binary sequence by
\begin{equation}\label{digit}
 B_d(\pi(\xi,\eta,\zeta))=1
 \quad\longleftrightarrow\quad
 \eta<\xi,\quad d_\xi\ne\blank,\quad d_\xi(\eta)=\zeta .
\end{equation}
A nonblank row is nonempty, so the graph determines \(d\). Bit \(i\) depends only on guesses through \(i\), even though the values of a guess can be arbitrarily large below \(\kappa\).

A condition of the root order \(\RR\) specifies guesses through some \(\gamma<\kappa\) and a closed set \(c\subseteq\gamma+1\) of maximum \(\gamma\). Require
\begin{equation}\label{root}
       \delta\in c\cap S_{i,b}\quad\Longrightarrow\quad B_d(i)\ne b .
\end{equation}
This is determined since \(i<\delta\). Strengthening extends the guesses and end-extends \(c\). We may adjoin a greatest condition. The order has size \(\kappa\). It is literally the same in \(W\) and \(M\), since the data are coded by \(<\kappa\) ordinals, the cofinalities agree and the stationary sets used as parameters are fixed. Consequently \(\CC*\check{\RR}\) has the product presentation used in Section~\ref{select}, by deciding a name for a ground condition.

Use conditions whose last guess is blank, with height \(\gamma\). One can jump to a larger successor, using blanks and appending only the new endpoint to \(c\). At a limit take unions, append the supremum to \(c\), and use a blank there. At length \(<\mu\) the supremum has cofinality \(<\mu\). At length \(\mu\) use \(S_*\) in Lemma~\ref{fusion}. This proves \(<\kappa\)-distributivity and hence, by size, preservation of cardinals and cofinalities. In \(U=M[r]\) write \(d\) for the union of the guesses. End-extension and unbounded heights give a club avoiding every \(S_{i,B_d(i)}\). On a cone fixing \(B_d(i)\ne b\), start above \(i\) and apply Lemma~\ref{fusion} with \(S_{i,b}\). The new endpoint satisfies \eqref{root} by disjointness. Thus
\begin{equation}\label{survives}
        S_{i,b}\text{ is nonstationary in }\kappa
                       \quad\longleftrightarrow\quad B_d(i)=b .
\end{equation}
We will prove \eqref{survives} again after the last forcing.

\subsection{Templates and complete restrictions}

Work in \(U\), where \(\kappa^{<\kappa}=\kappa\). Put \(\lambda=2^\kappa\) and \(\Theta=\lambda^+\). A \emph{template} \(X\) has a set \(I_X\subseteq\Theta\) of at most \(\lambda\) slots and a transitive well-founded strict dependency relation. The memory \(M_s\) of \(s\) consists of all its predecessors. A part is closed if it contains the memories of all its slots. Slot \(s\) carries a name \(\dot w_s\) for a point in the order on \(M_s\).

Define the order \(\QQ_X\) by recursion on dependency rank. A condition \(q\) has support \(J_q\subseteq I_X\) of size \(<\kappa\) and at each \(s\in J_q\) a nonempty closed bounded set \(c_s^q\subset\kappa\). The empty support is the top element. For \(s\in J_q\) require that \(q\restr M_s\) be legal. For every \(\xi\in c_s^q\) with \(d_\xi\ne\blank\), require a witnessed disagreement
\begin{equation}\label{mem}
       \exists\eta<\xi\ \exists\zeta<\kappa\quad
       \bigl(\zeta\ne d_\xi(\eta)\ \land\
       q\restr M_s\forces_{\QQ_{M_s}} \dot w_s(\eta)=\zeta\bigr).
\end{equation}
A blank differs from every string. The witnesses need not be stored in the condition. Strengthening enlarges the support and end-extends each old set. Supports themselves need not be closed. For a closed part retain exactly its old memories and names. Throughout, inclusion of templates means this kind of inclusion.

\begin{lemma}[Replacement and intersection]\label{rectangle}
Restriction to a closed part \(A\) is an exact projection. If \(A,B\) are closed and \(D=A\cap B\), then over the \(D\)-generic the quotient for \(A\cup B\) is forcing equivalent to the product of the two quotients. If two point names from \(A,B\) are forced equal on a condition in the full order, then locally on that condition their value comes from \(D\). When \(D=\varnothing\) it locally belongs to \(U\).
\end{lemma}
\begin{proof}
Given \(v\le q\restr A\), replace the part on \(A\) by \(v\), keeping the rest. By rank induction each unchanged slot now has a stronger restriction to its memory, and each changed or new slot is justified inside \(A\). Thus the replacement is legal and restricts to \(v\). Conditions on \(A\) are also full conditions, so the inclusion is complete. In particular, if a condition forces a specified value of a digit of an \(A\)-name, its restriction already forces it. An opposing decision could be lifted by replacement.

In the \(D\)-extension represent the quotients by conditions whose restrictions to \(D\) belong to the generic filter. Given a pair of such conditions, strengthen their restrictions to a single common member of the filter and replace on both sides. The agreeing pair unites to a condition since each memory is entirely on its own side. Conversely restrictions recover the agreeing pair and reflect order. This gives the dense product presentation, including the case of a trivial intersection.

First project a forced equality to \(A\cup B\), since inequality of points there would be witnessed by a digit and lift to the full order. In the \(D\)-extension take a rectangle forcing equality. At each digit neither factor can leave two possible values, since a decision on the other side is compatible with both alternatives. These unique values form a point in the \(D\)-extension. By the forcing theorem this gives a \(D\)-name for the common point locally. Indeed any refinement still forces equality, so one can do this densely below the original condition, lifting back from the union by replacement. The same proof works for subsets of any fixed ground domain.
\end{proof}

\begin{lemma}[Bounds and unions]\label{bounds}
Each \(\QQ_X\) is \(\kappa^+\)-Knaster and has size at most \(\lambda\). At most \(\lambda\) nice names suffice for points and subsets of \(\HC^U\). Increasing unions of templates are templates whenever the size bound holds. At a union indexed by an ordinal of cofinality \(>\kappa\), every condition and each such name up to forced equality occurs in a bounded member.
\end{lemma}
\begin{proof}
Given \(\kappa^+\) conditions, relabel the union of their supports in \(\kappa^+\). At indices \(\alpha\) of cofinality \(\kappa\) the part of support \(\alpha\) below \(\alpha\) is bounded there. Press down a strict bound, then thin to \(\kappa^+\) indices with identical support and entries below that bound, using \(\kappa^{<\kappa}=\kappa\). Recursively choose indices each above all preceding supports. Pairwise intersections now have identical data. Unions are legal by rank induction in \eqref{mem}. The size bound follows from \(\lambda^{<\kappa}=\lambda\). Deciding each digit on a maximal antichain uses altogether at most \(\kappa\) conditions per name, so \(\lambda^\kappa=\lambda\) suffices. Here \(\abs{\HC^U}=\kappa\), by coding hereditarily countable sets by reals.

A slot in a union has all its predecessors in any member containing it. This gives well-foundedness and unchanged memories. At the indicated cofinality the supports of all conditions in one nice name are together bounded in the chain. The deciding antichains remain maximal in a member containing them by completeness. The same argument captures finitely many names and a condition together.
\end{proof}

One may append a slot with the entire old template as memory and any old point name as target. The generic union of the sets at that slot is club by end-extension, since one can always append a higher successor. Its characteristic function is a point new over the old forcing. Indeed above the current maximum take two successive successor ordinals and append either both or only the second. The old restrictions agree. Strengthen that restriction to decide the value at the first ordinal for a proposed old name and lift on the disagreeing side. This works for a constant target as well.

\section{Preservation and exactness for arbitrary names}\label{exact}
The guesses must miss each target on a club, yet correctly predict \emph{every other point} stationarily often. These include points added by the very forcing that supplies the clubs. At a long limit we use a blank guess to preserve stationarity. At a countable limit we will deliberately enter a nonblank guess, after arranging a disagreement with every active target.

We return to \(M\). Fix any \(\RR\)-name \(\dot X\) for a template as above, working below a root condition if necessary. Neither its set of slots nor its dependency relation nor any target name need be chosen in advance of \(r\).

\begin{lemma}[Synchronization]\label{sync}
The order \(\RR*\QQ_{\dot X}\) is \(<\kappa\)-distributive and \(\kappa^+\)-cc. It preserves cardinals and cofinalities and forces \eqref{survives}.
\end{lemma}
\begin{proof}
Use pairs \((p,q)\) where \(q\) is a literal map of supports and closed bounded sets belonging to \(M\), and \(p\) forces it to be a condition. They are dense. The data of \(q\) use \(<\kappa\) ordinals, so after deciding a length, distributivity of \(\RR\) decides a code for all of them on a refinement. Now extend the root to a successor height \(\gamma\) above all the maxima with blank last guess and append \(\gamma\) to every active set. In each root extension through this refinement, induction on the interpreted memories proves legality. Older tests hold on stronger restrictions and the last guess cannot match. Call pairs with blank last guess and all active maxima equal to the root height synchronized. The same operation gives arbitrarily large synchronized heights.

Consider a descending sequence of synchronized pairs with strictly increasing heights and supremum \(\delta\), at a limit of length at most \(\mu\). When the root union with blank at \(\delta\) and endpoint \(\delta\) is legal, use that bound. Unite the supports and the sets at each active slot and append \(\delta\) to each of these sets. The support is small by regularity. After its first appearance a slot stays active, with maxima cofinal in \(\delta\), so the resulting sets are closed and end-extend all earlier entries.

To check what the root bound forces, fix any root generic containing it. All earlier maps are now conditions of the \emph{same} interpreted order. Induct on its dependency relation. At a slot \(s\) the restriction of the proposed map to \(M_s\) is already a legal strengthening of the earlier restrictions. Thus all the old digit decisions witnessing \eqref{mem} persist. The new instance at \(\delta\) follows from the blank. This proves that the bound is a condition in the two-step order. No decision of the full memory relation was used.

Lemma~\ref{fusion} with \(S_*\) gives distributivity. On each cone deciding \(B_d(i)\ne b\), synchronize above \(i\) and use \(S_{i,b}\) instead. As for the root, the extra endpoint is legal and this proves survival. The root club still avoids the chosen sets. For the chain condition use \(\abs{\RR}=\kappa\) and Lemma~\ref{bounds}. Explicitly, from \(\kappa^+\) synchronized pairs thin to one root condition. If they formed an antichain this condition would force an antichain of that size in the interpreted order, since a forced common extension on any refinement would give compatibility. Distributivity and the chain condition give the preservation assertions.
\end{proof}

\begin{lemma}\label{fixes}
In \(U\) each template order preserves cardinals, cofinalities and \(2^\kappa\), and adds no sequences of ordinals of length \(<\kappa\). Throughout the construction from \(W\) onwards \(H(\kappa)\) is unchanged.
\end{lemma}
\begin{proof}
Every template in \(U\) has a root name. Any new short sequence over \(U\) would be new over \(M\), contrary to Lemma~\ref{sync}. Preservation of cardinals and cofinalities follows in the same way since the root preserves them. For \(2^\kappa\) use the nice-name count of Lemma~\ref{bounds} for subsets of \(\kappa\).

For literal equality, at any of the steps an element of hereditary size \(<\kappa\) in the extension has a pointed membership code on an ordinal \(<\kappa\) obtained by enumerating the transitive closure of its singleton. This relation and the distinguished index are old. The well-founded extensional relation has the same collapse in the ground, hence gives the same element. Conversely an old size witness remains a witness. In particular the reals, \(\HC\), and all projective truths on real arguments are fixed. For a set of $\kappa$ reals this proof breaks at the first step. Its membership code would have length at least $\kappa$.
\end{proof}

\subsection{A nonblank last guess}

Write \(\pts\) in each universe for all its points. In the final extension define
\begin{equation}\label{D1}
 D_1(a)\quad\longleftrightarrow\quad
    \exists C\subseteq\kappa\ \bigl(C\text{ club }\land
                   (\forall \xi\in C)\ d_\xi\ne a\restr\xi\bigr).
\end{equation}

\begin{proposition}[Exactness]\label{exactness}
In \(U\), for every template \(X\),
\[
 \QQ_X\forces\quad
   (\forall a\in\pts)\quad
      D_1(a)\ \longleftrightarrow\ (\exists s\in I_X)\ a=\dot w_s .
\]
\end{proposition}
\begin{proof}
Each slot club gives the reverse implication by \eqref{mem}, using that restrictions of the generic are generic. For the other direction return to \(M\) with the arbitrary root name. Suppose a two-step condition forces that \(\dot a\) differs from every target and that \(\dot C\) is a club as in \eqref{D1} for \(\dot a\). Construct descending synchronized pairs \((p_j,q_j)\), \(j<\omega\), below it with strictly increasing heights \(\gamma_j\).

In passing from \(j\) to \(j+1\) decide \(\dot a\restr(\gamma_j+1)\) and some \(\beta_j>\gamma_j\) in \(\dot C\). For every \(s\in J_{q_j}\) also decide a coordinate \(\eta_s\) of disagreement and the two different ordinal values
\[
                         \dot a(\eta_s),\qquad \dot w_s(\eta_s).
\]
Use the coordinate at the first such decision for each slot. The slot is forced present, and the target name is interpreted via its actual memory. Formally, below the root condition the expression for that slot is a name for a name on the interpreted order, lifted by the memory inclusion. The two-step forcing theorem makes each requested digit an ordinal name on the iteration. Lemma~\ref{sync} permits these \(<\kappa\) decisions together. Resynchronize above all these coordinates and \(\beta_j\).

Put \(\delta=\sup_j\gamma_j\). In the root union give \(\delta\) the \emph{nonblank} guess \(v\) obtained by uniting the decided prefixes. Add \(\delta\) to the root club. This is legal because \(\cf(\delta)=\omega\), whereas the sets in \eqref{root} concentrate on cofinality \(\mu\). Use the support union and append \(\delta\) to every active closed set as before.

Fix a root extension through the proposed root bound. For each slot \(s\) in the union there was a stage \(j\) at which it was active. The relevant \(q_{j+1}\) forces the decided value of \(\dot w_s(\eta_s)\) by the two-step forcing theorem. By Lemma~\ref{rectangle} its restriction to the actual \(M_s\) already forces that value. Inducting on dependency rank, the new restriction to \(M_s\) is legal and extends that restriction. Thus it forces
\[
                  \dot w_s(\eta_s)\ne v(\eta_s),\qquad \eta_s<\delta .
\]
The value on the right is fixed by the later prefix decisions. In particular the decision on the left gives the specific ordinal witness required in \eqref{mem}. The memory need never decide anything about \(\dot a\). This verifies the only new instance of \eqref{mem} at \(s\). Slots first used during a decision step are covered on the next step. Hence the proposed pair is legal and forces both \(\delta\in\dot C\), by the cofinal \(\beta_j\), and \(d_\delta=\dot a\restr\delta\). This contradiction proves the assertion for every root name.
\end{proof}

For the empty template, every point in \(U\) is stationarily guessed. Adding a single slot for such a point makes its guessing set nonstationary. Consequently one cannot justify this proof by assuming a \(<\kappa\)-closed dense set in the quotient with the guesses fixed. Such a dense set would preserve the stationary set by the argument for \(\CC\).

\section{Reading the guesses over the hereditarily countable sets}\label{syntax}

We give the formulas used in \eqref{read}. The mathematical notation in this section refers to the universe after any template forcing. In particular \(\pts\) includes all final points. Put
\[
 \aux=\{z\in\pts:z(0)=1\},\qquad
 \lo(z)(\alpha)=z(\pi(1,0,\alpha)).
\]
Write \(h(x)\) for the point with value \(2\) at \(0\), value \(x(k)\) at \(k+1\) for \(k<\omega\), and zero elsewhere. Call these the real addresses, and call members of \(\aux\) auxiliary addresses. The zero point is a dummy. For \(a,t\in\pts\) there is a point \(e(a,t)\in\aux\) with
\[
       e(a,t)(\pi(1,0,\alpha))=a(\alpha),\qquad
       e(a,t)(\pi(1,1,\alpha))=t(\alpha)
\]
and all unused coordinates other than \(0\) zero. Both components are recoverable. We allow all auxiliary addresses, including those outside the range of \(e\).

Starting with \eqref{D1}, set
\begin{equation}\label{higher}
 \begin{split}
 D_{n+1}(a)&\ \longleftrightarrow\
    (\exists z\in\aux)\bigl(\lo(z)=a\ \land\ \neg D_n(z)\bigr),\\
 \cd_n(x)&\ \longleftrightarrow\ D_n(h(x)).
 \end{split}
\end{equation}
Forcing will control this recursion by deciding which auxiliary addresses to leave unmarked. The role of the preparation is to remove \emph{all} parameters from the right side of the second line.

\subsection{Recognizing the ordinal positions}

A class predicate on \(\HC\) can carry finitely many relations of fixed finite arities on \(\HC\), using tagged tuples, which themselves belong to \(\HC\). All such relations are available in the full semantics. We describe first-order checks on these predicates. A distinguished node or a finite list of nodes can equally well be indicated by singleton predicates.

\begin{lemma}[Presenting the fibers]\label{view}
One existential class block presents the ordinals below $\kappa$, the natural number positions, the tuple ranks and all the predicates $S_{i,b}$ of Proposition~\ref{prep}, correctly up to the unique identification of ordinals.
\end{lemma}
\begin{proof}
First present a well-order on the nodes \(\HC\). Linearity is first order. Require a least element of every nonempty set of nodes belonging to \(\HC\). An externally ill-founded order has a descending omega sequence with such a range. Give nodes \(a_0<a_1<a_2\) with \(a_0\) the first infinite ordinal. Require simultaneously, using graphs indexed by the endpoint, injections from each proper initial segment below \(a_i\) (length \(\xi<a_i\)) into the segment of length \(a_{i-1}\), for \(i=1,2\). Also give injections from each proper initial segment of the whole order into the segment of length \(a_2\). The first requirements imply \(a_i\le\omega_i\). Thus the order type is at most \(\kappa\), and its cardinality gives equality. The last injections imply \(|a_2|\ge\aleph_2\), so \(a_2=\mu\), and then \(a_1=\omega_1\). Supply the identification with the actual naturals below \(a_0\). Supply the finite tuple ranks with order isomorphisms from their ordered predecessor sets. All these relations have size \(\le\kappa\), and the graph and order checks are first order.

On a second copy of the nodes present a membership relation \(E\), extensional and well-founded by the same countable-range test for minimal elements. Present unary level domains indexed by the ordinal order. Require that their union is all nodes, level zero is empty, limits are unions and successor levels are exactly the definable subsets of the preceding level. Explicitly, for each level include a satisfaction predicate indexed by a formula number and a finite assignment of nodes, with the atomic membership, equality, Boolean and quantifier clauses relativized to that level. Require every successor node to have all its \(E\)-members in the preceding level and to realize one such definition with finite parameters. Conversely require a node realizing each such definition with exactly those members. These are first-order checks because finite assignments are objects of \(\HC\), syntax is on the true naturals and the levels are predicates. The recursive truth clauses uniquely determine satisfaction by external induction on finite formulas. After collapse, induction on ordinals identifies each level with the true \(L_\alpha\). Hence this copy is exactly \(L_\kappa\). Supply the isomorphism from the first order of nodes to the ordinal elements of the copy, using the ordinary bounded ordinal test there. Existence follows by taking a copy of \(L_\kappa\), of size \(\kappa\). Its coherent canonical order is definable there, or can be checked alongside the levels by the same least-definition convention.

Evaluate the fixed first-order definition of Section~\ref{fi1} in this copy. This gives the intended predicates for every \(S_{i,b}\) in every accepted presentation. In outer universes the constructible hierarchy agrees by induction on levels. No new well-order of the reals has been defined by this argument. Individual witnessing presentations can differ, and the ordinal data agree after their unique identifications.
\end{proof}
\subsection{The first block and all later blocks}

\begin{proposition}\label{complexity}
For each \(n\ge1\), \(\cd_n\) in \eqref{higher} has a lightface \(\Sigma^2_n\) definition independent of the word and the choice of template.
\end{proposition}
\begin{proof}
Use the presentation just proved. Supply a predicate \(B\) on the ordinal nodes and a binary predicate giving, for each \(i\), a club avoiding \(S_{i,\chi_B(i)}\). Unboundedness and inclusion of every nonzero limit point are first order in this order. By \eqref{survives} exactly one bit at each index admits this certificate, and choice supplies all the clubs at once. Therefore \(B=\{i:B_d(i)=1\}\). For a point represented by the graph of a total function, the match test is now just
\begin{equation}\label{match}
      d_\xi=a\restr\xi\quad\longleftrightarrow\quad
        \xi\ne0\ \land\ (\forall\eta<\xi)\ \pi(\xi,\eta,a(\eta))\in B .
\end{equation}
The condition at zero is necessary because the empty row is forbidden.

For \(n=1\) supply the club in \eqref{D1} together with this entire presentation in the first existential block. The digits of \(h(x)\) use the actual natural numbers and the supplied identification of the natural numbers. Thus all remaining quantifiers are first order. For higher \(n\), first hold the presentation fixed. Inductively \eqref{higher} adds one existential point quantifier before the dual prefix for the previous test. A point quantifier is a class quantifier for a binary graph on the ordinal nodes. Require a total single-valued graph as a conjunct in the existential case and as antecedent in the universal case. Every point has such a graph. The tag, projection and equality tests are first order. The same convention handles a negated club test at the last block.

Put the presentation, \(B\) and its clubs into the leading existential block of this expanded formula. Its first-order validity test can be conjoined through all remaining blocks, whose domains are nonempty. Existence and correctness in Lemma~\ref{view} and \eqref{survives} show that the choice of presentation has no effect. Thus there are exactly \(n\) alternating class blocks in this definition. This is a construction of one finite formula at a time.
\end{proof}

\section{Omissions and extensions}\label{extension}

Work in $U$ until the end of Section~\ref{soassembly}. At level two a single missing target $e(h(x),t)$ makes $D_2(h(x))$ true. At level three the direction reverses. To witness $D_3(h(x))$ we need an auxiliary $z$ with $\lo(z)=h(x)$ for which \emph{every} auxiliary point projecting to $z$ is a target. Some of those points may first appear very late.

The solution is to fill the list everywhere except at specified omissions. Each omission forbids a mark at the current level and supplies a witness one level up. There is a further constraint. To get a definite answer on real arguments, we will combine independent constructions over $U$. A point of $U$ can occur on both sides. We therefore require every omitted auxiliary point to be \emph{new over $U$}. Its left projection may be as old as we please.

\subsection{Marks, names and levels}

At a template \(X\), use the following sets in its generic extension. We suppress the generic in the notation. Let \(M_1^X\) be the set of all target values, and recursively let
\begin{equation}\label{gap}
    F_m^X=\aux\setminus M_m^X,\qquad
    M_{m+1}^X=\{\lo(z):z\in F_m^X\}.
\end{equation}
Thus \(M_m^X\) is the set of points marked at \(m\). By Proposition~\ref{exactness} and induction using \eqref{higher}, at \emph{every} template and for all points in its extension
\begin{equation}\label{ident}
                        D_m(a)\ \longleftrightarrow\ a\in M_m^X .
\end{equation}
We keep track of the occurrences giving the marks. At level one an occurrence is a slot with its target, ignoring slots whose value is the dummy. At \(m+1\) an occurrence is the entire label \(z\in F_m^X\), with subject \(\lo(z)\). In particular the subject can occur many times. Ignoring the dummy at level one does not affect any real or auxiliary address, the only arguments of \(M_1\) used subsequently.

Write \(\BB_X\) for the Boolean completion of \(\QQ_X\). Assertions about these sets are Boolean assertions in \(U\). When \(X\subseteq Y\) is a closed inclusion, carry an \(X\)-name to \(Y\) by the complete embedding. A carried set such as \(F_m^X\) denotes the \emph{same set of points} as in the \(X\)-extension. Recomputing the right side of \eqref{gap} at \(Y\) gives \(F_m^Y\), a generally different name. Inclusions between named sets without further qualification are forced with value one at the larger template. On a Boolean region we require them only there.

All searches below are set searches. Use all templates with slots in \(\Theta\), taking memory names in the form of deciding antichains per digit. The possible underlying conditions are small maps from subsets of \(\Theta\) to bounded sets of ordinals. Therefore even before choosing a template the data for such names range over a set. Every point name has a representative of this form. The same applies to class names on the fixed \(\HC\), using a digit for each element. A name for a set of points can be given by assigning to each nice point name the Boolean coefficient of its membership. The resulting name has the right interpretation by extensionality. We need no bound of \(\lambda\) on the number of sets of points. Consistent renaming of slots transports these data and all the orders. A renaming of at most \(\lambda\) slots extends to a permutation of \(\Theta\). We may always place copies disjointly outside an indicated common part.

Fix for now a prefix \(T_1,\ldots,T_{m-1}\). A template is of \emph{level \(m\)}, written \(X\in\grd_m\), if, with value one, for each \(j<m\)
\begin{equation}\label{valid}
   \{x:h(x)\in M_j^X\}=T_j,\qquad F_j^X\cap\pts^U=\varnothing .
\end{equation}
An arrow \(X\to_m Y\) is a closed inclusion between such templates with
\[
                    F_j^X\subseteq F_j^Y\qquad(j<m).
\]
At level one there are no extra requirements. Arrows compose and project to all lower levels by forgetting requirements. Along a level \(m\) arrow the current occurrences persist, by retention of the targets or by the last inclusion. Earlier marks persist for the same reason. Thus for \(j<m\) the status of each old auxiliary address is fixed in both directions. An arrow is \emph{neutral at \(m\)} if it adds no current occurrences.

\subsection{The extension lemma}

Use three kinds of diagrams, of size at most \(\lambda\).
\begin{enumerate}
\item A nonempty well-ordered chain of arrows.
\item Two templates extending a common template by arrows, with intersection exactly that template.
\item Two templates with disjoint slot sets.
\end{enumerate}
In (iii) there need be no common object of level \(m\). The literal union in each case is a template before any level requirements are imposed. A \emph{plain completion} at level \(m\) contains this union as a closed part, receives arrows at \(m\) from the diagram and has precisely the union of the carried current occurrences. It may add lower-level occurrences.

\Needspace{8\baselineskip}
\begin{lemma}[Extensions with prescribed occurrences]\label{tools}
For every prefix and level \(m\) the following hold.
\begin{enumerate}
\item There is a start with no current occurrences. Every object has a neutral extension whose forcing adds a point over the source generic extension. For any name for an address in $h[\R]\cup\aux$ and any source Boolean region, an arrow can add just one occurrence with this subject on that region and none outside it.
\item Every indicated diagram has a plain completion. On a chain indexed by an ordinal of cofinality \(>\kappa\) the literal union suffices.
\item When passing from \(m\) to \(m+1\), the completion can be taken to extend by a level \(m\) arrow \emph{any given} plain level \(m\) completion of the projected diagram. Likewise a start with no level \(m+1\) occurrences can be obtained by a level \(m\) arrow from any start with no level \(m\) occurrences.
\end{enumerate}
\end{lemma}

\begin{proof}
At level one take the empty template and literal unions. A new last slot targeting the dummy supplies a fresh point by Section~\ref{orders}. For a conditional occurrence use the given target on the region and the dummy elsewhere, by mixing over the old template. This proves the initial assertions.

Suppose (i) and (ii) hold at \(m\). Fix \(T=T_m\). Call \(X\in\grd_m\) admissible if
\[
                       h(x)\in M_m^X\ \Longrightarrow\ x\in T
\]
with value one for every real \(x\). This imposes no condition on auxiliary marks.

\headerline{Completing the prescribed omissions}
Suppose \(X\) is admissible and \(F\) is a name there with
\begin{equation}\label{ban}
        F\subseteq\aux,\qquad F\cap M_m^X=\varnothing,\qquad
        F\cap\pts^U=\varnothing .
\end{equation}
There is an arrow \(X\to_m Y\) with
\begin{equation}\label{soclose}
             \{x:h(x)\in M_m^Y\}=T,\qquad F_m^Y=F .
\end{equation}
In particular \(Y\in\grd_{m+1}\).

Build a chain for \(\lambda\) steps, maintaining admissibility and omission of \(F\). At proper limits take a plain completion. This preserves both requirements because each current occurrence comes from some earlier member. At each stage list all nice point names there, using \(\lambda\) indices by Lemma~\ref{bounds}. Assign every pair of stage and index a distinct strictly later visit below \(\lambda\), in advance. In a recursion of length the initial ordinal \(\lambda\) fewer than \(\lambda\) places have been occupied at each step, which suffices even at singular \(\lambda\).

At a visit to a name \(a\) use (i) on the Boolean region where
\[
      a\notin M_m\quad\text{and}\quad
          \bigl(a\in h[T]\ \lor\ a\in\aux\setminus F\bigr).
\]
Use a fixed real address off that region to make a total subject name. Only the indicated occurrence is added. Membership of an old point in these designated ranges is absolute because the reals are unchanged, the tag is fixed and \(F\) is carried as a set. Once the mark is present, it persists. At the end use the literal union, since \(\cf(2^\kappa)>\kappa\) by König's theorem. Every final point has a bounded name there by Lemma~\ref{bounds}, so on every region where a mark is required it was supplied by the time of that name's visit. This proves \eqref{soclose}, including all auxiliary points of the final extension.

\headerline{Actions at the next level}
Closing an empty-occurrence start with \(F=\varnothing\) gives the required new start. From \(X\in\grd_{m+1}\) first take a neutral level \(m\) arrow to obtain a fresh point \(t\). The lower marks on the relevant ranges have not changed. In particular \(F_m^X\) still satisfies \eqref{ban}. To give an occurrence with subject \(a\) on a specified region, enlarge this set there by the single point \(e(a,t)\). This point is new over the source by recovery of \(t\). It cannot have a lower mark, since every relevant lower occurrence was carried from the source. Close as in \eqref{soclose}. The resulting level \(m+1\) arrow adds exactly the desired label. Keeping only \(F_m^X\) instead gives neutral freshness. The fresh point remains distinct from every old one by completeness. More generally any neutral lower operation may be followed by closure with just the old omissions to obtain an upper-neutral arrow.

\headerline{Amalgamation}
Take the supplied plain level \(m\) completion \(Y\). It is admissible because all its current occurrences come from the diagram. Put \(F=\bigcup_i F_m^{X_i}\) in its extension, with \(X_i\) the original level \(m+1\) objects. Every such omission is new over \(U\). We must check that none has a level \(m\) mark in \(Y\).

If there were a conflict on a positive condition, refine to a particular omitted point on one member and an occurrence on another with that same subject. This localization is valid for the union of carried sets and occurrences, by the forcing theorem. On comparable members either the earlier omission or the earlier mark persists to the later member, a contradiction. On two members meeting in the specified common object \(D\), apply Lemma~\ref{rectangle} inside \(Y\). Locally the common address comes from \(D\), and it is auxiliary there by its tag. Decide its status in \(D\) on a further refinement, lifting this decision by replacement. Whichever status holds binds both members, since the two arrows out of \(D\) preserve old omissions and marks. For disjoint members the same lemma puts the address locally in \(U\), contradicting \eqref{ban}. This is the use of freshness over \(U\) itself.

Thus \eqref{ban} holds at \(Y\). Close it with exactly \(F\). The resulting object receives all required upper arrows and has precisely the union of their labels. It extends the supplied \(Y\) by a lower arrow. On a chain of cofinality \(>\kappa\) start with the literal lower union. Each auxiliary point has a bounded name, and its mark or omission there persists to the union by the union of lower occurrences and the absence of conflict just proved. The real decisions hold as well, since every member has the prescribed real marks. Consequently this union already satisfies \eqref{soclose}. This proves (ii) and (iii) and completes the induction.
\end{proof}

\section{Which statements can be made true}\label{certs}

At an intermediate template, a statement \(\neg\exists Z\,B(Z)\) might hold simply because the right class has not arrived yet. We replace this negative assertion by the absence of a possible certified witness in a specified family of extensions. The latter test will persist, and the construction in Section~\ref{soassembly} will make it exact.

\subsection{Boolean localization}

For a closed inclusion \(X\subseteq Y\) let \(i_{XY}:\BB_X\to\BB_Y\) be the complete embedding. Use \(\rho_{YX}\) for the least cover, given by
\[
       \rho_{YX}(b)=\bigwedge\{a\in\BB_X:b\le i_{XY}(a)\}.
\]
It preserves arbitrary joins by adjunction, takes nonzero elements to nonzero elements and satisfies
\begin{equation}\label{projection}
      \rho_{YX}(b\land i_{XY}(a))=\rho_{YX}(b)\land a.
\end{equation}
Indeed the left side is below \(c\) exactly when \(b\le i_{XY}(\neg a\lor c)\). Covers compose, and replacement in Lemma~\ref{rectangle} identifies the cover of a condition with its restriction. If a join of covers meets a nonzero source region, one summand meets it and the corresponding endpoint value meets the lifted region. We may thus pass to an actual endpoint condition below that region. We identify conditions with their Boolean values in such comparisons.

Allow free class names at the current template as well as fixed arguments in \(\HC\). For first-order formulas \(A\), set \(S_0^X(A)\) equal to the ordinary Boolean truth value in the structure on the fixed domain \(\HC\) with the given predicates. It is preserved exactly by complete inclusions. Atomic membership in a predicate is carried by the embedding, and the Boolean operations and quantification over the same domain commute with it.

For \(m\ge1\) use the recursive form of a \(\Pi^2_m\) instance
\[
                  A(\vec v)=\neg\exists Z\,B(\vec v,Z),
\]
where \(B\) is a \(\Pi^2_{m-1}\) instance, with the interpretation at zero just given. This is obtained by finite syntactic operations, combining predicate tuples by tags and allowing unused quantifiers. Throughout a test, carry the arguments \(\vec v\) to the indicated template. All formulas are finite codes in \(U\).

\subsection{Certificates}

Fix the prefix through \(T_m\). At \(X\in\grd_{m+1}\) define
\begin{equation}\label{sopossible}
 \begin{split}
 \pos_m^X(B,\vec v)
    &=\bigvee_{Y,Z}\rho_{YX}\bigl(S_{m-1}^Y(B(\vec v,Z))\bigr),\\
 S_m^X(A(\vec v))&=\neg\pos_m^X(B,\vec v).
 \end{split}
\end{equation}
The join ranges over all level \(m\) arrows \(X\to_m Y\) to admissible \(Y\) such that
\begin{equation}\label{soprotect}
                    F_m^X\cap M_m^Y=\varnothing
\end{equation}
and all \(Y\)-names \(Z\) for a class over \(\HC\). Admissibility and \eqref{soprotect} are required on the \emph{whole} endpoint. The certificate for the witness may hold just on a condition. In particular \(Y\) need not have finished deciding the real and auxiliary marks required at level \(m+1\).

The notation \(S_j\) denotes a Boolean test, distinct from the stationary sets \(S_{i,b}\). These tests respect local equality of the argument names. At zero this follows from ordinary semantics. At the next step, on a region of equality all summands agree after restriction to its lift by induction, so \eqref{projection} gives equality of the joins on that region. Thus it suffices to run over nice names. The tests also commute with permutations of the slots. This follows at zero by transport of predicates and at the next step since both directions of a permutation carry the full family of permitted arrows and names onto one another. The sets in \eqref{gap} and the conditions on arrows are invariant by their definitions.

\Needspace{9\baselineskip}
\begin{lemma}\label{persist}
For \(X\in\grd_{m+1}\) the following hold.
\begin{enumerate}
\item A positive \(S_m^X(A)\) persists along every level \(m+1\) arrow, in the sense that its image is below the corresponding test.
\item It is disjoint from \(S_{m-1}^X(B(\vec v,Z))\) for each \(Z\).
\item If a condition forces \(\neg S_m^X(A)\), there are a neutral level \(m+1\) arrow out of \(X\), a refinement at its endpoint and a class name \(Z\) there for which the refinement forces \(S_{m-1}(B(\vec v,Z))\).
\end{enumerate}
\end{lemma}
\begin{proof}
Proceed by induction with the exact transport for \(S_0\) as base. If \(X\to_{m+1} X'\), any arrow tested from \(X'\) composes to an arrow tested from \(X\), because \(F_m^{X'}\) contains the old omissions. An endpoint witness meeting the lift of \(S_m^X\) would therefore contradict \eqref{sopossible} by \eqref{projection}. This proves (i). The identity arrow is tested, giving (ii).

For (iii), localize the join to obtain an admissible \(Y\) and a condition witnessing the lower certificate below the lifted source condition. By \eqref{soprotect} the carried \(F_m^X\) satisfies \eqref{ban} there. Apply the closure construction \eqref{soclose} with precisely that set. The composite out of \(X\) is neutral at \(m+1\), and the lower witness persists along the last level \(m\) arrow by induction. Completeness keeps its condition positive.
\end{proof}

\subsection{A search without a chosen starting template}

For a \(\Sigma^2_m\) formula \(R(\vec x)=\exists Z\,B(\vec x,Z)\) and fixed real arguments in \(U\), put
\begin{equation}\label{table}
 \begin{split}
 V_m(T_1,\ldots,T_m\,;R,\vec x)=1\quad\longleftrightarrow\quad
 &\text{some admissible }Y\in\grd_m\text{ and some }Z\\[-2pt]
 &\text{have } S_{m-1}^Y(B(\vec x,Z))\ne0 .
 \end{split}
\end{equation}
Here \(Z\) ranges over class names at \(Y\). This search uses \emph{all} admissible objects, without requiring an extension of any fixed object. Both \(\grd_m\) and \(S_{m-1}\) use only the earlier entries. Increasing \(T_m\) merely relaxes admissibility. This proves monotonicity and independence of all later entries. It remains to show that one positive condition somewhere in this search makes a witness possible below \emph{every} condition of \emph{every} completed object.

The definition is uniform in \(U\). For each level the possible conditions and names belong to the sets described in Section~\ref{extension}. At level zero truth is computed by recursion on syntax in a set structure. At successive finite levels take the indicated joins and complements, simultaneously for the set of prefixes of the required length. Set recursion and replacement therefore give a single table rule. The rule uses no well-order chosen in \(U\), no predicate for \(g\), and no selected realizing order. This calculation in the ambient universe contributes no predicate to the formulas of Section~\ref{syntax}.

\begin{lemma}[Decision on fixed arguments]\label{decision}
At every \(X\in\grd_{m+1}\), \(\pos_m^X(B,\vec x)\) is the constant Boolean value given by \eqref{table}.
\end{lemma}
\begin{proof}
A nonzero local possibility supplies a global witness by \eqref{sopossible}. Conversely take a witnessing \(Y,Z\) in \eqref{table} and a witnessing condition \(q\). Rename the slots of \(Y\) disjointly from \(X\), transporting the certificate. Regard \(X\) at level \(m\). Use the disjoint plain level \(m\) completion of \(X,Y\) given by Lemma~\ref{tools}. Call it \(P\). It is admissible since its current occurrences are all carried from those two templates.

It also satisfies \eqref{soprotect}. An omission from \(X\) cannot be marked by \(X\), and if marked by \(Y\) the common address would locally belong to \(U\) by Lemma~\ref{rectangle}. This contradicts \eqref{valid} for \(X\). The literal union of the two templates is a complete part of \(P\). In that union any given condition of \(X\) is compatible with \(q\) by the product over the empty intersection. Their joint extension still forces the lower certificate in \(P\) by persistence, using exact transport when \(m=1\). Thus the possibility meets every nonzero region of \(\BB_X\), and is one.
\end{proof}

With a nontrivial shared forcing, the witness condition \(q\) could require a decision there incompatible with the given condition of \(X\). This explains why the disjoint case of Lemma~\ref{tools} is needed even when all the templates used in the final construction form a chain. We make no constant-value assertion for varying new predicate arguments.

\section{One forcing for all levels}\label{soassembly}

Fix any sequence \(\vec T\) in \(U\). The certificates rule out contrary witnesses when positive. To obtain full truth we must arrange that a failure in the final order has an actual contrary witness. This requires bookkeeping for class names, including ones added long after the first real decisions.

\subsection{Rounds of countably many steps}

Use \(\lambda\) rounds \(\alpha<\lambda\), each with columns \(m=1,2,\ldots\) in increasing order. Record a template \(X_{\alpha,m}\in\grd_m\) at each entry. For each \(m\) maintain the following two requirements.
\begin{enumerate}
\item In chronological order, all entries in columns \(\ge m\), viewed at level \(m\), form a chain of level \(m\) arrows.
\item The entry at column \(m\) is a plain level \(m\) completion of the chain from strictly earlier rounds reaching \(m\). If there are no earlier rounds it has no current occurrences.
\end{enumerate}

Start each round at level one with the literal union, initially empty. Suppose we have recorded column \(m\). In earlier rounds the entries reaching \(m+1\) are cofinal among those reaching \(m\), since each column \(m\) has its successor in the same round. By persistence of occurrences the present entry is already a plain level \(m\) completion of their projections. Lemma~\ref{tools}(iii) now gives a plain completion at \(m+1\) extending it by a level \(m\) arrow. In the first round use the clause about starts. We may perform one neutral operation at \(m+1\) before recording the entry. Neither requirement depends on short unions capturing all names.

\headerline{Requests}
At each entry \((\alpha,j+1)\), \(j\ge1\), list all triples consisting of
\begin{enumerate}
\item a \(\Pi^2_j\) instance code \(A=\neg\exists Z\,B\),
\item its finite tuple of object arguments and nice free class names there, and
\item a condition \(p\) of that entry.
\end{enumerate}
There are at most \(\lambda\) triples per entry by Lemma~\ref{bounds}. Assign each triple a visit at column \(j+1\) of a strictly later round, using at most one visit in any round. As in the construction of \eqref{soclose}, assign the possible indices \((\alpha,j,\zeta)\) injectively to later rounds before starting the construction. At the visit carry the names and condition to the provisional entry. If some refinement of \(p\) there forces \(\neg S_j(A)\), use Lemma~\ref{persist}(iii) for the neutral operation. We have then secured an \(S_{j-1}\) witness on a refinement of \(p\). Otherwise leave the entry unchanged.

Take the literal union \(X_\infty\) of all templates. Its size bound follows from \(\lambda\cdot\aleph_0\cdot\lambda=\lambda\). For each \(m\) the subchain reaching column \(m\) is cofinal and its indexing order has cofinality \(\cf(\lambda)>\kappa\). Lemma~\ref{tools} gives the literal union as a level \(m\) object receiving all these arrows. These are the same template at every level, since forgetting requirements does not change a slot or a memory. Take \(\QQ=\QQ_{X_\infty}\).

\subsection{The truth argument}

\begin{lemma}\label{complete}
At \(X_\infty\) the Boolean certificate \(S_j\) equals the Boolean truth value of its instance for every \(j\), allowing arbitrary free class names at \(X_\infty\).
\end{lemma}
\begin{proof}
For \(j=0\) this is the definition. Assume the assertion at \(j-1\). A positive \(S_j(\neg\exists Z\,B)\) excludes every \(S_{j-1}(B(Z))\) by Lemma~\ref{persist}(ii). By induction and the availability of names for every subset of \(\HC\) in the extension this gives truth of the negative assertion on that region.

\Needspace{6\baselineskip}
If the converse failed, some condition \(p\) would force failure of \(S_j\) and the absence of any witness with \(S_{j-1}(B(Z))\). Decide the finitely many object arguments if necessary, since \(\HC\) is fixed. Take equivalent nice predicate names. By Lemma~\ref{bounds}, \(p\) and these names are captured together at an earlier entry of column \(j+1\), passing to a later round in that column if necessary. At the scheduled visit no nonzero part of \(p\) can have positive \(S_j\), since that part would stay nonzero and the certificate would persist to \(X_\infty\). Hence the neutral operation obtains a lower certified witness on a refinement of \(p\). Its certificate persists along the projected chain and into the union, contradicting the choice of \(p\).
\end{proof}

A new class parameter may first appear at a short limit. The final cofinality guarantees it a later visit. Including the condition in the request ensures a response where the failure occurs.

\begin{proof}[Proof of Theorem~\ref{comparison}]
For each \(m\), the union at level \(m+1\) satisfies \eqref{valid} at \(m\). Equations~\eqref{ident} and \eqref{higher} thus give \eqref{read}, with the complexity established in Proposition~\ref{complexity}. Lemmas~\ref{complete} and \ref{decision}, applied to the negation of the given instance, give \eqref{sotruth}. All classes of the final extension occur in Lemma~\ref{complete}. Only the arguments in \eqref{sotruth} have to be fixed in advance. Sections~\ref{orders} and \ref{exact} give the product and preservation, completing Theorem~\ref{main}.
\end{proof}

\parthead{VI}{Uniformization with a measurable Woodin cardinal}
\section{How to make a system of guesses definable}\label{ladderpart}
We start afresh with the large cardinal of Theorem~\ref{mw}. Our points are now subsets of $\omega_1$ and the continuum will be $\aleph_1$. There are two uses of club guessing. The first gives a test for whether a point has been singled out. The second identifies, without parameters, the particular ladder system used by the test. Identifying the system costs two class quantifier blocks. This is where the lower bound $j\ge2$ enters our argument.

\subsection{Preparing the ground}
Let $\kappa$ be measurable and Woodin. Fix an inaccessible $\Omega$ strictly between $\omega_2$ and $\kappa$. All preparatory forcings and the final construction have presentations in $V_\Omega$. One can arrange CH and $2^{\aleph_1} = \aleph_2$ first. For $\nu = \omega$ and then $\nu = \omega_1$, with cardinals recomputed after each step, if necessary force a surjection from $\nu^+$ onto the then power set of $\nu$ by partial functions of size $<\nu^+$. Closure under decreasing sequences of length $<\nu^+$ preserves $\nu^+$ and adds no subsets of $\nu$. The surjection and Cantor's theorem give the desired equality. This preliminary reduction may collapse cardinals above $\nu^+$. It is unnecessary if both equalities already hold.

Force diamond on $\omega_1$ by countable initial segments of a sequence $d_\xi \subseteq \xi$, ordered by end extension. This forcing is countably closed, of size $\aleph_1$ under CH and preserves the two equalities (count nice names for subsets of $\omega_1$). Given names for a club and a subset, build successively longer segments, each time forcing a higher club point beyond the previous length, deciding the subset up to the previous length and passing the club point in the new length. At the common supremum $\delta$ append the decided subset of $\delta$ as $d_\delta$. Closure of the club puts $\delta$ in it. This proves diamond, including for new subsets. Denote the resulting universe by $U$.

The set bound $\Omega$ is just for convenience in taking names, representatives and searches in the construction. Each small forcing preserves its inaccessibility by the chain condition and elementary bounds on names. In particular the finite composition of the preparation and the construction below has a name presentation in the original $V_\Omega$. To see the bound on the latter, take bounded-rank presentations of each atom, standard names on each preceding order and the countable-support (CS) recursions of length at most $\omega_2$. Each recursion stays below $\Omega$ by regularity and the strong limit property. Boolean completions, name coefficients, ranks of finite tuples and sets of maps between those presentations can be bounded there as well. A search using $V_\Omega$ as a domain need only select individual bounded objects. No forcing with $V_\Omega$ as its set of conditions is involved.

The entire forcing $P$ thus has size $<\kappa$. For a ground normal measure embedding $j$ at $\kappa$, $j(P) = P$. The same generic $G$ is generic over the target and gives the lift on name evaluations. The measure derived at $\kappa$ is a set in the extension. For example, use nice names for subsets of $\kappa$ and the ground restriction of $j$ to those names, and test membership of $\kappa$ in their image evaluations. This gives measurability of the same $\kappa$. Woodinness is preserved by the small forcing theorem, \cite[Theorem 1.1]{Dim}.

\subsection{A family indexed by reals}\label{bl1}

Fix a recursive enumeration of finite sequences of integers, with distinct natural numbers as codes. Use Baire reals, and let $I(x)$ be the set of codes of the finite initial segments of $x$, listed in increasing numerical order. Different reals give almost disjoint infinite sets of levels. Write
\[
m_k=1+\sum_{i<k}b_i,\qquad b_k=(k+2)^2m_k.
\]
A block at level $k$ consists of $b_k$ many positions in a strictly increasing $\omega$-sequence cofinal in a countable limit ordinal $\delta$. Use any specified infinite set of levels, consecutively in ascending order, with no extra positions. A block is hit by $C$ when at least half its members belong to $C$.

For a real $x$ let $W(x)$ say that there is a system of such ladders, one at each nonzero countable limit, with levels $I(x)$, such that every club $C$ of $\omega_1$ hits infinitely many blocks on some one ladder. Such a $\delta$ belongs to $C$. Existence of the sequence is one existential class and the club test one universal class over HC. All local data, including the actual block sizes, are first order over HC.

The following variant has one distinguished type $*$, using $I(x_*)$ where $x_*$ is the constant zero real, reserved permanently. At each $\delta$ supply a sequence of finite subsets $u_n$ of $\delta$, increasing with union $\delta$, $n \ge 1$. At step $n$ assign a separate block to each binary pattern on $u_n$, in lexicographic order using increasing coordinates. Take the next available level in $I(x_*)$ for each of these finitely many blocks. Thus each level occurs just once. The step number and block level are different indices. Denote this entire system by $L$ in this part only. We no longer refer to the constructible universe. For a point $a\subseteq \omega_1$ select at each step the block for $a$ restricted to $u_n$. Put
\[
D(a)\ \longleftrightarrow\ \exists C\text{ club }\ \forall\delta\ \text{only finitely many selected blocks at $\delta$ are hit by $C$}.
\]
The finite bound may vary with $\delta$. This is an existential class test with predicate $L$. Two different points eventually select different blocks at each $\delta$ above their first disagreement. A fixed point can have as many common initial selections with another one as desired.

\subsection{What must be preserved}\label{bl2}
Some ordinary types will be protected. For each such type we want a system that still works for every \emph{new} club. For the reserved type we want the stronger conclusion that every point not explicitly targeted still has its selected blocks hit infinitely often by any given club on some ladder. Thus we have to prepare even for a name for a point whose digits have yet to be determined.

Here are the tower requirements used in the iteration argument. A tower uses an increasing sequence of countable elementary submodels with strictly increasing $\omega_1$ heights. Its union has height $\delta$. The individual heights are some of the ladder positions at $\delta$, in order. Denote their set by $B$. Thinning means retaining an infinite subsequence. Countable transitive models of height $\delta$ in the statements below have internal $\omega_1$ equal to $\delta$. They can contain many subsets of their $\omega_1$. Equalities of such points are comparisons on all of $\delta$.

For an ordinary protected type $x$ require a subsequence of blocks on which the fraction of positions in $B$ tends to $1$. For type $*$ use the following conditions, with $M$ the upper countable model of the iteration lemma and $E \in M$ a set of exceptional points.

\begin{itemize}
\item For every function $g$ in $M$ from the positive integers to finite subsets of its $\omega_1$, eventually $g(n) \subseteq u_n$. Also $u_n$ is below the first position of step $n$. It suffices to have the latter condition eventually.
\item There is a subsequence of steps $n$ tending to infinity on which all but $o(n)$ of the labels have fraction $1 - o(1)$ of their block in $B$. The error bound on this fraction is uniform across the retained labels at that step. Call this the free subsequence. Require at least $n^2$ labels at step $n$. It suffices that this holds eventually.
\item For every point $a$ of $M$ outside $E$ there are infinitely many steps at which its selected block has fraction tending to $1$ in $B$, along a subsequence depending on $a$.
\end{itemize}

All these requirements concern a single $\delta$. The functions $g$ are hereditarily countable internally, so the first clause is stable under extensions with the same HC. For the last two clauses, arbitrary finite initial losses are harmless. It is also enough to retain arbitrarily accurate single steps arbitrarily late for each separate requirement. One may thin to selected whole steps for the individual requests in turn.

\headerline{Thinning the tower}
A type $y$ forbidden by the construction differs from $*$ and every protected ordinary type. At the same $\delta$ let $A$ be any ladder with levels $I(y)$. Delete from each protected block at level $k$ all positions in blocks of $A$ of levels $\le k$. Except at finitely many common levels this costs at most $m_k$ positions, a fraction tending to zero. A block of $A$ at level $l$ now receives retained positions only from protected blocks of levels $<l$, altogether at most $m_l$. In particular $A$ has only finitely many hits. This works also on the whole $*$ ladder, irrespective of the labelling. A second case is where the ladder to be avoided consists of the selected $*$ blocks for $w$. For a protected ordinary type the same calculation applies. For protected $*$ delete the one label for $w$ at each step. This preserves free steps and preserves matching steps for every point distinct from $w$ on $\delta$. In this case add $w$ to $E$.

\subsection{Preparation of the ladders}\label{bl3}

We use diamond only for preparing $L$ and one ordinary system $L_x$ for each $x \ne x_*$. These can all be prepared before choosing which of the ordinary types to protect. Here is the precise supply needed. For any fixed sufficiently large set structure in a countable language, with distinguished parameters, there is a tower of countable elementary models covering those parameters, with the following properties for the indicated system.

\begin{enumerate}
\item The submodels are elementary in their union. Every earlier model belongs to each later one, or, for a reduct to a named transitive domain, its trace on each of its sets belongs to each later model.
\item The union has $\omega_1$ height $\delta$ and the heights in order are exactly the positions of the ladder at $\delta$. In case $*$ the first clause of Section~\ref{bl2} holds for every $g$ of the union. The free and matching conditions then hold with $E$ empty.
\end{enumerate}

To see this take a continuous elementary chain of length $\omega_1$ of countable models with its previous history an element at each successor, starting with the parameters. Write $\beta_i$ for the heights. Code this height function and an $\omega_1$-list covering all the functions $g$ of the union of the chain by a subset of $\omega_1$ using ordinal tuple ranks by maximum and then lexicographic order. On a club of limit indices $\delta$ one has $\beta_\delta = \delta$, all list entries below $\delta$ have all their digits below $\delta$ and the list below $\delta$ covers the functions $g$ of model $\delta$. For example use $\omega$-many positions per model and close under the index functions in both directions. Diamond guesses these data at some such $\delta$. For the ordinary system take the heights at a strictly increasing $\omega$-sequence of successor indices cofinal in $\delta$. For $*$ enumerate the guessed list below $\delta$ and $\delta$ itself in type $\omega$. At step $n$ include in $u_n$ the previous finite set, the first $n$ ordinals on that enumeration, the values at $n$ of the first $n$ functions and enough extra ordinals to obtain at least $n^2$ labels. Choose the required finite string of heights from the guessed chain above this finite set, beyond the previous positions and increasingly cofinal in $\delta$. This is possible since every step is finite. All choices can be fixed in advance for each guess, with arbitrary legal defaults on malformed data. This proves the supply assertion, including for structures containing the completed systems themselves. For reducts use a larger elementary chain with the target set structures and their satisfaction relations named. The traces cover the same countable functions required in the reduct.

\subsection{Individual forcings}\label{bl4}

There are two kinds of active club forcing. Given a forbidden type $y$ and any system $A$ of ladders of that type, add a club hitting at most finitely many blocks on each ladder of $A$. Or given $w$ add a club witnessing $D(w)$. For either one use closed bounded countable sets $c$ ordered by end extension, including the empty top. At each nonzero limit $\delta \in c$ impose the indicated finiteness requirement below $\delta$. This is a test on $c$ and the one ladder at $\delta$. A successor may be appended arbitrarily high with no other change. Unions in the generic give clubs with the required property. In the second case record just $w$ as a target. In the first case record none. We can also use an unrestricted club with no targets. Its characteristic function is new over the source by including or omitting a fresh successor before a higher successor. Under CH these orders have size at most $\aleph_1$.

For a single countable elementary model of height $\delta$ and a starting condition in it, build a descending sequence of conditions in the model meeting its dense sets. We can avoid all further positions of the outside ladder at $\delta$. For a condition $c$ and dense $D$ in the model the function assigning to $\xi$ the height of an extension in $D$ after a jump above $\xi$ belongs to the model, using a choice function. There is a club of closure points for this function. By elementarity choose such a limit point $\rho<\delta$ above $c$ and the next cofinality requirement. There are only finitely many forbidden positions below $\rho$. Jump past those below $\rho$ and meet $D$ with maximum still below $\rho$. One may use the full $*$ ladder for this argument. Taking the union plus $\delta$ now gives a lower bound, even with no new hits after the start. Thus there is a total master, meaning a condition below a member of each dense set from the model within the model. In particular these forcings are proper and add no countable sequences of ordinals. The elements and order of an old one are unchanged after any extension adding no countable sequences.

Equivalently, work with the transitive collapse of the elementary model of height $\delta$. Its conditions are genuine hereditarily countable conditions and the tests at heights strictly below $\delta$ on those conditions agree with the outside ones. The last test at $\delta$ uses the outside ladder. It need not be in the collapse. In this convention the closure point is found internally and the finite bound for the jump is chosen externally below that closure point. A finite list of outside ladders can be handled by the same argument, since the union still meets each proper initial segment of $\delta$ in a finite set.

\subsection{The tower assertion for an atom}\label{bl5}

Use the tower and upper model $M$ of Section~\ref{bl2} in the setting of the iteration argument. Write $M_j$ for its increasing elementary submodels of heights $\beta_j$, whose union is $M$. We will meet the dense sets of $M$ and get induced generics on a subsequence of the $M_j$. First thin the positions by Section~\ref{bl2} against the actual ladder at $\delta$, or against $w$ restricted to $\delta$, as appropriate. Keep this thinned supply for the rest of the argument.

Here are precise rules for avoiding incidental hits on the forbidden ladder. Given a current condition in $M_j$, one can pass through $M_j$ with last point $\beta_j$, adding no forbidden positions below $\beta_j$ after the current condition. First jump past the finitely many such positions below $\beta_j$. Then use the single-model argument for $M_j$ inside the next retained model, so the endpoint is legal for the ladder at $\beta_j$ itself. The smaller model's trace on the poset and on its family of dense sets is in the next model, which suffices for this construction. A parameter can always be included by dropping finitely many models. A free jump for an ordinary dense visit, without retaining that height, can instead use the closure point argument of Section~\ref{bl4}. Thus all additions after the starting condition, except at selected tower heights, can be made disjoint from the forbidden ladder at $\delta$. In particular choose the jumps before the dense visits. This applies also to the full $*$ ladder when the forbidden positions are selected blocks on it.

Schedule the dense sets of $M$, arbitrarily accurate free steps for $*$, and arbitrarily accurate matching steps for points in the generic extension of $M$ outside $E$ and the recorded targets. For an ordinary protected type just schedule arbitrarily accurate blocks and the dense sets. Once a finite group of heights has been chosen, pass successively through the corresponding models as above. One may skip any finite number of earlier groups, and all groups chosen later are above the previous construction. Thus the free and ordinary requests are immediate. For a name for a point, first decide whether it is an exception, is equal to a particular old point, or is new over $M$. This is an ordinary dense visit, since the old points form a set in $M$. In the old nonexceptional case use the previously supplied subsequence. For $w$, the new exception in this atomic step, its restriction to $\delta$ is precisely the point in the collapsed model.

\headerline{Matching a point that is still new}
Consider a new point name $\tau$. Choose an early model $M_i$ containing the current condition, the name and the forcing data. Jump past the finitely many forbidden positions below $\beta_i$, staying in $M_i$. From this condition there is a function $g$ in $M_i$ which for each $n$ supplies a finite set of coordinates on which at least $n^2$ distinct patterns of $\tau$ are possible. Indeed if the total number of possible patterns on all finite sets were bounded, choose a finite set attaining the maximum. Each possible pattern on it determines every other digit, forcing $\tau$ to be old on each piece. Choice gives the function and a sequence of finite lists of witnessing extensions, also in $M_i$. No bound on the number of possibilities for a single digit is needed beyond binarity.

Take a sufficiently late free step $n$ for which $g(n) \subseteq u_n$. Its first retained model $M_j$ has all of $u_n$, is later than $M_i$ and contains the list of witnesses. All $n^2$ extensions from the list end below $\beta_i$ and introduce no incidental forbidden positions. From each one jump beyond all remaining forbidden positions below $\beta_j$, inside $M_j$, and decide the rest of the pattern on $u_n$ there. The resulting labels are still distinct. At most $o(n)$ labels miss the required accuracy at this free step, so one of the conditions gives a successful label. Keep this condition and pass through the retained positions of its block. In particular we did not assume that a decision of a new long pattern made by an arbitrary extension respects a sparse club constraint.

The union with $\delta$ appended is legal by Section~\ref{bl2} and the avoidance rules. It induces the requested generics, and yields all the matching requirements by the dense visits and decisions just made. The free subsequence can be chosen separately from the successful steps for individual names. This proves the tower assertion for each atom.

\section{Iterations and independent copies}\label{iteration}
Use countable-support (CS) iterations. An \emph{atom} is one of the orders in Section~\ref{bl4} or the trivial order. The protected types and reserved ladder stay fixed. A forbidden ladder system or a target may be named over the entire preceding iteration. Only a slot adding a club for $D$ records a target. Write NNR for the property of adding no countable sequences of ordinals.

Three points need proof. Properness alone does not give NNR. In a product, the first coordinate can add new names for conditions of the second. And a new point first appearing at a limit must still meet the guessing requirement unless it is a target.

\begin{proposition}[Iterations of the club orders]\label{iterprop}
In the prepared universe, fix a partition of the ordinary types into protected and forbidden types. Any CS iteration of the atoms of length at most $\omega_2$ preserves all cardinals and cofinalities, adds no countable sequence of ordinals, and preserves the club requirement for each protected system. In the extension $D(a)$ holds precisely for the targets recorded by the iteration, including when $a$ is new. At length $\omega_2$ each subset of $\omega_1$ in the extension has a bounded name.
\end{proposition}

We prove the proposition in this section. Sections~\ref{it2}--\ref{it4} also establish the product facts needed to compare two iterations. Those facts concern the entire orders and the interpretation of their names.

\subsection{Total properness}\label{it1}
\begin{lemma}\label{ordinaryiter}
Every ordinary CS iteration of the atoms is totally proper. This holds also for an iteration begun in an intermediate universe.
\end{lemma}
\begin{proof}

We use Eisworth and Nyikos~\cite[Theorem 4, pp.~19--20]{EN}. Its hypotheses are total properness of the iterands, weak $\alpha$-properness for each countable $\alpha$, and a simultaneous generic-sequence condition for finitely many larger-model interpretations. The conclusion is total properness. For the last hypothesis we use the theorem's induction, or equivalently consider a shortest failure length, so the earlier prefixes are totally proper. Below we verify all three hypotheses. Forcing notions can be presented separatively. End-extension club orders here are separative, since one can jump past a prescribed next point.

Single-model totality was proved in Section~\ref{bl4}. In detail a total master forces the whole generic trace because a dense deciding set in the model can be used for each condition there. A name for an ordinal sequence of length $\omega$ in the model then has all values decided by such a condition. Conversely for proper NNR forcing one can decide this countable trace by refining an ordinary master.

Trivial slots satisfy all three clauses directly and have no endpoint requirement. For weak $\alpha$-properness of an active or unrestricted club order use a suitable continuous internally approachable elementary tower $(N_i:i\le\alpha)$ as in their Definitions 4.1 and 4.3. We prove the stronger local conclusion that from $p \in N_0$ there is a condition ending at $\delta_\alpha = N_\alpha \cap \omega_1$ that is total for $N_\alpha$ and for models on a subset of indices of order type $\alpha +1$ including $\alpha$. This only asserts the existence of such a subset, which may depend on the construction. Choose the ambient regular cardinal sufficiently large. For a single model use Section~\ref{bl4}. Successors follow by taking the preceding solution inside the next model, then applying the single-model result there in the ambient universe. As usual a statement about being total can be expressed using the countable tower and the poset and its dense subsets. One may also use traces on a fixed smaller $H(\chi)$ containing the order and its power set, in forming the solutions within later models.

For precision about ordinal sums, when $\alpha$ is decomposable as $\beta +\gamma$ with $\beta,\gamma < \alpha$ and $\gamma$ infinite additively indecomposable, take the solution up to $\beta$ in $N_{\beta +1}$, then solve on $(\beta,\alpha]$ of type $\gamma +1$. This suffices for decomposable limits by Cantor normal form. The last union of good indices has type ($\beta+1$)$+\gamma+1=\alpha+1$. If a tower segment is cut at a specified index, its earlier history is available in the next model by internal approachability. The requirements can be witnessed in that next model by elementarity. In particular the endpoints of the resulting closed conditions are exactly the stated heights.

Suppose now $\alpha$ is an infinite additively indecomposable ordinal. Let $A$ be the one outside $\omega$-ladder at $\delta_\alpha$ used for the constraint (use the full $*$ ladder for $D$). We build cofinally many successive segments separated by gaps in the tower. If $\alpha = \omega$ use individual models. If $\alpha = \omega^{\eta +1}$ with $\eta > 0$ use intervals of order type $\mu +1$ with $\mu = \omega^\eta$. If $\alpha = \omega^\eta$ for a limit $\eta$ use increasing infinite indecomposable $\mu_n$ cofinal in $\alpha$ instead of $\mu$. At each step take an endpoint $j < \alpha$ of the form $i+\mu$ (respectively $i+\mu_n$) beyond the preceding work and increasingly cofinal in $\alpha$. It can be taken so high that if $\delta_j$ is on $A$ it is in a strictly later finite block than any previously selected such endpoint. This only asks to pass finitely many ladder positions. There are only finitely many members of $A$ below $\delta_j$. Start the segment sufficiently late below $j$ so its first model has height above all of them and contains the current condition. This leaves the required order type by indecomposability of $\mu$ or $\mu_n$. Jump to a successor above all those members and the previous maximum within the first model, then solve on this shorter tower by induction. For the individual model case jump in that model above all members of $A$ below its height. The resulting condition can be taken in $N_{j+1}$. Thus the only new hits on $A$ come from chosen endpoints, at most one per sufficiently late block. The union with $\delta_\alpha$ appended is legal, and is total at the last model since the solved segments are cofinal. The sum of the selected types below the last model is $\alpha$. This proves the weak requirement. In particular we have not asserted $\omega$-properness for a forcing destroying a ladder.

For clause (3) of Theorem~4 use its $N_0 \in N_1$, common filter on the smaller prefix model, starting name, and finitely many prefix filters $G_l$ on the larger model extending the common filter. In the collapses the common filter fixes the smaller interpretation. The countable presentation of this interpretation, including its list of dense sets for the next order, is available inside $N_1$. To see explicitly why the codes suffice, the common filter has a lower bound. In a prefix extension through it the smaller trace is exactly that filter. The condition codes, their order and the dense visits can all be read from smaller-model names by decisions on the trace. Prefix NNR keeps this countable information old.

Put $\delta_0=N_0\cap\omega_1$. The common trace decides even a conditional choice of kind of atom. In all the larger interpretations the starting condition and the tests on smaller conditions agree. The only additional test for a cofinal union ending at $\delta_0$ is the ladder there, if required. That ladder is a countable ordinal object in the larger collapse extension, hence already in the larger collapse by prefix NNR. Equivalently, the larger filter meets the dense set deciding a code for this row. Thus the finite list of possible outside ladders belongs to $N_1$, though the filters need not.

Inside $N_1$ start with the given name and perform the single-model construction for the smaller interpretation, avoiding the finite union of these ladders. It still meets each proper initial segment of $\delta_0$ only finitely. The descending sequence meets the smaller dense sets and its union with $\delta_0$ appended is legal in every larger interpretation. Choose representatives from $N_0$ in sequence inside $N_1$ using the common trace. At each new step use the chosen representative where it is a legal strengthening and the preceding name elsewhere. This keeps the names descending and their values unchanged on the trace. The same sequence therefore works for all the prescribed filters, as required by~\cite[Theorem 4(3)]{EN}.
\end{proof}

\subsection{A fact about CS limits}\label{it2}

Write $B_i$ for the regular open completions of prefixes, with complete inclusions understood. The projection $\pi$ of a Boolean element to an earlier algebra is its least upper cover there. For a condition the cover is the Boolean value of its restriction. We use standard facts on CS iterations, including the proper iteration lemma (the ordinary version of the argument in \cite[\S5]{EN}). We recall details since supports at limits matter here.

\begin{lemma}[Coherent Boolean values]\label{thread}
Let $\lambda$ be a CS limit of proper factors with $i_n$ increasing cofinally from zero. If $b_n\in B_{i_n}$ are nonzero and $\pi_{i_n}(b_{n+1})=b_n$, then
\[
\bigwedge_n b_n\ne 0\quad\text{in }B_\lambda.\tag{I}\label{itformula1}
\]
\end{lemma}
\begin{proof}
Take a countable elementary model containing the data. Keep a master $q_n$ at $i_n$ forcing $b_n$ in the generic. In its extension, the next interval has an available condition enforcing $b_{n+1}$ by the cover equality. There is one in the lifted elementary model, since the data and the prefix generic are there. Use proper iteration on the interval to force this condition into the generic and be master for the next prefix, keeping exactly $q_n$ and adding support only in that fixed countable model. More explicitly, the proper iteration lemma extends a prefix master forcing that a tail condition belongs to the lifted model, by a master below the tail requirement with new support in the model. At a successor one takes a name for the iterand master. At a limit one chooses indices from the model cofinal in its intersection with the limit. In the lifted model extend the pending tail condition at each step to meet the next named dense set, then use the shorter-interval lemma on its next restriction. Carry the remaining part as a new pending condition. Since supports of conditions in the lifted model are countable there, they lie in the original countable set of model ordinals. Mixing names on that set keeps the support bound. Union gives a master meeting those requests since every pending condition is enforced on all its successive restrictions. This proves the form used here. Apply it along the $i_n$ and take the coherent union. It is a condition enforcing all $b_n$, proving \eqref{itformula1}.
\end{proof}

Use separative presentations, identifying equivalent names. For an end-extension order a proper initial segment can jump beyond the next point and omit it. In an iteration a failure of extension at a coordinate therefore gives an incompatible refinement by strengthening the prefix and then that coordinate.

We use the ordinary CS fact that a condition equals the meet of its cofinal restrictions in the completion. Indeed, if a condition forces all restrictions of $p$ to belong to the generic, its restrictions already force the indicated earlier memberships, by exact projection. Coordinate by coordinate the condition forces its own value to extend the value of $p$ in the separative order, since otherwise the opposing refinement lifts by replacement. This gives the assertion by the CS order definition, or by taking common refinements on the countable union of the supports in the nonseparative presentation.

For arbitrary bounds $a_n \in B_{i_n}$ one can test the positivity of their meet by a calculation using only earlier algebras. Start at $a_n$ simultaneously, and at each successor replace $c_n$ by
\[
c_n\wedge\pi_{i_n}(c_{n+1})\wedge c_{n-1},\tag{II}\label{itformula2}
\]
omitting the last term at zero. At limits take meets. Stop at equality, which occurs by set size. If any simultaneous nonzero coherent sequence below the bounds exists then it survives the decreases. At equality the sequence is coherent, since the last term gives one inequality and the projection the other. Thus a nonzero entry gives a nonzero meet by \eqref{itformula1}. Conversely the projections of any nonzero lower bound form just such a sequence. In particular the test is absolute under enlargement to completions of the same dense prefix orders, provided each old inclusion still represents the new prefix inclusion. For each old element all old joins and meets are respected in the new completion, by ground predensity on the old dense set. The old projection is respected as well. Every nonzero part of the new algebra under the old cover includes a nonzero old subpart, and that subpart meets the old element in the larger prefix. The old calculation up to and including its stationary step therefore remains the same. No assertion that the completions have the same elements is needed.

\subsection{Reusing the whole old forcing}\label{it3}

\begin{lemma}[Reuse after an extension]\label{reuse}
Let $V \subseteq W$ be a forcing extension with no new countable sequences of ordinals. In $V$ take a CS iteration $P$ of the atoms. In $W$ form a full CS iteration $P'$ by translating the old names via the prefix embeddings. Then $P$ is dense in $P'$ in the sense of forcing equivalence, with the same generic interpretations of the old names, compatibly on prefixes.

\end{lemma}
\begin{proof}
We proceed by induction. At a successor an earlier translated generic gives the old generic $G$ over $V$, and $V[G] \subseteq W[G]$ has the same countable sequences of ordinals since $W[G]$ adds none over $W$ by Section~\ref{it1}. The atom has the same conditions and order. Its data are the old interpreted system or target and the old decision of any conditional choice. We translate the names for these data, without recomputing any formula that may have led to their selection. All conditions are hereditarily countable, and validity for each is absolute. A new condition name can locally be decided to be a particular member of the old interpreted atom, with a representative from the old name, then its prefix strengthened using density. This proves density and the two-step equivalence over the prefix. At a limit of uncountable cofinality all supports are bounded. The cofinality cannot have dropped to $\omega$. At limits the translation is order preserving by the earlier equivalences applied at each coordinate.

Suppose $\cf(\lambda)=\omega$, with old $i_n$ as before. Take $q \in P'_\lambda$. For each $n$, below $q$ the named generic contains an old condition from $P_{i_n}$ whose translation extends $q$ restricted to $i_n$, by earlier density. By Lemma~\ref{ordinaryiter} applied to the full iteration in $W$, refine $q$ to $q'$ deciding this entire sequence. Use a ground well-order of the old domains. The sequence belongs to $V$ since $W$ added no countable sequences of ordinals. Let $a_n$ be the corresponding old Boolean elements. Each translation lies below the indicated restriction of $q$, and $q'$ forces all the translations into the generic.

In $W$ the projections of $q'$ give a nonzero coherent sequence below those bounds. By \eqref{itformula2} the old calculation has a nonzero fixed sequence. By \eqref{itformula1} in $V$ some old condition $s$ lies below the meet of the $a_n$. Each restriction of $s$ to $i_n$ already lies below $a_n$ by exact projection. Its translation therefore lies below every indicated restriction of $q$ and hence below $q$. This proves density. If $q$ was below two translated old conditions, the same $s$ is an old common refinement in the separative order because each of its restrictions extends the corresponding old restrictions by the earlier equivalences. Take their meets in $V$. Thus incompatibility is respected. This settles the limit. The uses of properness in this proof are on the two full ordinary iterations, already justified in Section~\ref{it1}. In particular no NNR conclusion was inferred by deciding different prefix traces on successive incompatible refinements.
\end{proof}

\subsection{Composing and grouping}\label{it4}

We use CS iterations of factors each presented as an ordinary CS iteration of atoms. Such compositions can themselves be presented as a CS iteration of atoms respecting the block boundaries. For varying inner lengths use a ground bound and pad with trivial slots, by taking the supremum of a set of possible lengths. At two steps the identification is the usual factorization of a CS iteration at a cut. In pulling back a tail name one can locally decide its countable list of support ordinals by prefix NNR, and then use coordinate names on that list. Conversely interpreting tail names gives a tail condition. This proves the dense equivalence over the cut.

At a limit of uncountable cofinality the bounded supports give the identification. At cofinality $\omega$ both the grouped and flattened iterations have proper iterands, and all earlier boundary algebras are identified. Each condition on one side is a meet of its earlier restrictions. Any finite conjunction of such descriptions from either side (including additional earlier Boolean bounds) is positive on exactly the same test \eqref{itformula2} on the common earlier algebras. To spell out the passage to completions, map each condition of the first to this meet on the second side. The opposite construction maps each condition on the second side to its meet on the first. If $p$ is below that latter meet, then every earlier restriction of $p$ is below the corresponding bound and the image of $p$ is below the original second condition. Consequently the images are dense in both directions, and the test for two conditions shows preservation of incompatibility. The order comparison follows from comparison of projections. This proves the equivalence. In particular grouping introduces no new assumptions about NNR, and the union of the target names is unchanged.

In a product of two iterations $P$ and $Q$ over a common starting universe, the quotient after $P$ is the old $Q$. By Section~\ref{it3} this is an ordinary iteration with the same targets. The same is true in the opposite order. By Section~\ref{it1} and Section~\ref{it4} the product is NNR and has just the combined list for purposes of the next section. These statements apply also over a given common prefix. As usual, the product intersection property for subsets of a fixed ground domain holds locally. On a rectangle forcing two names equal, each digit must be decided identically by both coordinates. Work over the common prefix if present.

\subsection{Preserving the hits through an iteration}\label{it5}
\begin{lemma}[Preserving a tower]\label{towermaster}
Given a tower as in Section~\ref{bl2}, an iteration of atoms in its union model $N$ and a starting condition there, one can extend it to a master with new support inside $N$. It forces genericity on a subsequence of the tower whose heights meet the same requirements in $N[G]$. For the reserved type add all targets to the exceptional set.
\end{lemma}
\begin{proof}

We prove the tower assertion of Section~\ref{bl2} for ordinary iterations, by induction on the length, in each possible starting universe. Work with an increasing elementary tower $N_i$ of some sufficiently large $H(\chi)$, union $N$ of height $\delta$. Require increasing heights, and that the trace of a member on each of its sets belongs to the next member. It is enough that the tower contains the poset and data from some point on, and the starting condition belongs to $N$. Use the actual positions of the relevant ladder in the starting universe. In type $*$ use an exceptional set $E \in N$, consisting of points, with the initial matching property formulated for all points of $N$ outside $E$. The $g$ requirement ranges over those functions in $N$. We use elementary submodels before collapse, identifying their points with restrictions to $\delta$ for matching. Distinct points of $N$ have distinct restrictions, by elementarity.

Genericity means the trace on the model meets every dense set of the model there. The chosen subsequence may depend on $G$. In an NNR extension every $g$ of the specified kind in $N[G]$ belongs to $N$, by genericity, since it is a countable sequence of ground ordinals. The same applies to old points in $N[G]$. Every retained model lifts to an elementary submodel with the same ordinals, and the union of the retained lifts is $N[G]$. The trace property persists because the trace on the valuation of a name is obtained from the old trace on the pairs of that name by evaluation using the generic. For the inclusion from left to right use elementarity to obtain a pair and use that old elements of old sets from the lifted model belong to the original model. These are the ordinary elementary-submodel facts from the forcing theorem. One may use towers on the inaccessible $V_\Omega$, or traces on sufficiently large $H(\chi)$ for all the orders and names. In the former convention, name the needed Skolem choices in an expansion and take traces on smaller $H(\chi)$ whenever a countable submodel is used as a set in a later model. All iterations here have size below $\Omega$.

The atomic case is Section~\ref{bl5}, with $M$ the collapse of $N$. For a successor use the earlier master and in its extension the tower assertion for the next atom on the retained subsequence. The exceptional sets are updated by union. The starting value for the last component belongs to the lifted model. Mixing the new choice into the last coordinate proves the assertion. This reasoning also applies to any shorter interval in a longer iteration, by the tail factorization.

Here are conventions for using tails in this induction. For a cut $\alpha$ in $N$ and prefix generic $H$ master for $N$, the old full conditions $r$ with $r\restr \alpha \in H$, ordered as in the old iteration, form a presentation of the quotient. Their restrictions to any next cut $\beta$ project to the corresponding shorter quotient, by replacing the prefix of $r$ by a strengthening with that restriction in $H$. The interpreted interval presentation from Section~\ref{it4} is equivalent over these cuts. The model $N[H]$ contains both presentations and the factorization maps. A requirement $r$ from $N[H]$ on the old presentation therefore supplies an interval requirement in $N[H]$, refining its Boolean value there if necessary. Old representatives can be chosen below an actual given $r$ by using the dense set of such refinements below its Boolean value. This explains both the use of the shorter-interval induction and the insistence on descending old pending conditions. All model parameters for these operations may be obtained from the original iteration data, the cut ordinals and the prefix generic.

We use genericity for a countable model in the trace sense. For a two-step forcing, if a prefix generic meets the dense sets of the model there, and the second generic meets the dense sets of the lifted model there, then the full generic meets the original dense sets there. Indeed the quotient of each such dense set is dense in the quotient and a member of the lift. A chosen member in the lift is an old member from the original model. This argument applies separately to every retained submodel and to the union.

Suppose $\lambda$ is a limit. Take indices $\alpha_j$ increasing from $0$ cofinal in $N \cap \lambda$. At step $j$ we have a master $q_j$ on the prefix $\alpha_j$ forcing the tower requirements there on a retained subsequence. There is a pending condition of the full order, in $N$, whose prefix belongs to the current generic. This condition may vary by the earlier generic. Initially it is the given condition. In the prefix extension work with the tail and the lifted $N$ and retained tower. First extend the pending condition in the quotient to meet the next dense set of $N$ there, choosing an old representative in $N$. This is possible because the projections of the appropriate dense refinements are dense below its restriction. We also do one of the following tasks. Enumerate requests repeatedly with accuracy tending to $1$ and arbitrarily high minimum step numbers. The ordinary type needs only the first task with ordinary blocks.

\begin{enumerate}
\item Preserve a late free step (or ordinary block) to the requested accuracy. For a free step require also fewer than $\varepsilon n$ exceptional labels when the error tolerance is $\varepsilon$.
\item For a full name in $N$ of a point, decide whether it belongs to the final exceptional set. If it does, there is no request. Otherwise secure an accurate late block for its actual label. Names may first be made total by default values. These decisions are in the tail forcing inside $N[G_{\alpha_j}]$.
\end{enumerate}

For the second task, in the lifted model decide on a refinement whether the point is old at this prefix or new, choosing the old value in the former case. Such a value is not among the present exceptions by the decision just made. Thus there are arbitrarily late suitable matching steps by the prefix property. In the new case use the finite-pattern argument of Section~\ref{bl5} in the lifted model. The function $g$ for $n^2$ alternatives is old and is eventually covered by $u_n$. Take a sufficiently late free step. In the first retained model for this step, which contains the current parameters for sufficiently late steps and has $u_n$ as a finite subset, decide all the digits there in $n^2$ ways with different patterns. One choice succeeds. Here the tail is an arbitrary iteration, and no direct restriction on its club entries is imposed at this part of the proof. For the first task just choose a sufficiently late step. In either task all choices can be made above the retained heights used for earlier tasks.

We now require passage through the finite list of retained models for the requested step, or the matching block in the second task. In the lifted model take a total master of the remaining full tail for the first of these models, below the current condition, choosing it in the next retained model. Continue for the finite list. This is possible by Section~\ref{it1} for the whole tail and the trace property. In detail take a trace on $H(\chi)$ containing the quotient and its dense sets, in the following model. A total master exists for that countable elementary trace. For the literal old order this uses the prefix argument below in addition to properness and NNR of the quotient. Its existence is expressible with the trace and the poset, so a witness belongs to the following model. One can use the actual quotient of old conditions with prefix in the generic, forcing equivalent to the tail. Choose a representative $r$ of the final refinement from $N$. Genericity on the indicated original models now follows for any full generic containing this refinement and extending the given prefix generic, by the two-step lemma. The models do not have to remain in the subsequence chosen for later searches.

\headerline{A literal lower bound in the quotient}
The passage through successive models uses actual descent in the old order. Let $H$ be the prefix generic and $\pi$ the restriction from the full separative iteration. From a proper master for a quotient trace use NNR of the quotient to decide a sequence of visits $u_n$ in the trace, one in each dense set. There is thus a quotient condition $p$ below the starting condition forcing all $u_n$ into the quotient generic. For each $n$ there is $b_n \in H$ such that every old $r \le p$ with $\pi (r) \le b_n$ satisfies $r \le u_n$ in the full order. Indeed $H$ meets the old dense test deciding whether it meets the set of projections of refinements of $p$ incompatible with $u_n$ in the full order. Meeting that projected set would give a quotient refinement incompatible with $u_n$. Hence some $b_n$ in $H$ rules out all such projections below it. The assertion follows by separativity, since any further refinement still has its projection below $b_n$. The sequence of $b_n$ is old by prefix NNR. A single $b$ in $H$ is below all of them, since the prefix generic meets the old dense set simultaneously deciding membership of each $b_n$, again by NNR and prefix separativity. Strengthen $b$ in $H$ below $\pi (p)$ and replace the prefix of $p$ by it. This is a literal lower bound in the old order. No analogous assertion about arbitrary presentations of a proper NNR order is required.

\headerline{Advancing the cut}
Apply the shorter-interval tower assertion in the prefix extension up to $\alpha_{j+1}$, requiring the restriction of $r$. It starts with the whole currently retained tower, dropping a finite beginning as needed. Keep $r$ as the new pending condition. The interval choice can be put into names under $q_j$ without changing $q_j$. Indeed all new supports are contained in the fixed countable set of old model ordinals in that interval. The support control is part of the induction, trivial at a successor, and permits mixing over the choices of the preceding generic. This is also the ordinary proper iteration construction in Section~\ref{it2} with the extra requests made before advancing.

Take the coherent union of $q_j$. Every pending $r$ is enforced by its successive restrictions, which exhaust its support in $N$. This meets all the dense requirements and all the finite passage requests. The ordered union of the finite lists is a subsequence giving the prescribed accuracies, and every nonexceptional point in the lifted union model has been handled repeatedly. There is no need to intersect the successive subsequences used in the search. The finite lists already secured suffice. This proves the induction.
\end{proof}

\subsection{Exactness}\label{it6}

Use the initial systems of Section~\ref{bl3}. Each protected ordinary $W(x)$ holds in every such extension. Indeed, put an alleged counterexample club name and a condition into the initial tower, apply Lemma~\ref{towermaster}, and note that each retained height belongs to the club. The lifted model of that height sees unboundedly many members below its height, so closure gives membership. Infinitely many blocks are hit.

Likewise begin with $E$ empty. For any condition forcing that a point name $a$ differs from every target, and any club name $C$, choose the $*$ tower including these names and the condition. In the extension by its master the point is outside the updated exceptional set. The matching subsequence shows infinitely many hits by $C$. This proves that no such condition can force a witness for $D(a)$. Conversely the recorded club at each target slot witnesses $D$ there, and remains a club with the same avoidance property. Thus
\[
D(a)\quad\longleftrightarrow\quad a\text{ is one of the targets}\tag{III}\label{itformula3}
\]
for all points, including new points. This assertion applies to the whole iteration over the prepared universe. When factoring at intermediate stages the tower induction uses the old exceptional set. It does not assume arbitrary diamond guesses in a later universe.

\subsection{Size}\label{it7}

Under CH for total length of cardinality at most $\aleph_1$ the CS iterations of atoms have density at most $\aleph_1$. At a successor use an enumeration of the possible component conditions of length $\omega_1$ and the earlier dense set. At a limit each condition is the meet of its restrictions along a cofinal sequence (of length $\omega$ or $\omega_1$). At cofinality $\omega_1$ every support is bounded. At cofinality $\omega$, below any condition choose a refinement deciding, simultaneously for this countable sequence of prefixes, a member of the respective earlier dense set in the generic below the indicated restriction. This uses NNR. The meet of those decisions is a nonzero Boolean refinement, and there are at most $\aleph_1$ such sequences by CH. Dense Boolean elements suffice, or choose a condition below each nonzero one.

For length $\omega_2$ with all proper prefixes of density $\le \aleph_1$, use the standard support argument. From $\omega_2$ conditions, at indices $\alpha$ of cofinality $\omega_1$ press down a strict bound on their support below $\alpha$. Thin to a common strengthening of the restrictions to that bound from a fixed dense set. Choose two indices with the earlier support bounded below the later index, so only the common prefix overlaps. Put the prefix strengthening first, then the two disjoint tails with their names unchanged. This gives compatibility by the definition of iteration. Thus the order is $\omega_2$-cc. Each name for a subset of a fixed set of size $\aleph_1$ is equivalent to a name on a bounded prefix, by maximal antichains and countable supports. The same statements hold for a CS iteration of $\omega_2$ blocks of lengths $<\omega_2$ by Section~\ref{it4} and ordinal summation. The regularity and GCH instance used in the scheduling below are preserved by these size bounds and NNR.
 This completes the proof of Proposition~\ref{iterprop}.

\section{Comparing the possible truths}\label{monotonicity}
Here each small iteration has a dense set of size at most $\aleph_1$, while filling all the omissions may require $\aleph_2$ visits. We adapt Part V by keeping explicit promises to omit certain points. We enforce each promise immediately but defer filling the remaining positions until the final chain. The distinction matters at limits, where new points need have neither a mark nor a promise.
\subsection{Data and sizes}\label{mc1}

Work in a prepared universe $U$ with CH and $2^{\aleph_1} = \aleph_2$. Use $\mathcal P(\omega_1)$ as points, identifying them with binary strings. There are fixed injective presentations $h(x)$ for Baire reals and $e(a,t)$ for pairs of points. Use disjoint tags, the binary graph code for $x$ on integer positions, and ordinal tuple ranks for disjoint copies of the two components of $e$. For example reserve coordinates $0,1$ for tags 01 and 10, and use coordinates $2+\pi(i,\xi)$ (ordinal addition on the left) for component $i$, with all unused bits zero. Here $\pi$ orders pairs first by maximum, then lexicographically. All tests are first order over $\HC$ with class predicates. Call the exact $e$-range auxiliary, with left projection $l$. Fix real and auxiliary addresses as the only relevant subjects and use a point outside both ranges as a dummy when needed. All pairs of points, including those outside the relevant ranges, have auxiliary codes.

Use the $*$ ladder from the ladder construction. For $n \ge 1$ put
\[
D_1(a)=D(a),\qquad D_{n+1}(a)\ \longleftrightarrow\ \exists t\,\neg D_n(e(a,t)).
\]
The test at $1$ has parameter $L$ at this point. The other ladder systems to be preserved and destroyed form a partition of the ordinary types in $U$. This partition, which will present $L$, is fixed in advance of the truth comparison. Neither it nor $L$ varies with the real tables.

\begin{proposition}[Comparison in the prepared universe]\label{mwcomp}
Fix the partition of types. There are tables $V_j$ as in Theorem~\ref{comparison}, increasing in the last coordinate, now computed in $U$ for all $j\ge1$. For any sequence $(T_j)_{j\ge1}$ in $U$ one iteration as in Proposition~\ref{iterprop} realizes these tables on all real arguments, satisfies $D_j(h(x))\leftrightarrow x\in T_j$ and makes $W$ true among ordinary types precisely for the protected types. The reading formulas here still use $L$.
\end{proposition}

The forcing of a small object is a CS iteration of the atoms of order type $<\omega_2$ over $U$, including the empty one, up to equivalence. Its target set is the union of the recorded $D$-slot targets. Its relevant level-one marks $M_1$ are the relevant members of this set. Equivalently they are exactly the relevant points satisfying $D_1$, by Section~\ref{it6}. An underlying arrow is a complete embedding of the forcing algebras whose quotient is presented by such a small iteration, with the larger target set the union of the old one and the new targets. One may allow arbitrary point targets. Use no targets for inactive cases, implemented by a choice between the unrestricted club and the relevant club order according to a source Boolean event. Arrows compose by grouping. Length names $<\omega_2$ can be bounded below $\omega_2$ since all small prefixes have density $\le \aleph_1$. The same proof gives closure for successive constructions with $<\omega_2$ many small factors, using the CS limit. In particular one can extend by a fresh point with no marks, or by one mark on a source region.

Two objects over a common object by arrows have a product completion over that object. Its underlying arrows out of either side exist by the old-order lemma and grouping in the iteration argument. Its marks are exactly the union, and any two conditions with compatible projections to the common base can be realized together. Two independently chosen objects likewise have a product over $U$, whether or not the empty object is admissible at their current level. Equality of point names on the two sides implies local equality to a name at the common base by the rectangle argument. To see this, refine to a rectangle after the common generic. A digit allowing opposite values on one side contradicts compatibility with a decision on the other. The common value is therefore in the base extension. These facts also hold below further complete extensions.

All searches can be made over sets in $U$. For example use dense presentations with underlying sets contained in $\omega_1$, their completions, complete embeddings, names on these sets and Boolean membership coefficients for sets of points. For deciding predicates on forcing equivalences one may restrict to the ordinary CS presentations on $<\omega_2$ indices with component conditions countable ordinal sets. Use nice names for the system, type and target and the usual bounded names for conditions, recursively on the length. Equivalently restrict all these presentations to $V_\Omega$ for an inaccessible $\Omega$ in $U$ above $\omega_2$. Every required composition and product has a presentation there, by the size bounds, canonical names and regularity and strong limit of $\Omega$. Whether such a presentation is equivalent by a specified map is a set test. Every small forcing has at most $\aleph_2$ nice names needed for points or classes of HC, since $|\HC|=\aleph_1$ and $2^{\aleph_1} = \aleph_2$. The definitions use the full set of arrows. They are invariant under isomorphism, transporting names and maps. We always mean the corresponding complete Boolean algebras for names and local assertions.

\subsection{Intermediate promises}\label{mc2}

Fix a prefix $T_1,\ldots,T_{m-1}$ of subsets of the reals. A level $m$ object consists of a small object together with names $F_j$ for $j < m$. Define
\[
M_{j+1}=\{l(z):z\in F_j\}.
\]
At intermediate stages these marks are defined by the promises alone. For each $j < m$ require with Boolean value one
\[
F_j\subseteq\mathrm{Aux},\quad F_j\cap M_j=\varnothing,\quad F_j\cap\mathcal P(\omega_1)^U=\varnothing,\quad h(x)\in M_j\ \Rightarrow\ x\in T_j.\tag{IV}\label{promises}
\]
In particular no claim of saturation is made. A level $m$ arrow is an underlying arrow preserving each $F_j$ on all old points, in both directions. Each $F_j$ itself is carried as a set of old values. A new member of $F_j$ on an arrow must be a new point over the source. Marks persist, and the current occurrences are the relevant level-one marks for $m = 1$, or the whole labels in $F_{m-1}$ otherwise. Neutrality at a level means no new current occurrences there. Use empty promises at a start. Arrows project to every lower level.

These objects have the following operations.

\begin{itemize}
\item Form the product of Section~\ref{mc1} of a pair over a common object, or of an independent pair over $U$. Put $F_j$ equal to the union of the two old sets, for every $j$. There is no conflict between an omission and a mark. Indeed if two names for the address agree across the two axes, their value lies locally in the meeting object. A member of $F_j$ there binds both axes. If missing there it cannot be added on that old point. For independent axes equality puts an omission in $U$, impossible. This also shows that the resulting arrows preserve all old statuses. The only new current marks in the product relative to either side come from the other. The same argument covers regions of equality by localizing to particular names and conditions. At the meet we need only the absence of a promised omission. A mark there is unnecessary.
\item Along a chain of successive extensions take CS limits of its actual factors and take unions of the carried promises. Comparable members cannot conflict in either time direction by persistence and the ban in \eqref{promises}. Every new omission originates at a stage, so the arrows out of earlier members preserve all old statuses. Use this operation at every limit of the eventual continuous construction. No general assertion about a discontinuous diagram is needed.
\item A neutral fresh point at every level is obtained by the unrestricted club with all promises unchanged. To add one occurrence at level $m > 1$ for an old subject $a$ on a given source region, add a fresh $t$ that way and include $e(a,t)$ in $F_{m-1}$ just there. It cannot collide with an old mark since its second component is new, and no lower marks were added. For $m = 1$ use the atom of Section~\ref{mc1}.
\item If an arrow at level $m$ is neutral there, it lifts to any already specified higher source level, simply keeping the higher promises unchanged. More generally one may add a single mark at level $m$ at a higher source if the real-address restriction permits it and its subject is not in $F_m$ at that source. The lifting adds no higher occurrences. Statements here about a region are imposed only on that region, using a trivial action elsewhere. A valid level $m$ extension of an $m+1$ source, avoiding $F_m$ and respecting $T_m$ everywhere, similarly lifts by keeping $F_m$ and all higher sets unchanged. This is neutral at $m+1$ and above.
\end{itemize}

\subsection{Certificates}\label{mc3}

Work with the two-sorted syntax of \cite[Definition 2.1]{Hoff}. Each $\Pi^2_j$ instance has form $\neg \exists Z\,B(v,Z)$ with $B$ a $\Pi^2_{j-1}$ instance, using a first-order matrix at zero. Tuples of classes can be tagged into one. Arguments can include class names and fixed HC arguments. At zero $S_0$ is first-order truth, which persists since HC is unchanged. For each prefix through $j$ define $S_j$ at level $j+1$ as follows.

Call an object at level $j$ admissible for $T_j$ if every current real mark is in $h[T_j]$. From $X$ of level $j+1$ take the join of projections of positive Boolean regions on which $S_{j-1}(B,v,Z)$ holds for some name $Z$, along all level $j$ arrows from the underlying level $j$ object to admissible endpoints which avoid the carried $F_j$ of $X$. Take the complement of this join for $S_j(\neg\exists Z\,B,v)$. Admissibility and avoidance hold globally, success need only hold locally. The projection identity
\[
\pi(b\wedge i(a))=\pi(b)\wedge a
\]
for a complete embedding $i$ proves locality of these tests by induction, including substitution of locally equal names. A positive piece of a join admits a refinement meeting one specified witness projection and a positive lift meeting that witness.

The certificates persist along their own and all higher arrows. Indeed a later contrary possibility composes back to one at the earlier source, since old omissions persist and the earlier data project. Identity excludes an actual contrary certified witness on a positive $S_j$ region. Failure can be answered on a refinement by an extension neutral at $j+1$. Take the arrow in the definition and lift it with $F_j$ unchanged. The lower certificate persists. The last operation of Section~\ref{mc2} permits every such answer from an object with arbitrarily many further promises. These definitions involve recursion on natural numbers only.

For $\Sigma^2_j$ formulas $R(v) = \exists Z\,B(v,Z)$ on fixed real arguments in $U$ set
\[
V_j(T_1,\ldots,T_j\,;R,v)=1
\]
iff some admissible level $j$ object has a positive region carrying a name $Z$ with $S_{j-1}(B,v,Z)$. These tables are increasing in $T_j$ since the level $j$ objects and lower certificates use only the preceding entries. They use no later entries.

At every level $j+1$ object $X$ the contrary possibility for $\neg R$ in the certificate definition is the constant $V_j$. One direction is immediate. For the other take such a witness $Y$ and form the independent product of $X$ and $Y$ at level $j$. It remains admissible. No new $j$-mark from $Y$ hits $F_j$ of $X$, because any common address would lie locally in $U$. Any given condition of $X$ can be combined with the witness region, and the certificate at $Y$ persists. This proves density, hence the decision assertion. This is the use of the whole-iteration result for independent copies. Mere preservation of the chosen predicate would not give this assertion.

\subsection{Realizing the tables and the readout}\label{mc4}

Take a full list $(T_j:j\ge1)$ in $U$. Use all the promises at every stage, starting with the empty sets. For $\omega_2$ steps form a continuous CS iteration of small extensions, taking unions of promises at limits. Use \eqref{promises} simultaneously at all finite levels. Every finite-level operation just described with the indicated lifting restriction is available in this construction. In addition one may apply any neutral level-one task such as killing an unwanted ordinary system. At each stage schedule the following for later treatment, using the nice names and a dense set of conditions there.

\begin{enumerate}[label=\arabic*.]
\item Every name of an ordinary ladder system of forbidden type $y$. There are no new reals, so one can use fixed $y$, totalizing the system name by a default on the region where necessary. Use its atom.
\item For every $j$ and point name $a$, add the mark at $j$ on the region where missing and either $a\in h[T_j]$ or $a$ is auxiliary and not in $F_j$. This is a permitted operation. All old auxiliary statuses under $F_j$ are frozen even before their marks have been supplied.
\item For all $j$, formula codes and finite tuples of arguments named at this stage, and each condition in the indicated dense set, test at the visit whether some positive subregion of the old condition has failure of $S_j$. In that case give the neutral answer at $j+1$ on a refinement as in Section~\ref{mc3}. Otherwise do nothing.
\end{enumerate}

At each proper stage there are at most $\aleph_2$ requests. Assign each pair (stage, index in its list) a distinct later stage by a recursion on $\omega_2$, filling unused visits trivially. Use a fixed enumeration of formulas, and representatives of names chosen in $U$. The entire recursion can be bounded in rank below $\Omega$. All nontrivial extensions have presentations with fewer than $\omega_2$ slots. At the end the forcing is equivalent to an ordinary iteration of length at most $\omega_2$, by Section~\ref{it4}. It is NNR, preserves cardinals and cofinalities, and has the bounded-name property by Section~\ref{it7}. In particular the density of small prefixes suffices even if one does not enumerate the entire final Boolean algebra.

In the final extension take unions of the promises. Every point and every class has a bounded name. The real marks at level $j$ are exactly $h[T_j]$ and every auxiliary address is either marked or in $F_j$, exclusively. For exclusion compare the two stages of origin and use preservation. For coverage use task $2$ on a bounded name and the freezing of its status. Thus by Section~\ref{it6} and induction, $D_j$ reads $M_j$ on both ranges. Indeed $\neg D_j(e(a,t))$ says exactly $e(a,t) \in F_j$. Task $1$ and the preservation of the ordinary winners give exactly the prescribed $W(x)$ pattern for all ordinary types.

For clarity, certificates were defined only on small objects. In the final forcing take the join, over stages carrying the arguments, of the lifted earlier certificate values, identifying names locally. These values persist. Induct on $j$ to show this join equals truth for the corresponding instance, including arbitrary class arguments. At zero this is first-order absoluteness. A positive earlier certificate excludes the existence of a contrary witness carrying a positive earlier lower certificate, by going to a common subsequent stage and using identity. Bounded names and the induction hypothesis give the implication to truth. Conversely, if a condition forces failure of the joined certificate and no actual contrary witness, take a bounded representative or stronger condition and bounded names for the arguments, then a dense refinement in a common small stage. At its visit no piece can have positive $S_j$, by persistence and completeness. Task $3$ produces a witness on a positive refinement with a lower certificate, a contradiction. The use of bounded conditions here is legitimate by the bounded supports of actual CS conditions at $\omega_2$, or by adding trivial stages to make that length. This finishes the induction. In particular truth of $R$ on ground real arguments is exactly $V_j$, for every $j$ simultaneously.

This proves Proposition~\ref{mwcomp}. The one iteration has done two jobs. At ordinary types it settled which systems survive. On the reserved system it made a club test read the chosen columns.

\subsection{Choosing the columns}\label{mc5}

Use the decreasing search of Section~\ref{select}, with just the first kind of request. Fix $T_1$ empty. For $j = 2,3,\ldots$ in increasing order enumerate the lightface $\Pi^2_j$ formulas $A_e(x,y)$. Let $t(e,x,y)$ be a fixed recursive injection of these triples into Baire space. Begin $T_j$ with the range of $t$. On the current table take any unassigned pair $(e,x)$ having some $y$ with the table for $\neg A_e(x,y)$ equal to zero. Assign such a $y$ and remove just $t(e,x,y)$ from $T_j$. Take intersections at limits. Every assigned truth persists by monotonicity in $T_j$. Each step consumes a different pair, so the process terminates before $\omega_2$. This is a construction in $U$ by choice. The output uses none of these choices as parameters. Later columns cannot affect this table. In the resulting single extension the formula
\[
A_e(x,y)\land\neg D_j(h(t(e,x,y)))
\]
selects exactly one element of each nonempty section and none elsewhere. This is a graph relative to $L$. To remove that last parameter we will use the ordinary types, whose partition was fixed \emph{before} computing the tables.

\section{Eliminating the system parameter}\label{first}
Recall the distinction between $W(x)$, asserting the existence of an ordinary system meeting the club requirement, and $D(a)$, asserting the existence of a club defeating the indicated selections on the reserved system. Only the second test uses that system as a parameter.

\begin{lemma}\label{rootmw}
In the construction of Section~\ref{mc4} the protected types can be chosen in advance so that the actual reserved system $L$ is singled out by a parameter-free existential-universal class formula.
\end{lemma}
\begin{proof}
In the prepared universe $U$ encode $L$ by $B\subseteq\omega_1$. Use four relations recording, respectively, the positions of the block at $(\delta,k)$, the members of $u_n$ at $\delta$, the levels $k$ used at step $n$ there and the elements of the subset of $u_n$ labeling each such level. Tag and pad the tuples to one arity, then rank by maximum and lexicographic order. Every proper initial segment of this order is countable. Thus coding and checking which blocks are selected are first order over $\HC$. Require the exact graph with all unused bits zero.

For a code $z$ for a well-order on a subset of $\omega$, use the ordinary type $x(z,i)$ obtained by prefixing $i+1$ to $z$, where $i<2$. Allow every countable type, including zero, by coding both domain and relation. This never gives the reserved type. Protect exactly the types with $z$ valid and $i=\chi_B(\operatorname{otp}(z))$. Forbid all remaining ordinary types. The systems were constructed before this decision. Sections~\ref{it6} and~\ref{mc4} imply that $W(x)$ for ordinary $x$ holds exactly on the protected types. In the negative direction every purported system has a bounded name and receives its own club. There are no new real codes.

Guess $B'$ and its decoded system. Simultaneously supply for every countable ordinal $\xi$ a code $z_\xi$ of type $\xi$ and an ordinary system witnessing $W(x(z_\xi,\chi_{B'}(\xi)))$. All these choices form one tagged class. Universally test each club against all supplied systems. The ordinal, ladder and coding tests are first order over $\HC$. The order is essential. We supply \emph{all} the systems before the club challenge, giving a single $\Sigma^2_2$ certificate. Choice supplies the witnesses for $B$. Any different bit would give a forbidden ordinary system. This proves uniqueness of the decoded system without requiring uniqueness of the certificate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mw} above level one]
With $L$ given, the formula $D_1(a,L)$ simply quantifies existentially over a club. The recursion
\[
       D_{j+1}(a,L)\ \longleftrightarrow\
             \exists t\subseteq\omega_1\ \neg D_j(e(a,t),L)
\]
uses first-order predicate substitutions for the addresses. For $j\ge2$ existentially bind $L$ and conjoin the certificate of Lemma~\ref{rootmw} to $D_j$. Merge the existential witnesses and put the universal club tests in the second block. The remaining first-order guards can be pushed to the matrix, since each class domain is nonempty. The resulting lightface test $C_j(a)$ is $\Sigma^2_j$, already for $j=2$.

With the choices of Section~\ref{mc5}, the formula
\[
               A_e(x,y)\land\neg C_j(h(t(e,x,y)))
\]
is now a lightface $\Pi^2_j$ graph on exactly the required domain. Its index $e$ is a numeral. Joining a finite list of real parameters to the input gives the retained assertion. All levels use the same iteration. Sections~\ref{it1} and~\ref{it7} give preservation over $U$, and Section~\ref{ladderpart} gives the claimed preservation through the preparation. In particular adding the assertion at level two to $\CH+\MW(\kappa)$ has exactly the consistency strength of a measurable Woodin cardinal.
\end{proof}

\subsection{Why level one is separate}

The universal block in the certificate cannot be absorbed by the argument at level one. There is, however, a way to keep a graph one already has. We use Woodin--Steel $\Sigma^2_1$ absoluteness for small forcing under $\CH$ in the following direction~\cite[Introduction]{KLZ}. If $\MW(\kappa)$ and $\CH$ hold and some condition of a forcing in $V_\kappa$ forces a $\Sigma^2_1$ assertion about a ground real, the assertion already holds. Apply the theorem to the cone and to the trivial forcing for the $\CH$ model. The version with a fixed real follows by carrying it through the stationary tower embeddings, which fix it pointwise. See~\cite[Theorem 3.1 and proof]{Nielsen} for the parameter version. We use the convention of the opening definition there, with a set of reals as witness. For a class over $\HC$ take the set of its real codes, requiring invariance under change of code as in Section~\ref{intro}.

\begin{proof}[Reduction to the first level]
Start with $\Pi^2_1$ uniformization, $\CH$ and $\MW(\kappa)$. In our forcing the reverse implication for existential class assertions is immediate, since $\HC$ is unchanged and the old class witness still exists. Apply the two directions to the complements of the given relation and its ground graph, packing the real arguments and any parameters into a single real. Both interpretations are unchanged and there are no new real arguments. Hence the old graph still works, and the construction above supplies all higher graphs. Forgetting the higher assertions gives the converse consistency implication.
\end{proof}

\headerline{A sufficient hypothesis without uniformization}
We give details about effectiveness. Use $\omega_1$-open-projective determinacy in the starting universe, in the sense of Steel~\cite{Steel}, with $\CH$ and $\MW(\kappa)$. Here the games have length $\omega_1$ and the open player's win is recognized on a countable initial segment by a test definable over $\HC$ with parameters. By Neeman's result as stated in~\cite[Theorem 0.1]{Steel}, a sufficient extra hypothesis for this determinacy is that every real belongs to a countable $(\omega_1+1)$-iterable mouse satisfying $\ZFC^-$ and the existence of a measurable Woodin cardinal. We impose the mouse hypothesis in addition to the actual cardinal and $\CH$. We do not infer it from that cardinal.

Steel's Proposition 0.5, Corollary 0.6 and Theorem 2.1 identify the relevant open game pointclass under $\CH$ and give the scale property. For a lightface $\Sigma^2_1$ assertion $\exists X\,\psi$ the closed-player representation can be taken lightface. Skolemize the first-order part in the ambient universe, seeking a predicate and finitely many functions meeting universal tests. In successive rounds of length $\omega$ the challenger asks for predicate or function values on tuples of objects by real codes. The answering player must supply legal codes or bits, consistent on equal inputs. The challenger may specify a universal instance and query its subterms. Once a finite computation is given, check it. Invalid challenges lose for the challenger and any failure of an answer is detected on a countable prefix by a test over $\HC$. A genuine structure supplies a strategy. Conversely under $\CH$ the challenger can enumerate every request and instance in one play, repeating as needed. Survival against that play supplies the structure.

Dummy moves and the initial real arguments put this in the game format of~\cite{Steel}. Under determinacy the complement thus has the open-player representation. A closed-player strategy can itself be witnessed by a class, since its behavior on countable prefixes is checked first order.
Here is the parameter check in the application of Steel's proof. The input tree is lightface. In the modification at the start of~\cite[Theorem 2.1]{Steel} the ordinal codes are supplied during play. No fixed assignment of codes is a parameter. The auxiliary sets of real codes of positions are lightface projective. Their comparison tests can use lightface projective scales, passing to a scale-bearing level if needed, by periodicity~\cite[\S6C]{Mosch}. Projective determinacy follows by letting the first $\omega$ moves settle the outcome. The rules for the two comparison games are then definable over $\HC$ uniformly in the integer index. By~\cite[Corollary 2.3 and Lemma 2.4]{Steel} these comparisons give a semiscale. The final passage to a scale in the proof of his Theorem~2.1 uses real quantification, also available uniformly here. Indeed both real quantifiers preserve $\Pi^2_1$. For the existential one use the dual observation that a witness for each real can be assembled into a single class by choice. Thus the norm comparisons have the required lightface definitions uniformly in their index.

For a $\Pi^2_1$ relation $A$ with such a scale $(\varphi_n)$, minimize successively in a nonempty section
\[
      \varphi_0(x,y),\ y(0),\ \varphi_1(x,y),\ y(1),\ \ldots
\]
among witnesses attaining all earlier minima. Witnesses for longer initial lists converge by the digit choices. The scale property puts the limit in the section with each norm at most the chosen value. The first strict decrease would contradict minimization at its coordinate. Thus the list is attained, and the digits give uniqueness.

Require $A(x,y)$ and the absence of a $z$ in that section with an earlier list in lexicographic order. For a right member the $\Sigma^2_1$ test for $\varphi_n(x,z)\le\varphi_n(x,y)$ includes membership on the left. Conjoin it with failure of the reverse $\Pi^2_1$ comparison for strict inequality, or with the reverse $\Sigma^2_1$ comparison for equality. The first forward test ensures membership of both arguments before any reverse test is used. Uniformity in $n$, packing finitely many witnesses, and existential quantification over a real and an integer give a $\Sigma^2_1$ earlier-list test on $A$. Negate and conjoin $A$ to get the $\Pi^2_1$ graph. The first-level reduction now applies without preserving the determinacy assumption. This completes Theorem~\ref{mw}.

\subsection*{How much agreement fixes the answers?}
At continuum $\lambda$ two models agreeing on $H(\lambda^+)$ agree on second-order uniformization. Every subset of $\HC$ belongs to this structure. The formulas to be tested have integer codes, and the additional parameters, if allowed, are reals. In particular, a single structure decides the existence of every permitted graph.

At $\lambda=\aleph_3$, Theorem~\ref{main} shows exactly what can happen one cardinal earlier. Keep \emph{every element} of $H(\lambda)$, even with a definition there enumerating all subsets of $\omega_2$ and deciding their stationarity. One can still reverse the answer to every second-order uniformization question at once.

Under $\CH$ with a measurable Woodin, small forcing adding no reals has the additional restriction at level one just proved. All universal levels above it can be obtained together. Whether obtaining the first as well requires any increase in consistency strength beyond a measurable Woodin remains open in this argument.

\section{Scope of formal verification}\label{verification}

Separate Lean~4 developments check Boolean-valued results and implications within successive models. The distinction is important for a paper about changing the range of a quantifier. Suppose $\mathcal N$ is the ground set of membership names for subsets of a fixed domain. Every subset in the extension is $\tau[G]$ for some $\tau\in\mathcal N$. Restricting to canonical names for old subsets would miss new witnesses. Recomputing the collection of names in the extension could introduce names to which the old calculation never applied.

\headerline{Projective classification and ranks}
\texttt{Joint.complete} gives necessity under the classical base assumption and a nonempty forcing witness for the prescribed triple, including the two-sided case. Its inputs include ground arithmetic, the independent trees and their comparison, and the forcing versions of effective coanalytic selection and low-level absoluteness. The nine transitions and infinite schedule are checked together. At a two-sided degree the separation tests allow new parameters. In the provisional comparisons of Section~\ref{double}, a trial alone does not justify carrying its decisions into a later extension. The formal occurrence test is paired with its own coding operation. Sections~\ref{forcing}--\ref{writer} prove the version with permanent guards used throughout this paper.

The separate \texttt{Ranks.ground} uses the original countable coding theorem as input and a contest on two labels to recover rank comparisons. The ordinary conclusion \texttt{Ranks.extension} uses the interpreted occurrences and the effective coanalytic base. Section~\ref{ranks} records both comparisons directly. In Section~\ref{sections}, neutrality persists down to the first boundary because every block uses rank comparisons. The argument for the common product in Proposition~\ref{common} is additional mathematics.

\headerline{Continuum and independent spectra}
\texttt{Review.ordinary} gives the cardinal and uniformization criterion, including the higher powers computed in the ground. This result concerns the uniformization word. The joint prescription of Theorem~\ref{joint} is realized separately with $\GCH$. With ground arithmetic, prior tree and coding data and effective coanalytic uniformization, \texttt{verifiedGround} gives the signs and the Boolean value of the generated sentence over $H(\omega_3)$ identified in Section~\ref{keyspec} with Paper~I's $\sigma_3$ on the same order. The development checks the modified guards, the bound before coloring and the exclusion of unwanted branches. It uses reserved rows of the graph to identify stationary sets. Section~\ref{ground} defines them over $L_\kappa$ instead.

The formal common ground can include fixed preliminary columns and the root before the word is chosen. Here the word is chosen before that product. In both proofs a single ground serves all words in it. The statement \texttt{Later.commonModel} supplies a record and an order for each word. In the extension \texttt{Later.finalWord} and \texttt{Later.sameSet} give the signs and the hereditary domain under actual genericity, coverage and valuation hypotheses. Literal identification requires the correct evaluation of old representatives. In Section~\ref{exact} we prove it by collapsing old pointed membership codes. The stored Boolean value then equals the old top element. This equality of old sets reflects back to the earlier model. This argument uses no absoluteness of full class truth.

\headerline{Measurable Woodin}
\texttt{MW.Stages.question14} assembles local rules and the reductions of hypotheses. Its application requires ordinary iteration and factorization, elementary models, the interpretation of names and the actual generic history. The small-forcing and iteration theorems enter as external results. For the simultaneous condition of Eisworth and Nyikos, Section~\ref{it1} keeps the preceding name off the region of legal extension. This ensures global descent. Section~\ref{it5} explains why a literal lower bound in the old quotient is available. The route to all $j\ge2$ requires no level-one assumption. Transfer at level one uses downward absoluteness under $\CH$. The sufficient hypotheses also use the indicated scale and determinacy inputs. In particular the uniform lightface application of Steel's theorem is an external argument.

\headerline{Source and checks}
The \href{https://github.com/SerafimBatzoglou/definable-choice/blob/63d28ad3783393d3b8379759325794d724480819/VERIFICATION.md}{Lean~4.36.0 sources and verification guide} are archived at the following revision of \texttt{SerafimBatzoglou/definable-choice}.
\begin{center}
\href{https://github.com/SerafimBatzoglou/definable-choice/tree/63d28ad3783393d3b8379759325794d724480819}{\texttt{63d28ad3783393d3b8379759325794d724480819}}
\end{center}
The five roots are \texttt{Joint.Final}, \texttt{Ranks.Result}, \texttt{ContinuumChoice.ActualNames}, \texttt{FixedHC} and \texttt{MWProof}. The release records a clean build of their combined imports and a fresh kernel replay of each root. The declaration audits report only propositional extensionality, classical choice and quotient soundness as logical axioms. A named hypothesis supplied as a theorem argument does not appear on this list. The forcing theorem, the ground inputs and the passage between universes remain external. There is no single internal consistency proof of the whole paper.

\headerline{Contributions}
Serafim Batzoglou directed the investigation. OpenAI Codex developed arguments, drafted and reviewed the manuscript, and carried out the separate formal developments. Independent human verification is not claimed.

\end{document}